\documentclass[11pt]{amsart}

\usepackage{cite,amsmath,amsfonts,amssymb,float,color}
\usepackage{mathrsfs,array,graphicx,amscd}

\usepackage{xr-hyper}
\usepackage{hyperref} \hypersetup{colorlinks,allcolors=[rgb]{0,0,0}}
\usepackage[nameinlink,noabbrev,capitalise]{cleveref}

\usepackage[a4paper,margin=1in]{geometry}
\usepackage{stmaryrd,mathtools}
\SetSymbolFont{stmry}{bold}{U}{stmry}{m}{n}
\newcommand{\GSpPart}[1]{\par\noindent\textup{(#1)}\enspace}

\theoremstyle{plain}
\newtheorem{thmx}{Theorem}

\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\numberwithin{theorem}{section}
\AddToHook{env/proposition/begin}{\crefalias{theorem}{proposition}}
\AddToHook{env/lemma/begin}{\crefalias{theorem}{lemma}}
\AddToHook{env/corollary/begin}{\crefalias{theorem}{corollary}}
\AddToHook{env/definition/begin}{\crefalias{theorem}{definition}}
\AddToHook{env/remark/begin}{\crefalias{theorem}{remark}}

\newcommand{\tu}[1]{\textup{#1}}

\newcommand{\Ad}{\tu{Ad}}
\newcommand{\A}{\mathbb A}
\newcommand{\C}{\mathbb C}
\newcommand{\End}{\tu{End}}
\newcommand{\Frob}{\tu{Frob}}
\newcommand{\GL}{{\tu{GL}}}
\newcommand{\GO}{\tu{GO}}
\newcommand{\GPin}{\tu{GPin}}
\newcommand{\GSO}{{\tu{GSO}}}
\newcommand{\GSpin}{\tu{GSpin}}
\newcommand{\GSp}{\tu{GSp}}
\newcommand{\Gal}{{\tu{Gal}}}
\newcommand{\G}{\mathbb G}
\newcommand{\Hom}{\tu{Hom}}
\newcommand{\Ind}{\tu{Ind}}
\newcommand{\Int}{{\tu{Int}}}
\newcommand{\Lie}{\tu{Lie}\,}
\newcommand{\OO}{\tu{O}}
\newcommand{\PGL}{\tu{PGL}}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Res}{\tu{Res}}
\newcommand{\R}{\mathbb R}
\newcommand{\SL}{\tu{SL}}
\newcommand{\SO}{{\tu{SO}}}
\newcommand{\Sh}{\tu{Sh}}
\newcommand{\Spin}{\tu{Spin}}
\newcommand{\Sp}{\tu{Sp}}
\newcommand{\Tr}{\tu{Tr}\,}
\newcommand{\Z}{\mathbb Z}
\newcommand{\BC}{\tu{BC}}
\newcommand{\cH}{\mathcal H}
\newcommand{\cN}{\mathcal N}
\newcommand{\cmpt}{\tu{cpt}}
\newcommand{\der}{\tu{der}}
\newcommand{\diag}{{\tu{diag}}}
\newcommand{\disc}{{\tu{disc}}}
\newcommand{\el}{\mathrm{ell}}
\newcommand{\isom}{\stackrel{\sim}{\to}}
\newcommand{\lhk}{\left(}
\newcommand{\rhk}{\right)}
\newcommand{\simil}{\tu{sim}}
\newcommand{\spin}{\tu{spin}}
\newcommand{\ssimple}{ {\tu{ss}} }
\newcommand{\std}{\tu{std}}
\newcommand{\vierkant}[4]{{\lhk \begin{smallmatrix} #1 & #2 \cr #3 & #4 \end{smallmatrix} \rhk } }
\newcommand{\vol}{\tu{vol}}

\newcommand{\EP}{\operatorname{EP}}
\newcommand{\Cent}{\operatorname{Cent}}
\newcommand{\Cnorm}{\mathrm C}

\usepackage[T1]{fontenc}
\usepackage[expansion=false]{microtype}
\usepackage{xurl}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\mbox{doi:#1}}}
\newcommand{\arxivref}[1]{\href{https://arxiv.org/abs/#1}{\mbox{arXiv:#1}}}

\allowdisplaybreaks
\DeclareMathOperator{\Sat}{Sat}
\DeclareMathOperator{\Stab}{Stab}
\newcommand{\stdzero}{\mathrm{std}_0}

\hypersetup{pdftitle={Construction of spin Galois representations},
 pdfauthor={Arno Kret and Sug Woo Shin}}

\IfFileExists{BC.aux}{\externaldocument[BC-]{BC}[BC.pdf]}{%
  \IfFileExists{build/BC/BC.aux}{\externaldocument[BC-]{build/BC/BC}[BC.pdf]}{%
    \newlabel{BC-cor:auxiliary-source-inventory}{{8.12}{}{}{cite.BC}{}}%
    \newlabel{BC-cor:cyclic-auxiliary-descent}{{8.14}{}{}{cite.BC}{}}%
    \newlabel{BC-cor:inner-standard-good-places}{{7.6}{}{}{cite.BC}{}}%
    \newlabel{BC-cor:nonregular-ordinary-sources}{{6.12}{}{}{cite.BC}{}}%
    \newlabel{BC-cor:real-adjusted-packet-selection}{{10.6}{}{}{cite.BC}{}}%
    \newlabel{BC-cor:regular-common-generic}{{5.7}{}{}{cite.BC}{}}%
    \newlabel{BC-def:spectral-stability}{{6.13}{}{}{cite.BC}{}}%
    \newlabel{BC-lem:archimedean-closure}{{4.14}{}{}{cite.BC}{}}%
    \newlabel{BC-lem:center-hasse}{{4.10}{}{}{cite.BC}{}}%
    \newlabel{BC-lem:central-transfer-character}{{4.9}{}{}{cite.BC}{}}%
    \newlabel{BC-lem:classical-embedding-sign-shift}{{7.10}{}{}{cite.BC}{}}%
    \newlabel{BC-lem:classical-packet-iwahori}{{9.3}{}{}{cite.BC}{}}%
    \newlabel{BC-lem:common-ep-matching}{{6.2}{}{}{cite.BC}{}}%
    \newlabel{BC-lem:compact-form-multiplier}{{3.2}{}{}{cite.BC}{}}%
    \newlabel{BC-lem:complexity}{{4.13}{}{}{cite.BC}{}}%
    \newlabel{BC-lem:derived-iwahori-twist}{{9.2}{}{}{cite.BC}{}}%
    \newlabel{BC-lem:discrete-central-extension}{{5.2}{}{}{cite.BC}{}}%
    \newlabel{BC-lem:dual-central-character}{{4.6}{}{}{cite.BC}{}}%
    \newlabel{BC-lem:dual-common}{{4.1}{}{}{cite.BC}{}}%
    \newlabel{BC-lem:finite-character-values}{{10.1}{}{}{cite.BC}{}}%
    \newlabel{BC-lem:generic-standard-galois}{{5.9}{}{}{cite.BC}{}}%
    \newlabel{BC-lem:quartic-source-change}{{10.5}{}{}{cite.BC}{}}%
    \newlabel{BC-lem:real-discriminant}{{3.1}{}{}{cite.BC}{}}%
    \newlabel{BC-lem:regular-no-gl-type}{{7.9}{}{}{cite.BC}{}}%
    \newlabel{BC-lem:similitude-weak-approximation}{{5.1\textup  {(b)}}{}{}{cite.BC}{}}%
    \newlabel{BC-lem:spherical-derived-restriction}{{5.1}{}{}{cite.BC}{}}%
    \newlabel{BC-lem:spherical-transfer-unramified-place}{{6.4}{}{}{cite.BC}{}}%
    \newlabel{BC-lem:spin-tensor}{{4.3}{}{}{cite.BC}{}}%
    \newlabel{BC-lem:stable-generic-component}{{9.6}{}{}{cite.BC}{}}%
    \newlabel{BC-lem:twisted-central-projection}{{8.3}{}{}{cite.BC}{}}%
    \newlabel{BC-lem:unramified-z-extension}{{4.5}{}{}{cite.BC}{}}%
    \newlabel{BC-lem:weil-orbit-comparison}{{4.4}{}{}{cite.BC}{}}%
    \newlabel{BC-prop:actual-stable-localization}{{6.15}{}{}{cite.BC}{}}%
    \newlabel{BC-prop:auxiliary-section-correction}{{8.13}{}{}{cite.BC}{}}%
    \newlabel{BC-prop:block-coefficient-lattice}{{4.15}{}{}{cite.BC}{}}%
    \newlabel{BC-prop:clifford-central-comparison}{{4.7}{}{}{cite.BC}{}}%
    \newlabel{BC-prop:cohomological-no-unitary-levi}{{6.10}{}{}{cite.BC}{}}%
    \newlabel{BC-prop:real-infinitesimal-cohomology}{{6.1}{}{}{cite.BC}{}}%
    \newlabel{BC-prop:common-quadratic-auxiliary}{{8.2}{}{}{cite.BC}{}}%
    \newlabel{BC-prop:common-quartic-source-descent}{{8.11}{}{}{cite.BC}{}}%
    \newlabel{BC-prop:cuspidal-local}{{7.1}{}{}{cite.BC}{}}%
    \newlabel{BC-prop:cyclic-clifford-extension}{{8.10}{}{}{cite.BC}{}}%
    \newlabel{BC-prop:finite-place-source-repair}{{7.12}{}{}{cite.BC}{}}%
    \newlabel{BC-prop:generic-packet-replacement}{{9.4\textup  {(a)}}{}{}{cite.BC}{}}%
    \newlabel{BC-prop:invariant-stabilization}{{6.6}{}{}{cite.BC}{}}%
    \newlabel{BC-prop:low-rank-compact-transfer}{{7.5}{}{}{cite.BC}{}}%
    \newlabel{BC-prop:ordinary-clifford-inventory}{{4.11}{}{}{cite.BC}{}}%
    \newlabel{BC-prop:ordinary-local-source-alternative}{{7.7}{}{}{cite.BC}{}}%
    \newlabel{BC-prop:product-good-extension}{{5.4}{}{}{cite.BC}{}}%
    \newlabel{BC-prop:product-satake}{{5.3}{}{}{cite.BC}{}}%
    \newlabel{BC-prop:quadratic-local-source-alternative}{{8.7}{}{}{cite.BC}{}}%
    \newlabel{BC-prop:quartic-local-towers}{{9.1\textup  {(b)}}{}{}{cite.BC}{}}%
    \newlabel{BC-prop:quartic-quadratic-supply}{{9.1\textup  {(a)}}{}{}{cite.BC}{}}%
    \newlabel{BC-prop:st-localized-vanishing}{{6.15\textup  {(b)}}{}{}{cite.BC}{}}%
    \newlabel{BC-prop:stable-generic-cyclic-base-change}{{9.8}{}{}{cite.BC}{}}%
    \newlabel{BC-prop:stable-generic-solvable-refinement}{{9.9}{}{}{cite.BC}{}}%
    \newlabel{BC-prop:standard-good-places}{{5.8}{}{}{cite.BC}{}}%
    \newlabel{BC-prop:unitary-block-ellipticity}{{6.11}{}{}{cite.BC}{}}%
    \newlabel{BC-rem:wfl}{{2.2}{}{}{cite.BC}{}}%
    \newlabel{BC-ss:global-gsp}{{3.2}{}{}{cite.BC}{}}%
    \newlabel{BC-ss:endo-hyper-endo-data}{{4.3}{}{}{cite.BC}{}}%
    \newlabel{BC-thm:BC-JL}{{A}{}{}{cite.BC}{}}%
    \newlabel{BC-thm:BC-base-change}{{B}{}{}{cite.BC}{}}%
    \newlabel{BC-thm:xu-global-packet-transfer}{{7.8}{}{}{cite.BC}{}}%
  }}
\IfFileExists{QS.aux}{\externaldocument[QS-]{QS}[QS.pdf]}{%
  \IfFileExists{build/QS/QS.aux}{\externaldocument[QS-]{build/QS/QS}[QS.pdf]}{%
    \newlabel{QS-cor:orthogonal-standard}{{4.4}{}{}{cite.QS}{}}%
    \newlabel{QS-s:intro}{{2}{}{}{cite.QS}{}}%
    \newlabel{QS-sec:orthogonality}{{4.1}{}{}{cite.QS}{}}%
    \newlabel{QS-subsec:interior-cohomology}{{5.3}{}{}{cite.QS}{}}%
    \newlabel{QS-prop:crystalline-data}{{8.2}{}{}{cite.QS}{}}%
    \newlabel{QS-eq:HT-convention}{{3.1}{}{}{cite.QS}{}}%
    \newlabel{QS-eq:L-hecke-functions}{{5.11}{}{}{cite.QS}{}}%
    \newlabel{QS-thm:QS-automorphic}{{B}{}{}{cite.QS}{}}%
    \newlabel{QS-thm:standard-galois}{{4.3}{}{}{cite.QS}{}}%
  }}

\begin{document}
\title[Spin Galois representations]{Construction of spin Galois representations}
\author{Arno Kret}
\author{Sug Woo Shin}
\date{December 2026}
\dedicatory{To the memory of Laurent Clozel}
\begin{abstract}
Let $F$ be a totally real field.
We attach a continuous semisimple $\GSpin_{2n+1}$-valued $\ell$-adic Galois representation to every essentially discrete L-cohomological automorphic representation of $\GSp_{2n}(\A_F)$.
We first construct the $2^n$-dimensional spin representation over fields of even degree, using cohomology of Shimura varieties, congruences on compact inner forms and induction on endoscopic groups.
Over the same fields, we use the quasi-split eigenvariety to realize the spin and standard representations together in $\GSpin_{2n+1}$ for cuspidal representations of rank $n\geq2$ with Iwahori invariants above $\ell$.
A second induction uses auxiliary symplectic packets and quadratic descent to treat residual representations, arbitrary level above $\ell$ and fields of odd degree.
For quasi-split $\GSO_{2n}$ of rank $n\geq2$ satisfying a real ellipticity condition, we construct both the full linear spin representation and a $\GPin_{2n}$-valued representation.
\end{abstract}
\maketitle
\raggedbottom
\tableofcontents
\clearpage
\section{History of the project and AI notice}\label{s:intro}
This paper is part of a project that began in 2012, when A.K.\ visited S.W.S.\ to give a talk in the number theory seminar at MIT. During that visit, A.K.\ asked S.W.S.\ whether the publication of Arthur's book meant that the construction of Galois representations could now be deduced for $\GSp_{2n}$. Arthur's book is about $\Sp_{2n}$ and not $\GSp_{2n}$. Because the two groups differ only in their centers, A.K.\ assumed that passing from one to the other would be straightforward. That question turned out to be quite naive. First, it took until 2026 for the proofs in Arthur's book itself to be completed, because several promised references were still missing and the necessary version of the weighted twisted fundamental lemma had yet to be proved. Second, the difference in the center turned out to be very hard to deal with. S.W.S.\ once described the theory to A.K.\ as a ``minefield'', and A.K.\ has the feeling that over the past fifteen years his main method of navigating it was simply to step on every single mine in the field. Although the problem resisted many attempts over those years, we eventually arrived at the main ideas behind the proof: an induction to resolve the endoscopy and construct the $\GL_{2^n}$-valued representation, followed by a $p$-adic deformation argument to overcome the local-versus-global conjugacy issue. Along the way we accumulated an extensive collection of notes and proof sketches.

Around October 2025, AI tools started to become useful in our project. They gradually helped us check proofs and work out small lemmas along tentative lines of argument, some of which did not end up in the present preprint. By September 2026, we felt that we had a workable argument in outline, and also a ``converging'' write-up of the $p$-adic deformation argument, though turning it all into a finished paper would still take  time. Under normal circumstances, filling in all the details and dealing with the unexpected issues that inevitably arise along the way would probably have taken us more than a year of full-time work. Around that point, as AI models grew much stronger, we fed our entire collection of notes and sketches into one of them, just to see if it could complete the project. After one or two weeks of going back and forth with the model, the argument seemed to close, producing a draft of about 280 pages, which independent AI audits then judged to be essentially correct. For us this was a genuinely emotional and saddening moment, because it seemed likely that AI had just solved our problem. It also became unclear what our own contribution was, even though the model seemed to follow our strategy very closely, and we were quite unsure how to proceed from the generated texts. However, even where the mathematics appeared to be correct, the writing in that 280-page draft was objectively quite terrible, and the text itself was far too long. Our conclusion was therefore that we wanted to rewrite the main parts of the argument ourselves.

However, with the December 2026 announcement of global shtuka theory together with the global Langlands conjecture for $\GL_n$ over number fields, we feel that we should make public what we have now. By now, the 280-page draft has been substantially improved (also with the help of newer AI models). In particular, it has been shortened and split into  smaller texts, which we are posting here on Hexagon. We still have the intention to improve the writing further, after which we plan to publish them through the usual channels (arXiv and regular journals). The arguments have been checked by AI audits, but only partly by ourselves. We intend to complete our human verification before submitting these papers to journals.

Since the end of September 2026 we have also been working on a formalization in Lean 4 of this work using AI models, beginning with algebraic groups and SGA 3. This is at an early stage: none of the results of these papers have been formalized yet, and completing the project will require more computing resources than we currently have through our commercial subscriptions.

\section{Introduction}

A quadratic twist of a representation of $\GSp_{2n}$ by the multiplier preserves both the standard parameter and the central character.
It can nevertheless change the sign of the spin parameter at an unramified place.
Our aim is to construct a Galois representation recovering the full Satake class.
We first construct the linear spin representation and then realize it together with the standard representation and the Clifford norm in $\GSpin_{2n+1}$.

Let $F$ be totally real, $n\geq1$ and $N\coloneqq 2^n$.
Fix a prime $\ell$ and an isomorphism $\iota:\C\simeq\overline\Q_\ell$.
We use geometric Frobenius.
We use the L-normalization for $\pi,\sigma,\tau,\ldots$ on similitude groups.
A superscript $\Cnorm$ denotes the C-normalization. Thus $\pi^{\Cnorm}\coloneqq\pi|\simil|^{-a_G}$ for $\pi$ on $G(\A_F)$, with $a_G$ as in~\eqref{eq:LC}.
We call $\pi$ \emph{L-cohomological} if $\pi^{\Cnorm}_\infty$ is cohomological in the sense of \S\ref{ss:normalization} for some irreducible algebraic coefficient (whose highest weight may be singular).
At an unramified finite place $v$, write $c_v(\pi)$ for the Satake class and $P_{\pi,v}$ for its spin polynomial~\eqref{eq:spin-poly}.
Let $S_\pi$ be the set of $F$-places, containing the infinite places, the places above $\ell$ and all places above the rational primes of ramification specified in \S\ref{ss:ramification-conventions}.
We call $v\notin S_\pi$ a \emph{good place} for $\pi$.
Throughout, a semisimple Galois representation is one whose Zariski closure has reductive identity component.

\subsection{The main theorems}
\begin{thmx}\label{thm:group-valued-final}
Let $\pi$ be an essentially discrete L-cohomological automorphic representation of $\GSp_{2n}(\A_F)$. There is a continuous semisimple representation
\[
 \rho_{\pi,\iota}:\Gamma_F\longrightarrow\GSpin_{2n+1}(\overline\Q_\ell),
\]
defined over a finite extension of $\Q_\ell$ and unramified at every finite $v\notin S_\pi$, such that
\[
 \rho_{\pi,\iota}(\Frob_v)^{\ssimple}\sim\iota c_v(\pi)
       \quad(v\notin S_\pi),\qquad
 \spin\circ\rho_{\pi,\iota}\simeq r_{\pi,\iota},
\]
where $r_{\pi,\iota}$ is the linear spin representation of Theorem~\ref{thm:main-thm} below.
\end{thmx}

For the linear construction we include the quasi-split groups $\GSO_{2n}^{D/F}$, where $D$ is a quadratic \'etale $F$-algebra with character $\delta_{D/F}$.
In the split case we sometimes write $D=F$ for the trivial discriminant extension.
In even dimension we use the full spin representation.

\begin{thmx}\label{thm:main-thm}
Let $\pi$ be an essentially discrete L-cohomological automorphic representation of $G(\A_F)$, where $G$ is one of the following groups.

\GSpPart{i} $\GSp_{2n}$ for any $n\geq1$.

\GSpPart{ii} $\GSO_{2n}^{D/F}$ for $n\geq3$ with $\delta_{D/F,y}=\operatorname{sgn}^n$ at every real place $y$.

\GSpPart{iii} $\GSO_4^{D/F}$ with $D$ split, totally real or CM.

\GSpPart{iv} $\GSO_2^{D/F}$ with $D$ arbitrary.

\noindent There is a continuous semisimple representation
\[
 r_{\pi,\iota}:\Gamma_F\longrightarrow\GL_N(\overline\Q_\ell),
\]
defined over a finite extension of $\Q_\ell$ and unramified at every finite $v\notin S_\pi$, such that
\begin{equation}\label{eq:main-compatibility}
 \det(1-Xr_{\pi,\iota}(\Frob_v))=P_{\pi,v}(X)\qquad(v\notin S_\pi).
\end{equation}
It is unique up to isomorphism among continuous semisimple finitely ramified representations satisfying this identity at almost every place.
\end{thmx}

Condition~\textup{(ii)} is the real ellipticity condition~\eqref{eq:real-discriminant} used in Proposition~\ref{prop:orthogonal-realization}.
Proposition~\ref{prop:initial-cases} treats the low ranks separately.
In~\textup{(iii)} we exclude fields $D$ of mixed signature because \cite[Theorem A]{HLTT} and \cite[Corollary V.4.2]{ScholzeTorsion} require a totally real or CM field.

\begin{corollary}\label{cor:gpin-real-elliptic}
Suppose $n\geq2$ and $\delta_{D/F,y}=\operatorname{sgn}^n$ at every real place $y$.
For every essentially discrete L-cohomological automorphic representation $\pi$ of $\GSO_{2n}^{D/F}(\A_F)$ there is a continuous semisimple representation
\[
 \rho_{\pi,\iota}:\Gamma_F\longrightarrow\GPin_{2n}(\overline\Q_\ell),
\]
defined over a finite extension of $\Q_\ell$ and unramified at every finite $v\notin S_\pi$, such that
\begin{gather*}
 \det(\std\circ\rho_{\pi,\iota})=\delta_{D/F},\qquad
 \spin\circ\rho_{\pi,\iota}\simeq r_{\pi,\iota},\\
 \rho_{\pi,\iota}(\Frob_v)^{\ssimple}\sim_{\GPin_{2n}}\iota c_v(\pi)\qquad(v\notin S_\pi).
\end{gather*}
\end{corollary}

Here we take conjugacy in $\GPin_{2n}$.
The image of ${}^L\GSO_{2n}^{D/F}$ in this group is $\GSpin_{2n}\rtimes\operatorname{im}(\delta_{D/F})$
(Definition~\ref{def:finite-source-model} and Lemma~\ref{lem:group-source-composition}\textup{(i)}).
When $D$ is split, $\det(\std\circ\rho_{\pi,\iota})=1$, so $\rho_{\pi,\iota}$ takes values in $\GSpin_{2n}$.

For cuspidal $\pi$ of rank $n\ge2$ over fields of even degree, Corollary~\ref{cor:strong-group-valued} proves two cases of Theorem~\ref{thm:group-valued-final} without the induction of Part~\ref{part:induction}.
In case~\textup{(ii)} we combine Parts~\ref{part:linear} and~\ref{part:eigenvariety} with the standard Galois representations and solvable base change for generic parameters in \cite{BC}.

In \cite{KS-GSp,KS-GSO} we imposed a Steinberg hypothesis at a finite place (see also \cite{SorensenHS} in rank two), and in \cite{KS-GSO} also standard regularity or \cite[Hypothesis~6.11]{KS-GSO}.
The Steinberg component ensured transfer to an inner form, excluded proper endoscopic contributions and supplied a regular unipotent element in the monodromy group.
Theorems~\ref{thm:group-valued-final} and~\ref{thm:main-thm} allow arbitrary cohomological weights and nonunitary central characters, with no prescribed local component.

Arthur's classification \cite{ArthurBook} and Shin's weak transfer \cite{ShinWeak} give access to the standard representations of dimensions $2n+1$ and $2n$.
To construct the spin representation and recover the full similitude parameter, we use two inductions separated by an eigenvariety argument.

\emph{External inputs.}
For the completion of Arthur's classification \cite{ArthurBook} and the stabilization used in \cite{KS-GSp,KS-GSO,XuGlobal,KSZ,BC}, see \cite{AGIKMS,HalleckDube} and the reductions in \cite{WaldspurgerTwistedFL,WaldspurgerCharChange}.
See also \cite[Remark~\ref{BC-rem:wfl}]{BC} and \cite[\S\S\ref{QS-s:intro} and~\ref{QS-sec:orthogonality}]{QS} for the results used in Theorems~\ref{thm:standard-galois} and~\ref{thm:qs-approx}\textup{(ii)}.
\subsection{Outline of the proof}\label{s:interface-intro}
Sections~\ref{sec:notation} and~\ref{s:prelim-endoscopy} fix conventions for the transfer results of \cite{BC}.
We recall the quadratic comparison in \S\ref{ss:quadratic-background}.

\emph{Part~\ref{part:linear}.}
Over fields of even degree we prove a version of Theorem~\ref{thm:main-thm} for groups with a common multiplier (Theorem~\ref{thm:canonical-common-construction}).
We induct on the dimension of the derived group, simultaneously for all weights and fields of even degree.
Shimura cohomology gives the spin representation for stable data regular on each constituent.
Remark~\ref{rem:KS24-normalization} corrects the value of $N_\infty$ for even $n$ in \cite[(9.4)]{KS-GSO}.
Proper endoscopic sources have smaller derived group, and congruences on compact inner forms allow us to return to the original weight.

\emph{Part~\ref{part:eigenvariety}.}
Still over fields of even degree, suppose $n\ge2$ and $\pi$ is cuspidal with Iwahori invariants above $\ell$.
For any scalar weight we can deform $\pi^{\Cnorm}$ on the quasi-split eigenvariety of \cite[Theorem~\ref{QS-thm:QS-automorphic}]{QS}.
At the approximating points the standard monodromy group contains the pointwise stabilizer $\SO_{2n}$ of a non-isotropic line.
This lets us realize the linear spin representation of Theorem~\ref{thm:main-thm}, the standard representation and the Clifford norm in a single copy of $\GSpin_{2n+1}$.
Passing to the limit gives Theorem~\ref{thm:group-valued} at Iwahori level above $\ell$.

\emph{Part~\ref{part:induction}.}
We now induct on rank over all totally real fields, treating even orthogonal groups before symplectic groups at each rank.
For stable regular data we use auxiliary symplectic packets, solvable base change and Iwahori-fixed vectors
\cite[Theorem~\ref{BC-thm:BC-base-change}\textup{(i)} and Corollary~\ref{BC-cor:real-adjusted-packet-selection}]{BC}.
Theorem~\ref{thm:group-valued} already applies in the auxiliary rank $n+1$.
Interpolation over fields of even degree and quadratic descent give Theorem~\ref{thm:group-induction-criterion}, which together with the low-rank cases of Proposition~\ref{prop:initial-cases} proves the three assertions.

Appendix~\ref{app:KSZ} proves the stable elliptic identity \cite[(9.2.2.1)]{KSZ} needed in \S\ref{s:cohomology-Shimura} for central extensions of $\Res_{F/\Q}H_0$ when $[F:\Q]>1$.

\subsection*{Acknowledgments}
We are deeply grateful to Laurent Clozel, who, in private discussions with A.K.\ about the unpublished 280-page AI-generated draft described in \S\ref{s:intro}, encouraged us to complete and publish our own work nonetheless.
We thank Vytautas Pa\v{s}k\=unas for discussions on the eigenvariety arguments, and Olivier Ta\"ibi and the many other people with whom we have discussed this project over the years.
A.K. was supported by the Dutch Research Council (NWO) through Vidi grant VI.Vidi.193.053.
S.W.S. is partially supported by NSF grant DMS-2401353 and NSF RTG grant DMS-2342225.

\section{Notation and conventions}\label{sec:notation}
Classical groups are split unless otherwise indicated.
For a number field $F$ write $\A_F$ for its adeles, $\Gamma_F\coloneqq\Gal(\overline F/F)$ and $\Gamma_{F,S}$ for the Galois group of the maximal extension unramified at finite places outside $S$.
Write $W_F$ for the Weil group, $S_\infty$ for the archimedean places and $f(w/v)$ for the residue degree of a finite place $w$ above $v$.
At a finite place $v$ we use $F_v,\mathcal O_{F_v},\varpi_v,q_v,I_v$ for the completion, its ring of integers, a uniformizer, the residue cardinality and inertia.
We normalize $|\varpi_v|_v=q_v^{-1}$.
At a complex place $w$ the local norm is $|z|_w=|z|^2=z\bar z$.

Local reciprocity sends $\varpi_v$ to geometric Frobenius $\Frob_v$.
For an algebraic Hecke character $\chi$ write $\chi_\ell$ for its $\ell$-adic character, with $\chi_\ell(\Frob_v)=\iota\chi_v(\varpi_v)$ at unramified $v\nmid\ell$.
For a local unramified character we also write $\chi_v(\Frob_v)$ for $\chi_v(\varpi_v)$, without any algebraicity assumption.
Thus the cyclotomic character satisfies $\varepsilon_\ell(\Frob_v)=q_v^{-1}$ for $v\nmid\ell$.
We give $\C_\ell(i)$ Hodge--Tate weight $-i$, so $\varepsilon_\ell$ has weight $-1$.
For de Rham representations the weights are the jumps of the decreasing filtration, as in \cite[\eqref{QS-eq:HT-convention}]{QS}.
We use the fixed isomorphism $\iota:\C\simeq\overline\Q_\ell$ throughout.
A coefficient field $L$ is a finite extension of $\Q_\ell$, enlarged as needed, or any field of characteristic zero in purely algebraic statements.

\subsection{Symplectic, orthogonal, and Clifford groups}\label{ss:global-gsp}
We follow \cite[Notation]{KS-GSp} and \cite[\S3]{KS-GSO}, except that $\operatorname{pr}$ below is twisted conjugation.
On odd elements it is the negative of the map $\operatorname{pr}^\circ$ of \cite[Lemma~3.1(i)]{KS-GSO}.
For a symplectic space $V$ of dimension $2n$, the multiplier $\simil:\GSp(V)\to\G_m$ has kernel $\Sp(V)$ and sends $zI$ to $z^2$.
For $\GSp_{2n}$ take the antidiagonal form, upper triangular Borel and diagonal torus
\[
 (c,t_1,\ldots,t_n)\longmapsto\diag(t_1,\ldots,t_n,ct_n^{-1},\ldots,ct_1^{-1}),\qquad \simil(c,t)=c,
\]
with coordinate characters $e_0,e_1,\ldots,e_n$.
The character $(k_0;k_1,\ldots,k_n)$ sends $(c,t)$ to $c^{k_0}\prod_i t_i^{k_i}$ and has scalar weight $2k_0+\sum_i k_i$.
The positive roots $e_i-e_j$, $e_i+e_j-e_0$ ($i<j$) and $2e_i-e_0$ have half-sum
\begin{equation}\label{eq:rho}
 \rho=\left(-\frac{n(n+1)}4;n,n-1,\ldots,1\right).
\end{equation}
The dual group of $\GSp_{2n}$ is $\GSpin_{2n+1}$.

Now let $(V,q)$ be a nondegenerate quadratic space over $L$ of dimension $m$.
Write $b_q(v,w)\coloneqq q(v+w)-q(v)-q(w)$, $\SO(V,q)\coloneqq\ker(\det|_{\OO(V,q)})$ and $\GSO(V,q)\coloneqq\GO(V,q)^\circ$.
For $m$ even the multiplier on $\GSO(V,q)$ has kernel $\SO(V,q)$.
For split $\GSO_{2n}$ use the same diagonal torus as for $\GSp_{2n}$.
Omitting the roots $2e_i-e_0$ gives $\rho=(-n(n-1)/4;n-1,n-2,\ldots,0)$ in type $D_n$.
In the quasi-split case we use these coordinates after base change to a splitting field.

In the graded Clifford algebra $C(V,q)=C^0(V,q)\oplus C^1(V,q)$ we take $v^2=q(v)$.
Let $\alpha$ denote the grading involution and $*$ the anti-involution reversing products of vectors.
Put
\begin{align*}
 \GPin(V,q)&\coloneqq\{x\in C(V,q)^\times:x\text{ homogeneous},\ \alpha(x)Vx^{-1}=V\},\\
 \GSpin(V,q)&\coloneqq\GPin(V,q)\cap C^0(V,q)^\times.
\end{align*}
Twisted conjugation $\operatorname{pr}(x)v\coloneqq\alpha(x)vx^{-1}$ gives exact sequences
\begin{equation}\label{eq:clifford-exact}
 1\to\G_m\to\GPin(V,q)\xrightarrow{\operatorname{pr}}\operatorname O(V,q)\to1,\qquad
 1\to\G_m\to\GSpin(V,q)\xrightarrow{\operatorname{pr}}\SO(V,q)\to1,
\end{equation}
surjective on $L$-points by Hilbert's Theorem~90.
The Clifford norm $\cN(x)\coloneqq xx^*$ satisfies $\cN(z)=z^2$ on scalars and gives
\begin{equation}\label{eq:Gm-GSpin-SO}
1\longrightarrow\Spin(V,q)\longrightarrow\GSpin(V,q)\xrightarrow{\cN}\G_m\longrightarrow1.
\end{equation}

Assume $C(V,q)$ is split, as over $\overline L$ or for the form
\[
 q_m^{\mathrm{spt}}(x)\coloneqq\sum_{i=1}^{\lfloor m/2\rfloor}x_ix_{m+1-i}
 +\begin{cases}0&m\text{ even},\\ x_{(m+1)/2}^2&m\text{ odd}.\end{cases}
\]
On an irreducible Clifford module $S$ (for instance $\bigwedge^\bullet W$ if $V=W\oplus W^\vee$), multiplication gives
\[
 \spin:\GPin(V,q)\longrightarrow\GL(S),\qquad \dim_L S=2^{\lfloor m/2\rfloor},
\]
independent of the choice of $S$ on $\GSpin(V,q)$ when $m$ is odd.

For $m=2n$, the center of $C^0(V,q)$ is the quadratic \'etale algebra of $(-1)^n\det(q)$.
If this discriminant is a square in $L$, the two central idempotents give
\[
 S=S^+\oplus S^-,\qquad \dim S^\pm=2^{n-1}.
\]
Otherwise the decomposition is defined over the discriminant field.
Odd elements of $\GPin(V,q)$ interchange the half-spin modules, as does the nontrivial diagram action in ${}^L\GSO_{2n}^{D/F}$.
We always use $\spin$ for the full representation, with restriction $\spin^+\oplus\spin^-$ in even dimension.

Write $\std$ for $\operatorname{pr}$ followed by the defining representation and $P:\GL(S)\to\PGL(S)$ for the quotient.
Scalars act on $S$ with weight one.
Thus $P\circ\spin$ on $\GSpin(V,q)$ descends to a faithful projective representation $\overline{\spin}$ of $\SO(V,q)$.
For $m$ even it extends to $\OO(V,q)$ by~\eqref{eq:clifford-exact}.
On $\GSpin_{2n+1}$, only $\spin$ among $\spin,\std,\cN$ is faithful.

Fix compatible pinnings and put ${}^LH\coloneqq\widehat H\rtimes W_F$.
When identifying an endoscopic extension with ${}^LH$, we fix an $L$-isomorphism over $W_F$ inducing the identity on $\widehat H$.
On each even-dimensional dual space $V$ choose a unit vector $\varepsilon_V$ whose reflection induces the pinned diagram involution $\vartheta$ (the coordinate swap in dimension two).
For $q_{2n}^{\mathrm{spt}}$ we may take $\varepsilon_V\coloneqq i(f_n-f_{n+1})$ in the standard basis $(f_j)$, with $i^2=-1$ and the corresponding pinning.
Thus $\varepsilon_V^2=\cN(\varepsilon_V)=1$.
For discriminant character $\delta$ we evaluate $\spin$, $\std$ and $\cN$ on the $L$-group via
\[
 (g,w)\longmapsto g\varepsilon_V^{(1-\delta(w))/2}\in\GPin(V).
\]
In particular, $\det\std(g,w)=\delta(w)$ and $\cN(g,w)=\cN(g)$.

For $r:\Gamma\to H(L)$ let $G_r$ be the Zariski closure of $r(\Gamma)$.
We use $H^\circ$ for the algebraic identity component and $H(\R)^0$ for the identity component in the real topology.

\subsection{Automorphic normalization and regularity}\label{ss:normalization}
We abbreviate \emph{essentially discrete} to \emph{discrete}.
This means discrete modulo the center after a twist by a real power of $|\simil|$, or an automorphic character for a torus.
For a discrete representation $\pi$ of $G(\A_F)$ put
\begin{equation}\label{eq:LC}
 \pi^{\Cnorm}\coloneqq \pi|\simil|^{-a_G},\qquad
 a_G\coloneqq \begin{cases}n(n+1)/4,&G=\GSp_{2n},\\n(n-1)/4,&G=\GSO_{2n}^{D/F}.\end{cases}
\end{equation}
Take $H\coloneqq(\Res_{F/\Q}G)_\R$, a maximal compact subgroup $K_H\subset H(\R)$ and the maximal split central torus $A_H$ of $H$.
Put $K_H^\dagger\coloneqq K_H^0 A_H(\R)^0$.
For an irreducible algebraic coefficient $\xi$ of central character $\omega_\xi$, we require
\[
 \omega_{\pi^{\Cnorm},\infty}=\omega_\xi^{-1}\quad\text{on }Z_H(\R),\qquad
 H^j(\Lie H(\C),K_H^\dagger;\pi^{\Cnorm}_\infty\otimes\xi)\ne0
 \quad\text{for some }j.
\]
We then call $\pi^{\Cnorm}$ cohomological and $\pi$ L-cohomological.
The central character condition makes the cochain complex unchanged if $K_H^\dagger$ is enlarged to $K_H^0 Z_H(\R)$, since the center acts trivially on the tensor product and on the Lie algebra.
We use the same convention for inner forms and groups with common multiplier. The coefficient of $\pi$ means that of $\pi^{\Cnorm}$.

At an unramified finite place $v$ define
\begin{equation}\label{eq:spin-poly}
 P_{\pi,v}(X)\coloneqq \det(1-X\,\iota\spin(c_v(\pi))).
\end{equation}
Let $\lambda_y\coloneqq(\lambda_{1,y},\ldots,\lambda_{n,y})$ be the noncentral coordinates of the highest weight of $\xi$ on a nontoric factor at a real place $y$.
The following conditions apply at every such $y$ and on each such factor.

\emph{Regularity} \textup{(reg)} means strict dominance. Suppressing $y$, we require
\[
 \lambda_1>\cdots>\lambda_n>0\quad(C_n),\qquad
 \lambda_1>\cdots>\lambda_{n-1}>|\lambda_n|\quad(D_n).
\]

\emph{Standard regularity} means that the infinitesimal character has distinct eigenvalues in $\std$.
They are $\pm h_i$, together with $0$ in type $C_n$, where
\[
 h_i\coloneqq\begin{cases}\lambda_i+n+1-i & (C_n),\\
 \lambda_i+n-i &(D_n).\end{cases}
\]
This condition is automatic in type $C_n$ and amounts to $\lambda_n\ne0$ in type $D_n$.

The cocharacter $\simil^\vee$ dual to $\simil$ sends $z$ to the scalar $z$ in the Clifford algebra.
It acts by $z$ on $\spin$, trivially on $\std$ and by $z^2$ under $\cN$.
Hence for either type~\eqref{eq:LC} gives
\begin{gather}
 \spin(c_v(\pi))=q_v^{-a_G}\spin(c_v(\pi^{\Cnorm})),\qquad
 \std(c_v(\pi))=\std(c_v(\pi^{\Cnorm})),\notag\\
 \cN(c_v(\pi))=q_v^{-2a_G}\cN(c_v(\pi^{\Cnorm})),\label{eq:normalization}
\end{gather}
with rational powers of $q_v$ evaluated in $\C$ before applying $\iota$.

\smallskip\noindent\emph{Central characters.}
Let $\pi$ be L-cohomological with coefficient $\xi$ and central character
$\omega_\pi$. If $W_y$ is the scalar weight of $\xi_y$, then
\[
 \omega_{\pi^{\Cnorm},\infty}((r_y I)_y)=\prod_y r_y^{-W_y}\qquad(r_y>0).
\]
The left side is trivial on a finite-index subgroup of the totally positive
units, so $W_y=W$ is independent of $y$ by Dirichlet's unit theorem.
On the diagonal scalars put
$\chi_\pi\coloneqq\bigl(\omega_{\pi^{\Cnorm}}|_{\A_F^\times}\bigr)|\cdot|^W$.
It is trivial on $(F\otimes_\Q\R)^{\times,0}$, so it factors through a
narrow ray class group and has finite order.

Since $\simil(zI)=z^2$, the twist $\pi^{\Cnorm}|\simil|^{W/2}$ has
scalar character $\chi_\pi$. For the groups $J$ of
\S\ref{ss:endo-hyper-endo-data} this makes the full central character
unitary. Indeed, for $z\in Z_J(\A_F)$ the element
$z^2(\simil(z)I)^{-1}$ lies in a product of CM norm-one tori,
which are compact modulo rational points.
We undo the twist after the spectral arguments. For odd $W$ it need
not preserve algebraic coefficients.

For $G=\GSp_{2n}$ the scalars form the whole center.
By~\eqref{eq:LC} and our convention for geometric Frobenius,
\begin{equation}\label{eq:central-avatar}
 \omega_\pi=\chi_\pi|\cdot|^{2a_G-W},\qquad
 \omega_{\pi,\ell}=\chi_{\pi,\ell}\varepsilon_\ell^{\,2a_G-W}.
\end{equation}
Here $2a_G-W\in\Z$. Since $\cN$ is dual to the inclusion of the
scalars, $\omega_{\pi,\ell}(\Frob_v)=\iota\cN(c_v(\pi))$ at every
good place $v$.

\subsection{Ramification sets and levels}\label{ss:ramification-conventions}
Let $\Sigma_{\mathrm{bad},\Q}(\pi)$ consist of the primes ramified in $F$ and the rational primes below places where $G$, its discriminant extension, $\pi$ or its central character is ramified.
Write $\Sigma_{\mathrm{bad}}(\pi)$ for all places above these primes and $\Sigma_\ell$ for the places above $\ell$.
Put
\[
 S_\pi\coloneqq S_\infty\cup\Sigma_\ell\cup\Sigma_{\mathrm{bad}}(\pi).
\]
For a group with common multiplier we include all factor discriminants and norm fields in $S_\sigma$. Since the normalizing twist is unramified at all finite places, $S_{\sigma^{\Cnorm}}=S_\sigma$.

We choose the initial level hyperspecial at every $v\notin S_\pi$.
If neatness requires a larger working set $S\supset S_\pi$, the good places are still those outside $S_\pi$.
We will recover compatibility at the added primes.

\section{Endoscopic and automorphic framework}\label{s:prelim-endoscopy}
Our $\sigma$ is denoted by $\sigma^{\mathrm L}$ in \cite{BC}, where $\mathscr A_{\disc}(H)_\xi$ consists of the discrete $\xi$-cohomological representations $\sigma^{\Cnorm}$.
We use the transfer and base change theorems of \cite{BC} under the spectral stability condition \textup{(ST)}.
Before verifying stability we use the alternatives in \cite[Propositions~\ref{BC-prop:ordinary-local-source-alternative} and~\ref{BC-prop:quadratic-local-source-alternative}]{BC}, which allow a proper endoscopic source.

\subsection{Common-multiplier groups, Clifford embeddings, and regularity}\label{ss:endo-hyper-endo-data}
Let $r,s\geq0$ with $r+s\geq1$.
For $1\leq i\leq r$, let $G_i$ be a symplectic similitude group or a quasi-split even orthogonal similitude group of rank at least two in the orthogonal case.
For CM quadratic extensions $D'_j/F$ take $T_j\coloneqq\Res_{D'_j/F}\G_m=\GSO_2^{D'_j/F}$ with multiplier $N_{D'_j/F}$.
Inside $\widetilde J\coloneqq\prod_{i=1}^r G_i\times\prod_{j=1}^s T_j$ put
\[
 J\coloneqq \bigl\{((g_i),(t_j))\in\widetilde J:\text{all }\simil(g_i)\text{ and }N_{D'_j/F}(t_j)\text{ coincide}\bigr\}.
\]
Embedding $C_{r+s}\coloneqq \{(z_k)\in\G_m^{r+s}:\prod_k z_k=1\}$ into the Clifford and diagonal toric scalars gives the dual exact sequence \cite[Lemma~\ref{BC-lem:dual-common}]{BC}
\[
 1\longrightarrow C_{r+s}\longrightarrow\prod_{i=1}^r\widehat G_i\times\prod_{j=1}^s\widehat T_j\longrightarrow\widehat J\longrightarrow1.
\]
For a single classical factor $G$ and a CM quadratic extension $D/F$ we call
\[
 J(G,D)\coloneqq G\times_{\G_m}\Res_{D/F}\G_m
\]
a \emph{basic CM pair}.
Let $V=V_1\perp\cdots\perp V_m$, with $\dim V_k>0$ and at most one $V_k$ of odd dimension.
The even Clifford subalgebras commute, so multiplication induces a homomorphism $\prod_k\GSpin(V_k)\to\GSpin(V)$ with kernel $C_m$.
By \cite[Lemma~\ref{BC-lem:spin-tensor}]{BC}, the pullback of $\spin_V$ is
\begin{equation}\label{eq:GSpin-GL-commutative-diagram}
 \bigotimes_k\spin_{V_k},\qquad \dim\spin_V=2^{\sum_k\lfloor\dim V_k/2\rfloor}.
\end{equation}

Write $r_J$ for the tensor product of the full spin representations of the classical factors and the two-dimensional representations of the $L$-groups of the tori.
On the latter, $(a,b)\in\widehat T_j$ acts by $\diag(a,b)$ and the nontrivial element of $\Gal(D'_j/F)$ swaps the basis vectors.
Use the unit vectors of \S\ref{ss:global-gsp} for the Weil action in \cite[Proposition~\ref{BC-prop:clifford-central-comparison}]{BC}.
For a representation $\sigma$ of $J(\A_F)$ put $a_J\coloneqq\sum_i a_{G_i}$ and $\sigma^{\Cnorm}\coloneqq\sigma|\simil|^{-a_J}$.

As in \cite[\S\ref{BC-ss:global-gsp}]{BC}, comparisons on even orthogonal factors of rank at least two allow conjugation by $\vartheta$ independently at each place, unless a representative is specified.
This preserves the $r_J$-polynomial and the conjugacy class in $\mathcal H_J$ of Definition~\ref{def:finite-source-model}.
When twisting a parameter we take the actual local parameter before passing to this orbit.
An endoscopic datum $(H,\mathcal H,s,\eta)$ of $G$ is \emph{ordinary} if it is untwisted with trivial coefficient character.
It is \emph{elliptic} if $(Z(\widehat H)^{\Gamma_F})^\circ\subset Z(\widehat G)$
\cite[\S2.1]{KottwitzShelstad}, \cite[\S2.1]{Xu-GSpGSO}.

In a classical block decomposition let $V_-$ be the $(-1)$-eigenspace of the classical image of $s$, with normalized Clifford volume $u_-$ and discriminant character $\delta_-$.
Let $R(w)$ be the operator on the dual quadratic space giving the blockwise Weil action.
Its induced action on the Clifford algebra satisfies
\begin{equation}\label{eq:block-coefficient-character}
R(w)\cdot u_-=\det(R(w)|_{V_-})u_-=\delta_-(w)u_-,
\end{equation}
so the coefficient character of this block is $\delta_-\circ\simil$.
Writing $G(\cdots)$ for the group with common multiplier, the proper ordinary elliptic groups are, up to block order \cite[\S\ref{BC-ss:endo-hyper-endo-data}]{BC},
\[
\begin{array}{lll}
 \GSp_{2n} & G(\Sp_{2a}\times\SO_{2b}) & a\geq0,\ b\geq2,\\
 \GSO_{2n}^{D/F} & G(\SO_{2a}\times\SO_{2b}^{D/F}) & a\geq2,\ b\geq1,
\end{array}
\]
where $a+b=n$ and $b\geq2$ also in the second row if $D$ is split.
For $a=0$ the first row denotes $\GSO_{2n}$.

For a group $J$ with common multiplier the decompositions take place within each classical factor and preserve the CM norm tori.
Every proper iterated ordinary elliptic group $H$ satisfies $\dim H_{\der}<\dim J_{\der}$, as does any proper Levi of $J$
\cite[Proposition~\ref{BC-prop:ordinary-clifford-inventory} and Lemma~\ref{BC-lem:complexity}]{BC}.

We call a classical factor \emph{real elliptic} if at every real place it has a maximal torus elliptic modulo the center, and call $J$ \emph{real elliptic} if all its classical factors are.
This is automatic for $\GSp_{2n}$ and is condition~\eqref{eq:real-discriminant} for $\GSO_{2n}^{D/F}$.
If $J$ is real elliptic and the representation of $J(\A_F)$ is cohomological, every contributing unitary source is again real elliptic.
Rank-one orthogonal blocks are CM norm tori, and no unitary proper Levi term contributes
\cite[Lemma~\ref{BC-lem:archimedean-closure}, Proposition~\ref{BC-prop:unitary-block-ellipticity} and Corollary~\ref{BC-cor:nonregular-ordinary-sources}\textup{(a)}]{BC}.

Write $\eta(1,w)=m_\eta(w)\rtimes w$ for a block embedding $\eta:{}^LH\to{}^LG$.
For the next two assertions assume that $m_\eta$ factors through a finite Galois quotient.

\emph{Weights.}
Suppose $\pi^{\Cnorm}$ has infinitesimal character $\kappa_G+\rho_G$ with $\kappa_G$ dominant integral.
Let $\sigma^\flat$ on $H$ have infinitesimal character mapping to that of $\pi^{\Cnorm}$ under $\eta$.
Choose $w$ in the Weyl group of $G$, enlarged in type $D$ by the pinned diagram involutions, so that $w(\kappa_G+\rho_G)$ represents the infinitesimal character of $\sigma^\flat$ in the $H$-dominant chamber.
Put $\nu_H\coloneqq w(\kappa_G+\rho_G+a_Ge_0)$.
By \cite[Proposition~\ref{BC-prop:block-coefficient-lattice}]{BC}, $\kappa_H\coloneqq\nu_H-a_He_0-\rho_H$ is dominant integral and is regular if $\kappa_G$ is.

To compare with $\pi$, use the same twist on both groups. Put
\[
 \sigma\coloneqq\sigma^\flat|\simil|^{a_G},\qquad
 \sigma^{\Cnorm}=\sigma|\simil|^{-a_H}=\sigma^\flat|\simil|^{a_G-a_H}.
\]
Thus $\sigma$ has infinitesimal character $\nu_H$ and $\sigma^{\Cnorm}$ has infinitesimal character $\kappa_H+\rho_H$.

\emph{Central twists.}
If $\eta$ is an ordinary block embedding, then $\eta=\eta_0\circ t_z$ for the canonical embedding $\eta_0$ and a finite-image cocycle $z\in Z^1(W_F,Z(\widehat H))$
\cite[Proposition~\ref{BC-prop:clifford-central-comparison}]{BC}. Thus
\begin{equation}\label{eq:central-source-spin}
r_G\circ\eta\simeq r_H\circ t_z,\qquad t_z(h,w)\coloneqq(hz(w),w).
\end{equation}
The automorphic character $\Omega_z$ of $H(\A_F)$ corresponding to $[z]$ has finite order, is trivial on $H(F_\infty)^0$ and satisfies
$c_v(\sigma\otimes\Omega_z)=z(\Frob_v)c_v(\sigma)$ at unramified places \cite[Lemma~\ref{BC-lem:dual-central-character}]{BC}.

\begin{definition}\label{def:source-regularity}
A coefficient is \emph{regular on each constituent} if it satisfies \textup{(reg)} and standard regularity and, at each real embedding, its infinitesimal character has distinct weights in each irreducible constituent of $r_J|_{\widehat J}$.
\end{definition}

\subsection{Euler--Poincar\'e functions, localization, and spectral stability}\label{ss:setup}

Let $H/\R$ be connected reductive with an elliptic maximal torus modulo $A_H$.
Use $K_H^\dagger$ as in \S\ref{ss:normalization} and put $\mathfrak h\coloneqq\Lie H_\C$, $q(H)\coloneqq\tfrac12\dim_\R(H(\R)/K_H^\dagger)$.
For an irreducible algebraic $\xi$ and finite-length admissible $\delta$ of central character $\omega_\xi^{-1}$ on $Z_H(\R)$ put
\[
 \EP_\xi(\delta)\coloneqq \sum_j(-1)^j\dim H^j(\mathfrak h,K_H^\dagger;\delta\otimes\xi).
\]
Fix a Haar measure on $H(\R)/Z_H(\R)$.
For this measure and central character choose an Euler--Poincar\'e function $f_\xi^H$ normalized by $\Tr\delta(f_\xi^H)=\EP_\xi(\delta)$ as in \cite[Appendix~A]{KS-GSp}.
Across real inner forms with discrete series, the functions $f_\xi^H$ have matching stable orbital integrals up to a fixed nonzero scalar \cite[Lemma~A.11]{KS-GSp}, \cite[Lemma~\ref{BC-lem:common-ep-matching}]{BC}.

Over $F$ fix central character data, measures, transfer factors and a finite set $S\supset S_\infty$ outside which $H$ and the level are unramified.
The set $S$ need not contain all of $V_{\mathrm{ram}}$ of \cite[Chapter~VI, \S\S1.1, 1.10]{MoeglinWaldspurgerX}, by \cite[Lemma~\ref{BC-lem:spherical-transfer-unramified-place} and Proposition~\ref{BC-prop:invariant-stabilization}]{BC}.

Write $c\coloneqq(\omega,\zeta,(c_v)_{v\notin S})$ for the central character, archimedean infinitesimal character and full Satake classes, and $c_\tau$ for the datum of $\tau$.
At fixed level and coefficient only finitely many discrete cohomological representations contribute.
We localize the discrete trace $R^H_{\disc}$, the invariant distribution $I^H_{\disc}$ and the stable distribution $S^H_{\disc}$ at $c$ by spherical Hecke operators outside $S$.
By \cite[Proposition~\ref{BC-prop:invariant-stabilization}]{BC},
\begin{equation}\label{eq:stabilization}
 I^H_{\disc,c}(f)=\sum_{\mathfrak e\in\mathcal E_{\el}(H)}\iota(H,\mathfrak e)S^{H^{\mathfrak e}}_{\disc,c}(f^{\mathfrak e}),
\end{equation}
where $\mathcal E_{\el}(H)$ indexes elliptic endoscopic data and the quasi-split inner form $H^*$ gives the principal term with $\iota(H,H^*)=1$.

For spectral stability take $G$ quasi-split with common multiplier, replacing an inner form by its quasi-split form, and take $c$ in L-normalization.

\begin{definition}[Spectral stability {\cite[Definition~\ref{BC-def:spectral-stability}]{BC}}]\label{def:spectral-stability}
Condition \textup{(ST$(c)$)}, or \textup{(ST)}, excludes a proper spectral source matching $c_v$ at almost every finite place, with the diagram convention of \S\ref{ss:endo-hyper-endo-data}.
The sources are discrete data on proper iterated ordinary elliptic endoscopic groups and proper Levi terms for these groups or $G$ itself.
They must match the central and infinitesimal characters and be unitary after the same real multiplier twist.
In passing to a canonical embedding one allows an arbitrary continuous central cocycle, including its effect at infinity.
\end{definition}

For a discrete L-cohomological $\tau$ on $H$ we test \textup{(ST)} at $c_\tau$ and localize the cohomological trace at $c_{\tau^{\Cnorm}}$.
Twisting the target and all its sources by $|\simil|^{-a_H}$ carries the first datum to the second and preserves the matching conditions.
Suppose $\tau$ has nonzero invariants under a product $K_p$ of hyperspecial subgroups above a rational prime $p$, and fix $K_p$.

\begin{definition}\label{def:away-p}
To \emph{localize away from $p$} at $\tau$ is to retain the discrete L-cohomological representations with the same coefficient, the same finite components away from $p$, and nonzero $K_p$-invariants.
\end{definition}
There are only finitely many.
For an inner form of a single classical factor or a basic CM pair, all the retained representations have the central character of $\tau$.
Indeed, the coefficient fixes it at infinity and the finite components fix it away from $p$.
Here $Z_H$ is $\G_m$ or its product with a quadratic norm-one torus, so $Z_H(F)$ is dense in $\prod_{v\mid p}Z_H(F_v)$ by weak approximation.
The ratio of the central characters above $p$ is trivial on this dense subgroup.
Thus \textup{(ST)} passes from $\tau$ to every retained representation.

\part{The linear spin representation}\label{part:linear}
We first prove Theorem~\ref{thm:main-thm} over fields of even degree.
Sections~\ref{s:shimura-forms}--\ref{s:geometric-recovery} construct the Galois representation in Shimura cohomology under stability, regularity and a local supercuspidality hypothesis.
Sections~\ref{s:pseudocharacters} and~\ref{s:congruences} give the congruences needed to vary the weight and the local representation.
Section~\ref{s:construction-main} combines these results by induction on $\dim J_{\der}$.

\section{Shimura forms and real packet cohomology}\label{s:shimura-forms}
We use Shimura varieties for a single similitude group and for its product over $\G_m$ with a CM norm torus.
The torus leaves the symmetric domain unchanged but can change both the reflex field and the size of the real packet.

\subsection{Orthogonal and common-multiplier Shimura data}\label{ss:orthogonal-realization}
Let $F$ be totally real.
Write $D/F$ for the discriminant extension of $\GSO_{2n}^{D/F}$, with $D=F$ in the split case, and $\delta$ for the associated character.
At a real place $y$, the condition
\begin{equation}\label{eq:real-discriminant}
 \delta_y(-1)=(-1)^n
\end{equation}
is equivalent to the existence of an elliptic maximal torus in $\SO_{2n}^{D/F}$ for $n\geq2$, and to compactness of $\SO_2^{D/F}(F_y)$ for $n=1$ \cite[Lemma~\ref{BC-lem:real-discriminant}]{BC}.
If it holds at all real places, $D$ is $F$ or totally real quadratic for even $n$, and CM for odd $n$.

Assume for the moment that $n\geq3$ and that~\eqref{eq:real-discriminant} holds at every real place.
Fix a real place $y$ and a finite place $q$ of $F$.
Put $G\coloneqq\GSO_{2n}^{D/F}$.
Write $\GSO^J_{2n}$ for the real form with derived group $\SO^*(2n)$ of \cite[\S8]{KS-GSO} and $h_\pm$ for the homomorphisms of \cite[\S9]{KS-GSO}.

\begin{proposition}\label{prop:orthogonal-realization}\leavevmode\par\nobreak
\GSpPart{i} There is an inner form $H^{\mathrm{sh}}$ of $G$ isomorphic to $\GSO^J_{2n}$ at $y$, compact modulo center at the other real places and quasi-split at every finite place except possibly $q$.

\GSpPart{ii} Each $h_\pm$ at $y$, extended trivially at the other real places, defines a Shimura datum of abelian type for $\Res_{F/\Q}H^{\mathrm{sh}}$ of dimension $n(n-1)/2$.
Its reflex field is the image of $D$ under an embedding extending $y$.
The Shimura varieties are projective if $[F:\Q]>1$.
\end{proposition}
\begin{proof}
\textup{(i)}\enspace Put $Z_{\mathrm{sc}}\coloneqq Z(\widehat{G_{\mathrm{ad}}})=Z(\Spin_{2n})$.
A family of local inner classes, almost all trivial, is global if and only if its invariants sum to zero on $Z_{\mathrm{sc}}^{\Gamma_F}$ \cite[(8.6), proof of Lemma~8.3]{KS-GSO}.
At a finite place $v$ the invariant map is a bijection
\[
 H^1(F_v,G_{\mathrm{ad}})\simeq\Hom(Z_{\mathrm{sc}}^{\Gamma_v},\Q/\Z).
\]
Both real forms required in~\textup{(i)} occur by~\eqref{eq:real-discriminant} and \cite[Lemma~8.1(i)]{KS-GSO}.
Prescribe these classes and the trivial class at finite $v\ne q$.
Restriction from $Z_{\mathrm{sc}}^{\Gamma_q}$ to $Z_{\mathrm{sc}}^{\Gamma_F}$ is surjective on characters, so we can cancel the real invariants at $q$.
Twisting by the resulting adjoint cocycle preserves the center and multiplier.

\GSpPart{ii} At $y$, $\Int(h_\pm(i))$ is a Cartan involution on the adjoint group and $\Ad\circ h_\pm$ has weights $(1,-1),(0,0),(-1,1)$ \cite[Lemma~9.1]{KS-GSO}.
At every other real place the adjoint group is compact.
Since $n\geq3$, $G_{\mathrm{ad}}$ is absolutely simple, so $\Res_{F/\Q}H^{\mathrm{sh}}_{\mathrm{ad}}$ is $\Q$-simple.
This gives a Shimura datum of abelian type with domain $\SO^*(2n)/U(n)$ of dimension $n(n-1)/2$ \cite[proof of Lemma~9.3(i)]{KS-GSO}.

The cocharacter is noncentral only at $y$, so its conjugacy class has stabilizer contained in $\Gamma_F$ via $y$.
The outer automorphism exchanges the distinct cocharacter classes of $h_+$ and $h_-$, so the stabilizer is $\Gamma_D$.
If $[F:\Q]>1$, compactness at another real place implies $F$-anisotropy of $H^{\mathrm{sh}}_{\mathrm{ad}}$, hence projectivity \cite[proof of Lemma~9.3(iii)]{KS-GSO}.
\end{proof}

Let $G_1$ be $\GSp_{2n}$ ($n\geq1$) or $\GSO_{2n}^{D/F}$ ($n\geq3$, with~\eqref{eq:real-discriminant} at every real place).
Let $H_1$ be a Shimura inner form of $G_1$ as in \cite[\S7]{KS-GSp} or Proposition~\ref{prop:orthogonal-realization}, with distinguished real place $y$ and possible exceptional finite place $q$.
Write $h_1$ for the Shimura homomorphism and $d$ for the dimension of the symmetric domain.

For a CM quadratic extension $D'/F$ put $T\coloneqq\Res_{D'/F}\G_m$, with multiplier $N_{D'/F}$.
We use two groups
\[
 H\coloneqq
 \begin{cases}
 H_1 & (s=0,\ \text{an individual factor}),\\
 H_1\times_{\G_m}T & (s=1,\ \text{a basic CM pair}).
 \end{cases}
\]
Take $h\coloneqq h_1$ for $s=0$ and $h\coloneqq(h_1,h_T)$ for $s=1$, where $h_T(z)\coloneqq z$ or $\bar z$ in $T(F_y)\simeq\C^\times$ and $h_T$ is trivial elsewhere.
Put $\mathcal H\coloneqq\Res_{F/\Q}H$.
Let $\mu$ be the cocharacter of $h$ and $X_\mu$ the $\mathcal H(\R)$-conjugacy class of $h$.
Write $r_\mu$ for the representation of $\widehat H$ of highest weight $\mu$ at $y$.

\begin{proposition}[Shimura data]\label{prop:toric-common-shimura}\leavevmode\par\nobreak
\GSpPart{i} The pair $(\mathcal H,X_\mu)$ is a Shimura datum of abelian type of dimension $d$.
The Shimura varieties are projective if $[F:\Q]>1$.
At finite places $H$ is quasi-split outside $q$.
At such a place $H$ is unramified if $G_1$ and, for $s=1$, $T$ are unramified.

\GSpPart{ii} The representation $r_\mu$ is the spin or chosen half-spin representation of $\widehat G_1$, tensored for $s=1$ with the chosen character of $\widehat T$.
The field fixed by the stabilizer of its highest weight is the reflex field of $(\mathcal H,X_\mu)$.
It is the reflex field of $(\Res_{F/\Q}H_1,h_1)$ for $s=0$ and, for $s=1$, its compositum with the image of $D'$ under an embedding extending $y$.
Varying the half-spin and torus choices gives all irreducible constituents of $r_H|_{\widehat H}$, each once.
\end{proposition}
\begin{proof}
It suffices to treat $s=1$.
Both multipliers are $z\bar z$ at $y$ and $1$ elsewhere.
The adjoint group and homomorphism are unchanged, so the Shimura axioms, dimension, abelian type and projectivity follow from the corresponding assertions for $H_1$.
A Borel subgroup $B_1$ gives the Borel $B_1\times_{\G_m}T$ of $H$.
A common unramified splitting field for $G_1$ and $T$ splits $H$ where it is quasi-split.

Two cocharacters of $H_\C$ are conjugate precisely when their projections to both factors are conjugate, since $H(\C)\to H_1(\C)$ is surjective.
The stabilizer of the class of $\mu$ is therefore the intersection of the stabilizer for $h_1$ with $\Gamma_{D'}$, using this embedding of $D'$.
Both representations have scalar weight one, so their tensor product descends through $C_2$.
The constituents are distinct after pullback to $\widehat G_1\times\widehat T$, proving~\textup{(ii)}.
\end{proof}

\subsection{Central data, real packets, and inner-form transfer}
Let $K\subset\mathcal H(\A_f)$ be a sufficiently small compact open subgroup.
Call an algebraic coefficient $\xi$ \emph{automorphically compatible} with $K$ if $\omega_\xi^{-1}$ is the archimedean central character of a discrete automorphic representation with nonzero $K$-invariants.
Write $Z\coloneqq Z_{\mathcal H}$.

\begin{lemma}[Central data for the geometric formula]\label{lem:toric-ksz-central-data}
For every automorphically compatible $\xi$, the coefficient and central data satisfy the hypotheses of \cite[Theorem~8.3.11 and \S9.1]{KSZ}.
\end{lemma}
\begin{proof}
We have $Z_H\simeq\G_m$ for $s=0$ and
\[
 \G_m\times\Res^1_{D'/F}\G_m\xrightarrow{\sim}Z_H,\qquad
 (z,u)\longmapsto(zI,zu)
\]
for $s=1$.
Since the norm-one torus is compact at infinity, the anti-cuspidal central torus of \cite[1.5.4--1.5.8]{KSZ} is
$Z_{\mathrm{ac}}\coloneqq\ker(N_{F/\Q}:\Res_{F/\Q}\G_m\to\G_m)$ in the scalar factor.
Compatibility forces the scalar weights of $\xi$ to be parallel by the
unit argument of \S\ref{ss:normalization}. Thus $\xi|_{Z_{\mathrm{ac}}}=1$
as required in \cite[2.5.5]{KSZ}.

Take $X\coloneqq(Z(\A_f)\cap K)Z(\R)$, $\chi_f\coloneqq1$ and $\chi_\infty\coloneqq\omega_\xi^{-1}$ as in \cite[8.1.2]{KSZ}.
Compatibility implies $\chi|_{X\cap Z(\Q)}=1$.
A maximal real torus containing the image of $h$ centralizes $h(i)$ and is therefore compact modulo $X_\infty=Z(\R)$.
Since $Z(\R)$ is compact modulo $A_{\mathcal H_\R}(\R)$, this torus is elliptic.
This verifies \cite[7.1.11 and 9.1.4~(H1)--(H2)]{KSZ}, also for nonzero endoscopic transfers by \cite[8.2.5 and 9.2.1]{KSZ}.
\end{proof}

Write $H_\infty\coloneqq\mathcal H(\R)$ and, at $y$, put $H_y\coloneqq H(F_y)$ and $k_H\coloneqq[H_y:H_y^0]$.
Use $\mathfrak h$ and $K_H^\dagger$ locally for $H_{F_y}$ as in \S\ref{ss:setup}.
For an irreducible algebraic coefficient $\xi$, let $\mathcal P$ be the discrete-series packet on $H_y$ cohomological for $\xi_y$ with central character $\omega_{\xi_y}^{-1}$.
Write $\mathcal P^0$ for the corresponding packet on $H_y^0$.

\begin{lemma}[Real packet cohomology]\label{lem:common-real-packet}
The action of $H_y/H_y^0$ on $\mathcal P^0$ is free.
We have $k_H=2$ for a single symplectic factor or a single orthogonal factor of even rank, and $k_H=1$ otherwise.
For $\delta\in\mathcal P$,
\[
 |\mathcal P|=\frac{\dim r_\mu}{k_H},\qquad
 \dim H^i(\mathfrak h,K_H^\dagger;\delta\otimes\xi_y)=
 \begin{cases} k_H&i=d,\\0&i\ne d.\end{cases}
\]
Thus $\EP_{\xi_y}(\delta)=(-1)^dk_H$ and the total dimension in degree $d$ is $\dim r_\mu$.
The same formulas hold on $H_\infty$ with coefficient $\xi$.
\end{lemma}
\begin{proof}
Dividing by the positive square root of the multiplier identifies the positive-multiplier subgroup with
$\R_{>0}\times H_{1,\der}(F_y)$, with an extra norm-one circle for $s=1$.
This is connected since the derived group is $\Sp_{2n}(\R)$ or $\SO^*(2n)$.
The norm from $\C^\times$ excludes negative multipliers for $s=1$.
For $s=0$ they occur in $\GSp_{2n}(\R)$ for all $n$ and in $\GSO^J_{2n}(\R)$ precisely for even $n$ \cite[Lemma~8.1(iii)--(iv)]{KS-GSO}.

The centralizer of $h$ in $H_y$ is $K_H^\dagger$ for a suitable choice of $K_H$.
Indeed, on the classical factor it is $\R_{>0}\times U(n)$, and the CM torus adds the norm-one circle \cite[\S7]{KS-GSp}, \cite[Lemmas~9.1 and~9.5]{KS-GSO}.
The central characters cancel in $\delta\otimes\xi_y$, including on the norm-one circle in $K_H^\dagger$.
The connected packet has $\dim r_\mu$ members ($2^n$ in type $C_n$, $2^{n-1}$ in type $D_n$).
Each contributes one line in degree $d$ and nothing else \cite[\S8]{KS-GSp}, \cite[proof of Proposition~9.8]{KS-GSO}.

For $k_H=2$, a representative of the other component negates all compact-torus coordinates of the derived group.
The Harish--Chandra parameter is regular by the $\rho$-shift.
Its coordinates have distinct absolute values and at least one is nonzero, so no permutation in the compact Weyl group $S_n$ has the same effect.
The action on $\mathcal P^0$ is therefore free.
By Clifford theory each orbit gives one member of $\mathcal P$, whose restriction contains each member of the orbit once.
Since $K_H^\dagger\subset H_y^0$, this proves the local formula.
At every other real place the group is connected and compact modulo positive scalars \cite[Lemma~\ref{BC-lem:compact-form-multiplier}]{BC}, contributing one line in degree zero.
\end{proof}

Let $J$ be the quasi-split inner form of $H$ and take $q\mid\ell$.
For $[F:\Q]$ even, let $J^c$ be the inner form compact modulo center at infinity and identified with $J$ at all finite places \cite[Proposition~\ref{BC-prop:low-rank-compact-transfer}\textup{(a)}]{BC}.
All transfers below preserve the coefficient and central character. They commute with the change of normalization since the inner forms have the same exponent $a_J$.
At finite places we use the given identifications of inner forms outside the indicated exceptional set.

\begin{proposition}[Stable transfer]\label{prop:toric-stable-transfer}
Suppose the representation to be transferred is discrete and $\xi$-cohomological, and its L-normalization satisfies \textup{(ST)} of Definition~\ref{def:spectral-stability}.

\GSpPart{i} If $[F:\Q]$ is even, transfer between $J$ and $J^c$ is possible with the same finite components.
For regular $\xi$ the representation on $J$ is cuspidal and, if supercuspidal at $q$, transfers to $H$ away from $q$.

\GSpPart{ii} If $[F:\Q]>1$ and $\xi$ is regular, a representation $\tau^{\Cnorm}$ on $H$ transfers away from $q$ to a cuspidal representation of $J$.
Suppose also that $\xi$ is standard-regular and that $H$ and $\tau$ are unramified above $p\ne\ell$.
Then $\tau$ and all representations retained on localizing away from $p$ admit common standard Galois representations for the classical and toric factors, compatible at every good place.
\end{proposition}
\begin{proof}
Apply \cite[Theorem~\ref{BC-thm:BC-JL}\textup{(i)}]{BC} to $J$ and $J^c$ and \cite[Theorem~\ref{BC-thm:BC-JL}\textup{(ii)}]{BC} to $J$ and $H$ with $T=\{q\}$.
For transfer to $H$ use supercuspidality at $q$ \cite[Proposition~\ref{BC-prop:cuspidal-local}]{BC}.
In the reverse direction the target is quasi-split, so a level idempotent at $q$ averaged against the central character suffices \cite[proof of Corollary~\ref{BC-cor:inner-standard-good-places}]{BC}.
Cuspidality follows from \cite[Corollary~\ref{BC-cor:regular-common-generic}]{BC}.

By the observation after Definition~\ref{def:away-p}, the representations retained away from $p$ have the same central character and satisfy \textup{(ST)}.
The last assertion follows from \cite[Corollary~\ref{BC-cor:inner-standard-good-places}]{BC}.
\end{proof}

\section{Stable cohomology on the Shimura inner form}\label{s:cohomology-Shimura}

\subsection{The geometric setting and stability}\label{ss:shimura-geometry}
Keep the notation of \S\ref{s:shimura-forms}, with $G\coloneqq G_1$, $[F:\Q]>1$ and $q\mid\ell$.
Choose $h_+$ or $h_-$ in the orthogonal case and $z$ or $\bar z$ on the CM torus if present.
Let $K_\mu$ be the reflex field of $(\mathcal H,X_\mu)$. The Shimura varieties $\Sh_K$, with canonical models normalized as in \cite[1.5.3]{KSZ}, are proper of dimension
\[
 d=\begin{cases}n(n+1)/2,&G=\GSp_{2n},\\n(n-1)/2,&G=\GSO_{2n}^{D/F}.\end{cases}
 \qquad a_H\coloneqq a_G=d/2.
\]
By Proposition~\ref{prop:toric-common-shimura}\textup{(ii)}, $W_{K_\mu}$ stabilizes the highest weight of $r_\mu$.
Extend $r_\mu$ to $\widehat H\rtimes W_{K_\mu}$ by requiring $W_{K_\mu}$ to fix a highest-weight vector \cite[Lemma~2.1.2]{KottwitzTwisted}, \cite[Lemma~\ref{BC-lem:weil-orbit-comparison}]{BC}.

Fix an algebraic coefficient $\xi$ regular on $G$, with arbitrary toric character, and a discrete $\xi$-cohomological representation $\tau^{\Cnorm}$ of $H(\A_F)$.
Assume \textup{(ST$(c_\tau)$)}.
At any neat level $K$ with $(\tau_f^{\Cnorm})^K\ne0$, $\xi$ is automorphically compatible and defines a local system $\mathcal L_\xi$ by Lemma~\ref{lem:toric-ksz-central-data}.

\emph{Hecke projectors.}
By Matsushima's formula \cite[Chapter~VII]{BorelWallach}, the Hecke algebra $\mathscr H_K$ acts semisimply on cohomology.
The $\Gamma_{K_\mu}$-modules
\begin{equation}\label{eq:multiplicity-space}
 U^i(\tau_f)\coloneqq\Hom_{\mathscr H_K}\bigl(\iota (\tau_f^{\Cnorm})^K,
             H^i(\Sh_{K,\overline K_\mu},\mathcal L_\xi)\bigr)
\end{equation}
are unchanged on shrinking $K$.
Let $\mathscr A_K$ consist of the finite parts $\sigma_f^{\Cnorm}$ of discrete $\xi$-cohomological representations with nonzero $K$-invariants.
By density, the image of $\mathscr H_K$ over $\overline\Q_\ell$ is the product of the corresponding matrix algebras.
A finite coefficient extension suffices to define their matrix units.
Choose $f_f\in\mathscr H_K$ acting as a rank-one idempotent on $(\tau_f^{\Cnorm})^K$ and as zero on all other blocks in $\mathscr A_K$.
Its image on cohomology is a Galois-stable copy of $U^i(\tau_f)$ in each degree $i$.

\emph{Good reduction.}
Let $p\ne\ell$ be a rational prime where $\mathcal H$ is unramified and let $K_p\subset\mathcal H(\Q_p)$ be hyperspecial.
This includes every $p\ne\ell$ unramified in $F$ and all the discriminant and norm fields, by Proposition~\ref{prop:toric-common-shimura}\textup{(i)} and restriction of scalars of reductive integral models.
Write
\[
 H_c^i(\Sh_{\overline K_\mu},\xi)^{K_p}\coloneqq
 \varinjlim_{K^p}H_c^i(\Sh_{K_pK^p,\overline K_\mu},\mathcal L_\xi).
\]

\begin{proposition}\label{prop:hyperspecial-geometric-input}
For any automorphically compatible $\xi$, these representations are unramified at every $w\mid p$ of $K_\mu$, including for $p=2$.
The formula of \cite[Theorem~8.3.11]{KSZ} holds there for every Hecke operator away from $p$ and all sufficiently large powers of Frobenius.
\end{proposition}
\begin{proof}
By Lemma~\ref{lem:toric-ksz-central-data}, $\xi$ factors through $\mathcal H/Z_{\mathrm{ac}}$.
At $w$ the canonical smooth integral model $\mathscr S_{K_p}$ exists also for $p=2$ \cite[Theorem~2.5.3 and Remark~2.5.4]{KSZ}.
The Galois- and Hecke-equivariant specialization isomorphism
\[
 H_c^i(\mathscr S_{K_p,\overline{\mathbb F}_p},\xi)
 \isom H_c^i(\Sh_{\overline K_\mu},\xi)^{K_p}
\]
of \cite[(2.5.5.1), Definition~2.5.6 and Theorem~2.5.7]{KSZ} gives trivial inertia.
The trace formula follows from \cite[Theorems~6.2.4 and~8.3.11]{KSZ}.
\end{proof}

\emph{Endoscopic groups.}
Take a $z$-extension $J_1\to H$ as in \cite[Lemma~\ref{BC-lem:unramified-z-extension}]{BC}, using the splitting field of the based root datum of $H$.
Then $J_1$ and the induced kernel are unramified above $p$.
Use $\Res_{F/\Q}J_1\to\mathcal H$ in \cite[8.1.2]{KSZ}.
For the quasi-split inner form $J_1^*$ of $J_1$, Lemma~\ref{lem:restriction-scalars-endoscopy}\textup{(ii)} applied to $\Res_{F/\Q}J_1^*$ identifies its endoscopic groups as restrictions of scalars from $F$.
Thus Proposition~\ref{prop:restriction-scalars-elliptic} applies to the central extensions in the point-counting formula.

\subsection{The stable archimedean multiplicity}
Let $\mathcal P\coloneqq\Pi_\xi(H_\infty)$ be the cohomological discrete-series packet on $H_\infty$, and write $m(\sigma^{\Cnorm})$ for discrete multiplicity.
Put $m_{\tau_f}\coloneqq m(\tau^{\Cnorm})$.

\begin{lemma}\label{lem:stable-packet-multiplicity}
For every $\delta\in\mathcal P$ we have $m(\tau_f^{\Cnorm}\otimes\delta)=m_{\tau_f}>0$, independently of $X_\mu$.
Moreover $U^i(\tau_f)=0$ for $i\ne d$.
\end{lemma}
\begin{proof}
Take trace-one pseudo-coefficients $f_\delta$ for $\delta\in\mathcal P$ with fixed central character.
They have equal stable orbital integrals \cite[proof of Corollary~8.5]{KS-GSp}.
At the infinitesimal character of $\xi^\vee$, combine $f_f$ with a spherical projector onto $c_{\tau^{\Cnorm}}$ as in \S\ref{ss:setup}.

Since $H/Z_H$ is anisotropic over $F$, \textup{(ST)} and \cite[Proposition~\ref{BC-prop:actual-stable-localization}]{BC} identify each localized discrete trace with the stable distribution on $J=H^*$.
Thus the traces agree.

At each real place let $B_0$ be a compact maximal torus of $H_{\der}$, with $B_0(\R)\subset U(n)$ at $y$.
The elliptic Cartan $B\coloneqq Z_H B_0$ has positive multipliers on real points.
Indeed, at $y$ it centralizes $h$, and at the other real places the group is connected, as in the proof of Lemma~\ref{lem:common-real-packet}.
Dividing by the positive square root of the multiplier identifies $B(\R)$ with $\R_{>0}\times B_0(\R)\times U(1)^s$, which is connected.

Every contributing archimedean representation has the infinitesimal character of $\xi^\vee$ and becomes unitary after twisting by $|\simil|^{W/2}$, where $W$ is the scalar weight of $\xi$.
Regularity thus puts it in $\mathcal P$ by \cite[Proposition~\ref{BC-prop:real-infinitesimal-cohomology}\textup{(b)}]{BC}, applied with $V_\kappa=\xi^\vee$.
The trace for $f_\delta$ is therefore $m(\tau_f^{\Cnorm}\otimes\delta)$.
Taking $\delta=\tau_\infty^{\Cnorm}$ gives the asserted value.
The vanishing follows from Matsushima's formula and Lemma~\ref{lem:common-real-packet}.
\end{proof}

The normalization of the real test function depends on the total dimension of the packet cohomology.
Put
\[
 N_\infty\coloneqq(-1)^d\sum_{\delta\in\mathcal P}\EP_\xi(\delta).
\]

\begin{lemma}[Intrinsic archimedean normalization]\label{lem:intrinsic-real-normalization}
We have $N_\infty=\dim r_\mu$.
With the measures of the point-counting formula, the principal real test function has the stable class of $N_\infty^{-1}f_\xi^H$.
\end{lemma}
\begin{proof}
Lemma~\ref{lem:common-real-packet} gives
\begin{equation}\label{eq:real-orbit-count}
 |\mathcal P|=(\dim r_\mu)/k_H,\qquad N_\infty=k_H|\mathcal P|=\dim r_\mu.
\end{equation}
With the pseudo-coefficients above, \eqref{eq:real-orbit-count} gives in the stable cuspidal quotient
\[
 N_\infty^{-1}f_\xi^H=f_{\mathrm{av}},\qquad
 f_{\mathrm{av}}\coloneqq\frac{(-1)^d}{|\mathcal P|}
      \sum_{\delta\in\mathcal P}f_\delta.
\]
For elliptic semisimple $\gamma\in H_\infty$ put $I_\gamma\coloneqq\Cent_{\mathcal H_\R}(\gamma)^\circ$ and write $I_\gamma^{\cmpt}$ for its inner form compact modulo center.
Use the measures of Lemma~\ref{lem:stable-elliptic-term}, transported to compact inner forms as in \cite[\S5]{Art89}.
By~\eqref{eq:stable-elliptic-real-term}, the packet trace $\Theta_{\mathcal P}(f_{\mathrm{av}})=(-1)^d$ and the Weyl character formula give
\[
 SO_\gamma(f_{\mathrm{av}})=
 \frac{e(I_\gamma^{\cmpt})\Tr\xi(\gamma)}
 {\vol(Z(\R)\backslash I_\gamma^{\cmpt}(\R))},
\]
where $e$ is the Kottwitz sign.
The orbital integral vanishes off the elliptic set.
This is the principal specialization of \cite[(8.2.5.1)--(8.2.5.2)]{KSZ}, including the toric character for a basic pair.
\end{proof}

\subsection{The trace identity and the Hodge calculation}
At $y$, let $\lambda_\xi$ be the highest weight of $\xi$, $\rho$ the half-sum of positive roots and $e_0$ the multiplier character.
Put
\[
 \nu_\xi\coloneqq\lambda_\xi+\rho-\tfrac d2e_0.
\]
This is an integral cocharacter of the dual torus.
Indeed, $\rho$ is as in~\eqref{eq:rho} in type $C_n$ and equals $(-n(n-1)/4;n-1,\ldots,0)$ in type $D_n$, so the $e_0$-coordinate of $\rho-\tfrac d2e_0$ on the classical factor is $-d$.
The infinitesimal character of $\tau_y$ is represented by $-\nu_\xi$.

Set $V_\mu\coloneqq(U^d(\tau_f)^\vee)^{\ssimple}$.
For a finite place $w$ of $K_\mu$ above $v$ of $F$ where the parameter of $\tau_v$ is unramified, write $c_w(\tau)$ for its value at $\Frob_w$ after restriction to $W_{K_{\mu,w}}$.
We transport the parameter to the chosen embedding of $K_\mu$.
Explicitly, if $g_w W_{K_\mu}$ represents the $\Frob_v$-cycle for $w$, we evaluate at
\[
 (1,g_w)^{-1}c_v(\tau)^{f(w/v)}(1,g_w)
\]
up to conjugacy and inertia. Use the same convention for $\tau^{\Cnorm}$.
Write $\operatorname{Wt}$ for a multiset of weights.

\begin{proposition}[Stable cohomological calculation]\label{prop:stable-cohomology}
For every $X_\mu$, the representation $V_\mu$ of $\Gamma_{K_\mu}$ is continuous and semisimple of dimension $m_{\tau_f}\dim r_\mu$ and defined over a finite extension of $\Q_\ell$.

\GSpPart{i} At almost every finite $w$ of $K_\mu$, $V_\mu$ is unramified and
\begin{equation}\label{eq:cohom-input}
 \det\bigl(1-XV_\mu(\Frob_w)\bigr)
 =\det\bigl(1-X\,\iota r_\mu(c_w(\tau))\bigr)^{m_{\tau_f}}.
\end{equation}

\GSpPart{ii} At the inclusion $K_\mu\hookrightarrow\C$ composed with $\iota$, the labeled Hodge--Tate multiset is
\begin{equation}\label{eq:stable-hodge}
 \operatorname{HT}(V_\mu)=\operatorname{Wt}(r_\mu\circ\nu_\xi)^{\oplus m_{\tau_f}}.
\end{equation}
\end{proposition}
\begin{proof}
The dimension follows from Matsushima's formula and Lemmas~\ref{lem:common-real-packet} and~\ref{lem:stable-packet-multiplicity}.
The action of $f_f$ on cohomology gives continuity and a finite coefficient field.
We follow \cite[Proposition~8.2 and Corollary~8.5]{KS-GSp} and \cite[Theorem~9.6, Corollary~9.7 and Proposition~9.8]{KS-GSO}.

\emph{Point counting.}
The central datum at finite places is trivial on $X^\infty=Z(\A_f)\cap K$.
The operator $f_f$ of \S\ref{ss:shimura-geometry} satisfies
\begin{equation}\label{eq:ks-finite-projector}
 \Tr\sigma_f^{\Cnorm}(f_f)=\mathbf 1_{\{\sigma_f^{\Cnorm}\simeq\tau_f^{\Cnorm}\}}\qquad(\sigma_f^{\Cnorm}\in\mathscr A_K).
\end{equation}
Multiplying $f_f$ by a spherical projector onto $c_{\tau^{\Cnorm}}$ as in \S\ref{ss:setup} preserves~\eqref{eq:ks-finite-projector}. We keep the notation $f_f$ for the product.
At fixed level and infinitesimal character the list of possible spectral terms is finite.
The level does not depend on the prime $p$ or the power $j$ chosen below, since at $p$ the function $h_j^{\mathfrak e}$ of~\eqref{eq:ks-point-count} vanishes or is spherical up to a character independent of $j$ \cite[7.4.15--7.4.17 and~8.2.4]{KSZ}.
Thus by \textup{(ST)} we can kill every proper source at a place in a fixed finite set, independently of the spherical operator subsequently inserted outside this set.

Exclude $\ell$, the primes supporting $f_f$ and those ramified for $K_\mu$, $\mathcal H$ or $K$.
At any remaining $p$ the local factor $f_p$ is the hyperspecial unit.
Fix $w\mid p$ in $K_\mu$ above $v$ of $F$.
Identify complex and $\ell$-adic traces via $\iota$.
By Lemma~\ref{lem:toric-ksz-central-data} and Proposition~\ref{prop:hyperspecial-geometric-input},
\begin{equation}\label{eq:ks-point-count}
 \sum_i(-1)^i\Tr\bigl(f_f\Frob_w^j\mid H_c^i(\Sh_{K,\overline K_\mu},\mathcal L_\xi)\bigr)
 =\sum_{\mathfrak e}\iota(H,\mathfrak e)ST_{\el}^{H^{\mathfrak e}}(h_j^{\mathfrak e})\qquad(j\gg0).
\end{equation}
Here $H^{\mathfrak e}$ denotes the central extension attached to $\mathfrak e$ and $\Res_{F/\Q}J_1$ in \cite[Theorem~8.3.11]{KSZ}.
The function $h_j^{\mathfrak e}$ uses the transfers of $f_f^p$ away from $p\infty$, Kottwitz's twisted Frobenius function for $\Frob_w^j$ at $p$, and the prescribed real factor at infinity.

\emph{Spectral localization.}
Every contributing endoscopic group satisfies \textup{(H1)}--\textup{(H2)} by Lemma~\ref{lem:toric-ksz-central-data} and \cite[9.2.1]{KSZ}.
Proposition~\ref{prop:restriction-scalars-elliptic} therefore gives
\[
 ST_{\el}^{H^{\mathfrak e}}(h_j^{\mathfrak e})
 =S_{\disc}^{H^{\mathfrak e}}(h_j^{\mathfrak e}).
\]
Projecting $\mathfrak e$ over $W_F$ to the distinguished factor of $\widehat{\mathcal H}$ gives an ordinary elliptic datum of $H^*$ over $F$, so the group $H_0^{\mathfrak e}$ of Lemma~\ref{lem:restriction-scalars-endoscopy}\textup{(ii)} is a block group \cite[Proposition~\ref{BC-prop:ordinary-clifford-inventory}]{BC}.
After a central twist \cite[Proposition~\ref{BC-prop:clifford-central-comparison} and Lemma~\ref{BC-lem:central-transfer-character}]{BC}, the spectrum of $H^{\mathfrak e}$ with the prescribed character on the kernel becomes that of $H_0^{\mathfrak e}$, with the same transferred Satake classes and infinitesimal characters.
A source matching $c_{\tau^{\Cnorm}}$ at almost every finite place also matches its central character, by weak approximation as after Definition~\ref{def:away-p}.
By \textup{(ST)} and \cite[Proposition~\ref{BC-prop:actual-stable-localization}]{BC} only the principal datum remains.
Write $\widetilde f_p$ for its spherical factor at $p$.
Using Lemma~\ref{lem:intrinsic-real-normalization} for the real factor and localized stabilization on $H$ gives
\begin{equation}\label{eq:ks-spectral}
 \sum_i(-1)^i\Tr\bigl(f_f\Frob_w^j\mid H_c^i\bigr)
 =N_\infty^{-1}\sum_{\sigma^{\Cnorm}}m(\sigma^{\Cnorm})\Tr\sigma_f^{\Cnorm,p}(f_f^p)\Tr\sigma_p^{\Cnorm}(\widetilde f_p)\EP_\xi(\sigma_\infty^{\Cnorm}).
\end{equation}
For every contributing $\sigma^{\Cnorm}$ the $p$-component is spherical, so $\Tr\sigma_f^{\Cnorm,p}(f_f^p)=\Tr\sigma_f^{\Cnorm}(f_f)$.
Thus~\eqref{eq:ks-finite-projector} leaves only $\sigma_f^{\Cnorm}\simeq\tau_f^{\Cnorm}$.
Properness and Lemmas~\ref{lem:stable-packet-multiplicity} and~\ref{lem:intrinsic-real-normalization} give
\begin{align}
 \Tr(\Frob_w^j\mid U^d(\tau_f))&=a_\tau\Tr\tau_p^{\Cnorm}(\widetilde f_p),\label{eq:ks-multiplicity}\\
 a_\tau&\coloneqq\frac{(-1)^d}{N_\infty}\sum_{\delta\in\mathcal P}m(\tau_f^{\Cnorm}\otimes\delta)\EP_\xi(\delta)=m_{\tau_f}.\label{eq:stable-spectral-calculation}
\end{align}

\emph{The local factor.}
Since $\mu$ is nontrivial only at $y$, the Satake transform of $\widetilde f_p$ on $\prod_{v'\mid p}H(F_{v'})$ depends only on the $v$-component.
The power $\Frob_w^j$ has degree $jf(w/p)$ over $\Q_p$, so $p^{jf(w/p)d/2}=q_w^{jd/2}$.
By \cite[(8.13)]{KS-GSp} and \cite[(9.8)]{KS-GSO}, with the toric character included for a basic pair,
\begin{equation}\label{eq:local-shimura}
 \Tr\tau_p^{\Cnorm}(\widetilde f_p)=\iota\bigl(q_w^{jd/2}\Tr r_\mu^\vee(c_w(\tau^{\Cnorm})^j)\bigr).
\end{equation}
Together with~\eqref{eq:ks-multiplicity} this determines the Frobenius eigenvalues with multiplicities.
Indeed, for distinct nonzero $\gamma_1,\ldots,\gamma_t$, the Vandermonde matrix $(\gamma_i^{j_0+k})_{0\leq k<t,\,1\leq i\leq t}$ is invertible for any $j_0\geq1$.
Dualizing and using
\[
 q_w^{-a_H}r_\mu(c_w(\tau^{\Cnorm}))=r_\mu(c_w(\tau))
\]
by~\eqref{eq:LC} and~\eqref{eq:normalization} proves~\textup{(i)}.

\emph{Hodge--Tate weights.}
Apply the Hecke-equivariant de Rham comparison and dual BGG decomposition of \cite[Theorems~6.2.3 and~6.2.9]{LanLiuZhu} to the summand $U^d(\tau_f)$ at the specified embedding.
The Kostant representatives $x$ for the Levi centralizing $\mu$ index the Weyl orbit of $\mu$ by $\mu'\coloneqq x^{-1}\mu$.
For each $x$ the coherent cohomology in degree $d-\operatorname{length}(x)$ receives a one-dimensional contribution from a unique member of the connected packet and zero from all others \cite[proof of Proposition~9.8]{KS-GSO}.
That member occurs once in the restriction of exactly one member of $\mathcal P$, by Lemma~\ref{lem:common-real-packet}.
For a basic pair the norm-one circle contributes a line in degree zero and its exponent enters through $\lambda_\xi$.
By Lemma~\ref{lem:stable-packet-multiplicity}, each index therefore contributes $m_{\tau_f}$ lines to the graded pieces, even when several representatives give the same filtration degree.

With $\mu$ dominant and the conventions of \cite[proof of Proposition~9.8]{KS-GSO}, the filtration degree is
\[
 b_{\mu'}\coloneqq-\langle\mu,x(\lambda_\xi+\rho)-\rho\rangle
          =\tfrac d2-\langle\mu',\lambda_\xi+\rho\rangle.
\]
Indeed $\langle\mu,\rho\rangle=d/2$ since $\mu$ is dominant minuscule with $d$ positive roots pairing to $1$.

Since $\langle\mu',e_0\rangle=1$, we obtain $-b_{\mu'}=\langle\mu',\nu_\xi\rangle$.
The weights of $r_\mu$ form the Weyl orbit of $\mu$, each once.
Dualizing gives~\eqref{eq:stable-hodge}, since semisimplification preserves Hodge--Tate multiplicities.
\end{proof}

\begin{remark}[The real factor in type $D_n$]\label{rem:KS24-normalization}
In \cite[(9.4)]{KS-GSO} the packet is that of the full real group.
For even $n$, its $2^{n-2}$ members each contribute two lines in degree $d$.
For odd $n$, its $2^{n-1}$ members each contribute one line.
Thus Lemma~\ref{lem:common-real-packet} gives $N_\infty=2^{n-1}$ in both cases.

For even $n$ the printed value $2^{n-1}\cdot 2$ halves the coefficient $a^\varepsilon(\pi^\natural)$ in \cite[(9.3)]{KS-GSO}.
With $N_\infty=2^{n-1}$ both there and in $f_\infty=N_\infty^{-1}f_\xi$, the trace formula \cite[Theorem~9.6, (9.7)]{KS-GSO} holds as stated.
\end{remark}

\section{Removing multiplicities}\label{s:multiplicity}
Let $F$ be any number field and $S\supset S_\infty$ a finite set of places.
The method of Taylor \cite[proof of Proposition~VII.1.8]{HarrisTaylor}, \cite[Corollary~6.8 and Remark~6.9]{ShinStable} uses Hodge--Tate weights to remove the multiplicity in~\eqref{eq:cohom-input}.
We give the argument allowing disconnected algebraic monodromy.

Fix positive integers $e,N$ and a continuous representation
$R:\Gamma_{F,S}\to\GL_{eN}(\overline\Q_\ell)$ with Zariski closure $G_R$.

\begin{lemma}\label{lem:power-locus}
If $\det(1-XR(\Frob_v))$ is an $e$th power for every finite $v\notin S$, so is $\det(1-Xg)$ for every $g\in G_R$.
Every weight of a maximal torus of $G_R^\circ$ occurs with multiplicity divisible by $e$.
\end{lemma}
\begin{proof}
In the identity
\[
 1+\sum_{j=1}^{eN}c_jX^j=\Bigl(1+\sum_{j=1}^N b_jX^j\Bigr)^e
\]
the first $N$ coefficients recover the $b_j$ successively as polynomials in the $c_j$, since $c_j-eb_j$ involves only $b_1,\dots,b_{j-1}$.
The remaining equations cut out a closed locus.
Chebotarev and continuity give the first assertion.
For the second, evaluate at a torus element separating the distinct weights.
\end{proof}

A power condition alone does not suffice for division.
In the regular representation of $(\Z/2\Z)^2$ every characteristic polynomial is a square, yet each irreducible character occurs once.

Let $M$ be a possibly disconnected reductive group over an algebraically closed field $k$ of characteristic zero, and $\rho:M\to\GL(V)$ a finite-dimensional algebraic representation.

\begin{theorem}\label{thm:disconnected-division}
Suppose the following two conditions hold.

\GSpPart{i} For every $g\in M(k)$, $\det(1-X\rho(g))$ is an $e$th power in $k[X]$.

\GSpPart{ii} Some cocharacter of $M^\circ$ acts on $V$ with every occurring weight of multiplicity $e$.

Then $V\simeq U^{\oplus e}$ for an $M$-module $U$.
\end{theorem}
\begin{proof}
Choose $\nu$ as in~\textup{(ii)} and a maximal torus $T\subset M^\circ$ containing its image.
Evaluate \textup{(i)} at $t\in T$ separating the distinct weights of $V$. Then $e$ divides each $T$-weight multiplicity.
Each $\nu$-weight space is therefore a single $T$-weight space of dimension $e$.

\emph{A highest weight.}
Assume $V\ne0$ and let $\Omega\subset X^*(T)$ be its weight set.
Choose a linear functional nonzero on the roots and attaining its maximum on $\Omega$ at a unique weight $\lambda$.
Use the corresponding Borel $B\supset T$.
The $\lambda$-weight space $V_\lambda$ consists of highest-weight vectors.
Thus the $M^\circ$-isotypic component $V[\lambda]$ of highest weight $\lambda$ consists of $e$ copies of the simple module $W_\lambda$.
Put $M_\lambda\coloneqq\Stab_M(V[\lambda])$.

\emph{The component action.}
For $g\in N_{M_\lambda}(B,T)$, $g$ fixes $\lambda$ and $g^r\in N_{M^\circ}(B,T)=T$ for $r\coloneqq[M:M^\circ]$.
Hence $A\coloneqq\rho(g)|_{V_\lambda}$ is diagonalizable, since $A^r=\lambda(g^r)I$.

On the sum of the weight spaces in any other $g$-orbit $\mathcal O\subset\Omega$ of size $s$, every eigenvalue $z$ of $\rho(gt)$ satisfies
\[
 z^s=b\prod_{\mu\in\mathcal O}\mu(t)\qquad(t\in T)
\]
with $b$ among the eigenvalues of $\rho(g^s)$.
By strict maximality at $\lambda$, $\prod_{\mu\in\mathcal O}\mu\ne\lambda^s$.
For generic $t$, these eigenvalues are therefore disjoint from those of $\lambda(t)A$.
By~\textup{(i)} every eigenvalue of $A$ has multiplicity divisible by $e=\dim V_\lambda$.
Thus $A$ is scalar.

\emph{Induction on dimension.}
Since $M^\circ$ acts transitively on its Borel pairs, $M_\lambda=M^\circ N_{M_\lambda}(B,T)$.
Choose a basis of $V_\lambda$.
Each basis vector generates a copy of $W_\lambda$ stable under $M_\lambda$.
The $M^\circ$-isomorphism carrying one basis vector to another commutes with the normalizer, since both vectors transform by the same scalar and generate their modules.
Denoting one such $M_\lambda$-module by $\widetilde W_\lambda$, we obtain
\[
 \bigoplus_{m\in M/M_\lambda}mV[\lambda]\simeq
 \bigl(\Ind_{M_\lambda}^M\widetilde W_\lambda\bigr)^{\oplus e}.
\]
The remaining $M^\circ$-isotypic components form an $M$-stable complement.
It inherits~\textup{(i)} by unique factorization in $k[X]$.
Every nonzero $\nu$-weight space in the displayed summand has dimension at least $e$, hence exactly $e$ by~\textup{(ii)}.
The complement therefore inherits~\textup{(ii)} as well.
Induction finishes the proof.
\end{proof}

Return to $R$ above and suppose it is semisimple, defined over a finite extension of $\Q_\ell$ and satisfies the hypothesis of Lemma~\ref{lem:power-locus}.

\begin{corollary}\label{cor:hodge-division}
Suppose $R$ is Hodge--Tate at one embedding $F\hookrightarrow\overline\Q_\ell$ with $N$ distinct labeled weights, each of multiplicity $e$.
Then $R\simeq r^{\oplus e}$ for a unique semisimple representation $r$ up to isomorphism.
It is continuous, unramified outside $S$ and defined over a finite extension of $\Q_\ell$.
\end{corollary}
\begin{proof}
The group $G_R$ is reductive, hence the common stabilizer of its invariant tensors \cite[Proposition~3.1(c)]{DeligneHodge}.
Let $w$ be the place of the given embedding. For each invariant tensor choose a finite extension $E/F_w$ containing its coordinates and the coefficient field of $R$.
The tensor is then fixed by the semilinear action of $\Gamma_E$.
Since $\C_\ell(i)^{\Gamma_E}=0$ for $i\ne0$, it has Hodge--Tate weight zero.
Thus the grading cocharacter fixes all these tensors and factors through $(G_R^\circ)_{\C_\ell}$.
Apply Lemma~\ref{lem:power-locus} and Theorem~\ref{thm:disconnected-division} over $\C_\ell$.
The irreducible multiplicities are unchanged by extension from $\overline\Q_\ell$ to $\C_\ell$.
Taking each with multiplicity divided by $e$ gives $r$, a direct summand defined after a finite coefficient extension.
\end{proof}

\emph{Weil orbits.}
Let $H/F$ be connected reductive.
Let $R$ be a continuous finite-dimensional representation of ${}^LH=\widehat H\rtimes W_F$, algebraic and multiplicity free on $\widehat H$.
Choose one representative $\lambda$ of each Weil orbit of highest weights, with stabilizer $W_{K_\lambda}$.
Assume $W_{K_\lambda}$ fixes a highest-weight vector of the constituent $U_\lambda$.
Then \cite[Lemma~\ref{BC-lem:weil-orbit-comparison}]{BC} gives
\[
 R\simeq\bigoplus_{[\lambda]}
 \Ind_{\widehat H\rtimes W_{K_\lambda}}^{{}^LH}U_\lambda.
\]

Let $\tau$ be a discrete automorphic representation of $H$ or an inner form.
At a finite place $v$ where the group and $\tau$ are unramified, write $c_v$ for the Frobenius value of its parameter.
For $w\mid v$ write $c_w$ for the value at $\Frob_w$ after restriction and transport as in \S\ref{s:cohomology-Shimura}.
For each $[\lambda]$ fix an integer $e_\lambda>0$ and a continuous semisimple representation $V_\lambda$ of $\Gamma_{K_\lambda}$ over a finite extension of $\Q_\ell$.
Assume $V_\lambda$ is unramified outside a finite set $S_\lambda$ containing all $w$ above places where the group or $\tau$ is ramified.

\begin{proposition}[Division before induction]\label{prop:orbitwise-cohomology-division}
Suppose for each $[\lambda]$ that

\GSpPart{i} $\det(1-XV_\lambda(\Frob_w))=\det(1-X\,\iota U_\lambda(c_w))^{e_\lambda}$ for every finite $w\notin S_\lambda$, and

\GSpPart{ii} at some embedding of $K_\lambda$ above $\ell$, $V_\lambda$ is Hodge--Tate with $\dim U_\lambda$ distinct weights, each of multiplicity $e_\lambda$.

Then $V_\lambda\simeq r_\lambda^{\oplus e_\lambda}$ for a unique semisimple $r_\lambda$ up to isomorphism.
Let $v$ be a finite place where the group, $\tau$ and all $K_\lambda/F$ are unramified.
If all $V_\lambda$ are unramified and satisfy~\textup{(i)} at every $w\mid v$, then
\[
 \bigoplus_{[\lambda]}\Ind_{\Gamma_{K_\lambda}}^{\Gamma_F}
 r_\lambda
\]
is unramified with Frobenius polynomial $\det(1-X\,\iota R(c_v))$.
\end{proposition}
\begin{proof}
Apply Corollary~\ref{cor:hodge-division} over each $K_\lambda$.
For the indicated $v$, inertia acts trivially on each induced representation, and $\Frob_v$ acts on $\Gamma_F/\Gamma_{K_\lambda}$ in cycles of lengths $f(w/v)$.
The polynomial of the summand for $[\lambda]$ is therefore
\[
 \prod_{w\mid v}
 \det\bigl(1-X^{f(w/v)}r_\lambda(\Frob_w)\bigr).
\]
By~\textup{(i)} the polynomial of $r_\lambda(\Frob_w)$ equals that of $\iota U_\lambda(c_w)$, since an $e_\lambda$th root with constant term $1$ is unique.
The same cycle calculation for the Weil orbit gives the assertion.
\end{proof}

\section{Compatibility at every good place in the geometric case}\label{s:geometric-recovery}
To prove compatibility at a prime $p$ used in the projector for~\eqref{eq:cohom-input}, we must choose a new projector away from $p$.
This gives a weighted sum of traces.
To recover the individual traces we first show that the matrices being averaged have the same projective class as the matrix on the Galois side.

Let $k$ be algebraically closed of characteristic zero.
Fix semisimple $A,A_1,\ldots,A_t\in\GL_N(k)$ and $b_i\in\Q_{>0}$, and put $b\coloneqq\sum_i b_i$.

\begin{lemma}[A positive average of scalar translates]\label{lem:positive-orbit}
Suppose the images of $A,A_1,\ldots,A_t$ in $\PGL_N(k)$ are conjugate and
\[
 b\Tr(A^j)=\sum_i b_i\Tr(A_i^j)\qquad(j\gg0).
\]
Then each $A_i$ has the same characteristic polynomial as $A$.
\end{lemma}
\begin{proof}
Let $u,u_i$ be the eigenvalue multiplicity vectors of $A,A_i$ on the union of their spectra.
Vandermonde inversion gives $bu=\sum_i b_i u_i$.
Since each $A_i$ is conjugate to a scalar multiple of $A$, $\|u_i\|_2=\|u\|_2$.
Thus
\[
 \sum_i b_i\|u_i-u\|_2^2=\sum_i b_i\|u_i\|_2^2-b\|u\|_2^2=0,
\]
so $u_i=u$ for every $i$.
\end{proof}

Let $F$ be totally real of even degree.
Take $J$ to be the quasi-split form of an individual factor $G$ ($s=0$) or a basic CM pair ($s=1$) as in \S\ref{s:cohomology-Shimura}.
Put $N\coloneqq\dim r_J$ for the representation of \S\ref{ss:endo-hyper-endo-data}.
Let $\sigma$ be a discrete L-cohomological representation of $J(\A_F)$. Here $a_J=a_G$.

\begin{theorem}[Stable geometric construction]\label{thm:toric-stable-seed}
Assume the following conditions.

\GSpPart{i} The full datum of $\sigma$ satisfies ordinary \textup{(ST)}.

\GSpPart{ii} The coefficient of $\sigma$ is regular on each constituent \textup{(}Definition~\ref{def:source-regularity}\textup{)}.

\GSpPart{iii} The component $\sigma_q$ is supercuspidal for some $q\mid\ell$.

Then there is a unique continuous semisimple representation $R_\sigma:\Gamma_F\to\GL_N(\overline\Q_\ell)$ up to isomorphism, defined over a finite extension of $\Q_\ell$, such that for every $v\notin S_\sigma$,
\[
 R_\sigma|_{I_v}=1,\qquad
 \det(1-XR_\sigma(\Frob_v))=\det(1-X\,\iota r_J(c_v(\sigma))).
\]
\end{theorem}
\begin{proof}
\emph{Construction and compatibility almost everywhere.}
Choose $H$ with exceptional finite place $q$ as in~\textup{(iii)}.
Proposition~\ref{prop:toric-stable-transfer}\textup{(i)} transfers $\sigma^{\Cnorm}$ to a discrete cohomological representation $\tau^{\Cnorm}$ of $H$ with the same coefficient and full datum.
Since $a_H=a_J$, $\sigma$ and $\tau$ agree at every finite place away from $q$ under the given inner twist. In particular $\tau$ satisfies \textup{(ST)}.

By Proposition~\ref{prop:toric-common-shimura}\textup{(ii)}, the distinct constituents $U_\lambda$ of $r_J|_{\widehat H}$ are the cocharacter representations, with stabilizers $W_{K_\lambda}$.
The stabilizer fixes the half-spin and torus choices separately, so it fixes a highest-weight vector under the action of \S\ref{ss:endo-hyper-endo-data}.
Condition~\textup{(ii)} and~\eqref{eq:stable-hodge} give the distinct weights needed for Proposition~\ref{prop:orbitwise-cohomology-division}.
Applying it to Proposition~\ref{prop:stable-cohomology} yields
\[
 V_\lambda\simeq r_\lambda^{\oplus m_{\tau_f}},\qquad
 R_\tau\coloneqq\bigoplus_{[\lambda]}\Ind_{\Gamma_{K_\lambda}}^{\Gamma_F}r_\lambda.
\]
This semisimple representation is defined over a finite extension of $\Q_\ell$ and has the required Frobenius polynomials at almost every $v$.

\emph{Omitting $p$.}
Fix $v\notin S_\sigma$ over a rational prime $p\ne\ell$.
By \S\ref{ss:ramification-conventions}, $p$ is unramified in $F$, and $H$, its discriminant and norm fields, all $K_\lambda/F$ and $\tau$ are unramified everywhere above $p$.
Choose a neat $K=K_pK^p$ fixing a nonzero vector in $\tau_f^{\Cnorm}$, with $K_p$ hyperspecial.

List the distinct finite parts retained by localization away from $p$ at $\tau$ (Definition~\ref{def:away-p}) as $\tau_{1,f},\ldots,\tau_{t,f}$, with $\tau_{1,f}\coloneqq\tau_f$.
Choose global representatives $\tau_i$ and put $m_i\coloneqq m_{\tau_{i,f}}$ and $m\coloneqq\sum_i m_i$.
They have the same coefficient and central character and satisfy \textup{(ST)} by the observation after Definition~\ref{def:away-p}. Thus the construction applies to every $\tau_i$.
Their representations $R_i$ are isomorphic to $R_\tau$ by Chebotarev and Brauer--Nesbitt.

For each $\lambda$, write $U^d_{i,\lambda}$ for~\eqref{eq:multiplicity-space} with $\tau$ replaced by $\tau_i$ and cocharacter $\lambda$, and $V_{i,\lambda}$ for its semisimplified dual.
Take a rank-one idempotent in the common $(\tau_f^{\Cnorm,p})^{K^p}$-block, zero on the other blocks.
Localize at $c_{\tau^{\Cnorm}}$ using only spherical operators away from $p$ \cite[Proposition~\ref{BC-prop:st-localized-vanishing}]{BC}.
Since $\dim(\tau_{i,p}^{\Cnorm})^{K_p}=1$, the projector now cuts out exactly $\bigoplus_i U^d_{i,\lambda}$.
Proposition~\ref{prop:hyperspecial-geometric-input} gives unramifiedness above $p$.
As inertia acts trivially also after induction across an unramified extension,
\[
 \bigoplus_{[\lambda]}\Ind_{\Gamma_{K_\lambda}}^{\Gamma_F}
       \Bigl(\bigoplus_i V_{i,\lambda}\Bigr)
 \simeq\bigoplus_i R_i^{\oplus m_i}\simeq R_\tau^{\oplus m}
\]
is unramified at $v$, hence so is $R_\tau$.

\emph{The trace average.}
For $w\mid v$ in $K_\lambda$, repeat~\eqref{eq:ks-point-count}--\eqref{eq:local-shimura} with this projector.
All $t$ finite parts now survive in~\eqref{eq:ks-spectral}.
Thus for $j\gg0$,
\[
 \Tr\Bigl(\Frob_w^j\mid\bigoplus_i U^d_{i,\lambda}\Bigr)
 =\sum_i m_i\iota\bigl(q_w^{ja_H}\Tr U_\lambda^\vee(c_w(\tau_i^{\Cnorm})^j)\bigr).
\]
As in the proof of Proposition~\ref{prop:stable-cohomology}, the large powers determine the eigenvalues.
Dualizing and applying the cycle formula in the proof of Proposition~\ref{prop:orbitwise-cohomology-division} gives
\[
 \det(1-XR_\tau(\Frob_v))^m
 =\prod_i\det(1-X\,\iota r_J(c_v(\tau_i)))^{m_i}.
\]
In particular,
\begin{equation}\label{eq:omitted-average}
 m\Tr(R_\tau(\Frob_v)^j)=\sum_i m_i\Tr\bigl(\iota r_J(c_v(\tau_i))^j\bigr)\qquad(j\geq1).
\end{equation}

\emph{The projective class.}
Work over $k\coloneqq\overline\Q_\ell$ and write $P:\GL_N\to\PGL_N$ for the quotient.
Set
\[
 M_G\coloneqq
 \begin{cases}
 \SO_{2n+1}=\GSpin_{2n+1}/\G_m & \text{in symplectic type},\\
 \OO_{2n}=\GPin_{2n}/\G_m & \text{in orthogonal type},
 \end{cases}
 \qquad
 M_{\std}\coloneqq
 \begin{cases}
 M_G & (s=0),\\
 M_G\times\OO_2 & (s=1).
 \end{cases}
\]
Projectivizing spin kills the scalars in~\eqref{eq:clifford-exact}, giving a representation of $M_G$ in $\PGL_{2^n}$.
In even dimension this uses both half-spin spaces, which the outer involution interchanges.
For the CM torus this is the case $\GPin_2/\G_m=\OO_2$, with $\diag(a,b)$ mapping to the toric ratio $a/b$.
Tensoring the projective representations therefore gives an algebraic homomorphism
\[
 \overline r_J:M_{\std}\to\PGL_N,\qquad
 \overline r_J(\iota\std_J(c))=P(\iota r_J(c))\quad(c\in{}^LJ),
\]
where $\std_J$ is the tuple of standard projections.

By~\textup{(ii)} the coefficient is standard-regular.
Proposition~\ref{prop:toric-stable-transfer}\textup{(ii)} and \cite[Proposition~\ref{BC-prop:standard-good-places}\textup{(a)}]{BC} give common standard Galois representations for all $\tau_i$.
Choosing split invariant forms and using the prescribed determinants gives
$R_{\std,J}:\Gamma_F\to M_{\std}(k)$, unramified at $v$ and satisfying
\[
 R_{\std,J}(\Frob_v)^{\ssimple}
 \sim_{M_{\std}(k)}\iota\std_J(c_v(\tau_i))\qquad(1\leq i\leq t),
\]
and likewise almost everywhere.
Indeed, the eigenvalues determine a semisimple orthogonal class by pairing reciprocal eigenspaces and using the nondegenerate forms on the $\pm1$-eigenspaces.
In odd dimension one can correct a conjugator's determinant by $-I$.

Put $s_{\mathrm{proj}}\coloneqq\overline r_J\circ R_{\std,J}$.
For every $f\in k[\PGL_N]^{\PGL_N}$ the two continuous class functions
\[
 \gamma\longmapsto f(P(R_\tau(\gamma))),\qquad
 \gamma\longmapsto f(s_{\mathrm{proj}}(\gamma))
\]
agree at almost every Frobenius, hence everywhere by Chebotarev.
Evaluating at $\Frob_v$ and separating semisimple classes shows that the semisimple parts of all matrices in~\eqref{eq:omitted-average}, including $R_\tau(\Frob_v)$, have conjugate images in $\PGL_N(k)$.

Lemma~\ref{lem:positive-orbit} now gives equality of all their characteristic polynomials.
Taking $i=1$ proves the assertion for $R_\sigma\coloneqq R_\tau$ at $v$.
Uniqueness follows from Chebotarev and Brauer--Nesbitt.
\end{proof}

\section{Hecke algebras and integral interpolation}\label{s:pseudocharacters}
Let $L/\Q_\ell$ be finite, with ring of integers $\mathcal O$.
Let $J$ be a common-multiplier group as in \S\ref{ss:endo-hyper-endo-data}, possibly a single factor.
Let $r$ be a finite-dimensional algebraic representation of ${}^LJ$ on which $W_F$ acts through a finite quotient.
At a finite place $v\nmid\ell$ where $J$ and this action are unramified, give the hyperspecial subgroup volume $1$ and write $\Sat_v$ for the normalized Satake isomorphism.
For $j\geq1$ define spherical operators by the following transforms on the Frobenius coset.
\begin{equation}\label{eq:defined-hecke-algebra}
 (\Sat_v e_{C,v}^{r,j})(g)\coloneqq(-1)^j\Tr\bigl(\textstyle\bigwedge^jr(g)\bigr),
 \qquad (\Sat_v h_{C,v}^{r,j})(g)\coloneqq\Tr\bigl(r(g)^j\bigr).
\end{equation}
Put $e_{C,v}^{r,0}\coloneqq1$. We apply $\iota$ to the coefficients throughout. The subscripts $C,L$ indicate the two normalizations.

\begin{lemma}[Integral spherical operators]\label{lem:integral-spherical}
After a finite extension of $L$ depending only on $(J,r)$, all these operators are $\mathcal O$-valued, as are their multiples by $q_v^{k/2}$ for every $k\in\Z$.
\end{lemma}
\begin{proof}
Newton's identities express power sums integrally in the elementary symmetric functions, so it suffices to treat the exterior powers.
Since $r(1\rtimes I_v)=1$, their traces are well defined on $\widehat J\rtimes\Frob_v$ and invariant under $\widehat J$-conjugation.

The normalized Satake transform on hyperspecial double cosets is triangular over $\Z[q_v^{1/2},q_v^{-1/2}]$ by \cite[(9.2.2), Lemma~10.2.1 and Corollary~11.1.2(c)]{HainesRostami}.
Choose a Borel $TU$ so that the apartment of the maximal split subtorus $A\subset T$ contains the vertex of the hyperspecial subgroup $K_v$.
Give $U(F_v)\cap K_v$ volume $1$. Integration over $U(F_v)$ then counts cosets of this subgroup.
Let $\rho$ be half the sum of the absolute positive roots for $TU$. For $t=\lambda(\varpi_v)$ with $\lambda\in X_*(A)$ antidominant,
\[
 K_vtK_v\cap tU(F_v)=t(U(F_v)\cap K_v)
\]
by \cite[Lemma~3.6(ii)]{HerzigSatake}.
Thus the diagonal entries are the units $\delta_{TU}^{1/2}(t)=q_v^{-\langle\rho,\lambda\rangle}$, as in the split case \cite[Proposition~3.6]{GrossSatake}. The inverse Satake transform is therefore defined over $\Z[q_v^{1/2},q_v^{-1/2}]$.

On $\widehat T\rtimes\Frob_v$ only Frobenius-stable weights contribute to the traces.
Frobenius acts on their weight spaces with bounded finite order, so the Laurent coefficients lie in the integers of a fixed cyclotomic extension of $L$.
Since $\Q_\ell^\times/(\Q_\ell^\times)^2$ is finite and $q_v\in\Z_\ell^\times$, a single further extension contains every $q_v^{1/2}$ as a unit.
\end{proof}

Suppose the cocharacter dual to $\simil$ acts on $r$ with scalar weight $b$.
Put $e_{L,v}^{r,0}\coloneqq1$ and for $j\geq1$ set
\begin{equation}\label{eq:hecke-normalization}
 e_{L,v}^{r,j}\coloneqq\iota(q_v^{-bja_J})e_{C,v}^{r,j},\qquad
 h_{L,v}^{r,j}\coloneqq\iota(q_v^{-bja_J})h_{C,v}^{r,j}.
\end{equation}
These operators are integral since $2a_J\in\Z$.
As in~\eqref{eq:normalization}, $r(c_v(\pi))=q_v^{-ba_J}r(c_v(\pi^{\Cnorm}))$.
Thus on the spherical line of $\pi_v^{\Cnorm}$ the operators give the coefficients of $\det(1-X\,\iota r(c_v(\pi)))$ and the power traces of $\iota r(c_v(\pi))$, respectively.

An \emph{$N$-dimensional pseudocharacter} of a group $\Gamma$ over a commutative ring $A$ is a function $T:\Gamma\to A$ satisfying $T(1)=N$, $T(gh)=T(hg)$ and
\[
 \sum_{\sigma\in S_{N+1}}\operatorname{sgn}(\sigma)\prod_{(i_1\cdots i_r)\text{ in }\sigma}T(g_{i_1}\cdots g_{i_r})=0\qquad(g_1,\ldots,g_{N+1}\in\Gamma).
\]

\begin{lemma}[Continuous reconstruction, {\cite[Theorem~1(2),(4) and Lemma~6(1)]{TaylorPseudo}}]\label{lem:continuous-reconstruction}
Every continuous $N$-dimensional pseudocharacter of a profinite group $\Gamma$ over $L$ is the trace of a continuous semisimple representation $\Gamma\to\GL_N(L')$ for some finite extension $L'/L$.
The representation is unique up to $\overline\Q_\ell$-isomorphism.
\end{lemma}

Fix a number field $K$, a finite set $S\supset S_\infty$ of places of $K$ and an integer $N\geq1$.
Let $B$ be a finite reduced torsion-free $\mathcal O$-algebra.
Write $B[1/\ell]=\prod_a L_a$ and fix $L$-embeddings $L_a\hookrightarrow\overline\Q_\ell$.
For each finite $v\notin S$ let $P_v\in B[X]$.
When varying $B$ and the polynomials with $m$, we use subscripts $m$ and denote the pseudocharacter in~\textup{(i)} below by $T_m$.

\begin{proposition}[Integral interpolation]\label{prop:integral-interpolation}\leavevmode\par\nobreak
\GSpPart{i} Suppose that for each $a$ there is a continuous semisimple $r_a:\Gamma_{K,S}\to\GL_N(\overline\Q_\ell)$ with $\det(1-Xr_a(\Frob_v))$ equal to the image of $P_v$ in $L_a[X]$ at every $v\notin S$.
Then $(\Tr r_a)_a$ is a continuous $B$-valued pseudocharacter determined by its Frobenius values.

\GSpPart{ii} For each $m\geq1$ take $B_m,P_{m,v}$ as in~\textup{(i)}.
Suppose the maps $\beta_m:B_m\to\mathcal O/\ell^m$ are $\mathcal O$-algebra homomorphisms with
\[
 \beta_m(P_{m,v})\equiv P_v\pmod{\ell^m}
\]
for fixed $P_v\in\mathcal O[X]$.
There is a unique continuous pseudocharacter $T:\Gamma_{K,S}\to\mathcal O$ with $T\equiv\beta_m\circ T_m\pmod{\ell^m}$ for all $m$.
Its realization $r$ satisfies $\det(1-Xr(\Frob_v))=P_v$ for every $v\notin S$.

\GSpPart{iii} Both assertions hold if the polynomials and Frobenius identities are given only on a set of density one, with the conclusions about Frobenius on that set.
\end{proposition}
\begin{proof}
By Chebotarev the union of the Frobenius conjugacy classes is dense, even on the set in~\textup{(iii)}.
In~\textup{(i)} the tuple of traces takes values in $B$ on this union by the linear coefficients of the $P_v$.
Since $B\subset\prod_a L_a$ is compact, the assertion follows.

In~\textup{(ii)} the reductions $\beta_m\circ T_m$ are compatible at Frobenius elements, hence everywhere.
Take $T\coloneqq\varprojlim_m\beta_m\circ T_m$ and apply Lemma~\ref{lem:continuous-reconstruction} over $L$.

To check the polynomials even when $\ell\leq N$, write $P_{m,v}=\sum_jp_{m,v,j}X^j$.
Newton's identities in $B_m[1/\ell]$ give
\[
 jp_{m,v,j}=-\sum_{b=1}^j p_{m,v,j-b}T_m(\Frob_v^b)
\]
in $B_m$ itself.
Applying $\beta_m$ and passing to the limit gives these identities for $P_v$ and $T$.
Over $L$ they determine the coefficients uniquely.
\end{proof}

For $K=F$ and $r$ of dimension $N$ and scalar weight $b$, let $\mathbb T$ be a commutative $\mathcal O$-algebra containing the coefficients of $P_v^{\mathbb T}\coloneqq\sum_{j=0}^N e_{L,v}^{r,j}X^j$ for $v\notin S$.
We approximate a character $\lambda:\mathbb T\to\mathcal O$ by maps
\begin{equation}\label{eq:approx-algebras}
 \theta_m:\mathbb T\twoheadrightarrow B_m,\qquad
 \beta_m:B_m\longrightarrow\mathcal O/\ell^m,\qquad
 \beta_m\theta_m=\lambda\bmod\ell^m.
\end{equation}
We take $P_{m,v}\coloneqq\theta_m(P_v^{\mathbb T})$ and $P_v\coloneqq\lambda(P_v^{\mathbb T})$.

\section{Congruences on compact inner forms}\label{s:congruences}
Keep $L$ and $\mathcal O$ as in \S\ref{s:pseudocharacters}.
Let a commutative $\mathcal O$-algebra $\mathbb T$ act on a finite free $\mathcal O$-module $M$ with $M[1/\ell]$ semisimple over $\mathbb T[1/\ell]$.
Fix a character $\lambda:\mathbb T\to\mathcal O$ and put $B\coloneqq\operatorname{im}(\mathbb T\to\End_{\mathcal O}M)$.

\begin{lemma}\label{lem:finite-hecke-algebra}
The algebra $B$ is finite, reduced and torsion-free over $\mathcal O$.
If a subquotient of $M/\ell^m$ contains a $\lambda$-eigenvector $u$ with $\operatorname{Ann}_{\mathcal O}(u)=\ell^m\mathcal O$, then $\lambda\bmod\ell^m$ factors through $B$.
\end{lemma}
\begin{proof}
The inclusion in $\End_{\mathcal O}M$ gives finiteness and torsion-freeness, and the faithful semisimple action of $B[1/\ell]$ gives reducedness.
Any $t\in\ker(\mathbb T\to B)$ kills $u$, so $\lambda(t)\in\ell^m\mathcal O$.
\end{proof}

\subsection{Fixed coefficients and supercuspidal types}\label{ss:omni-sc-types}
Let $H/F$ be an inner form compact modulo center at every real place.
Fix a tame level $U^\ell$ and an algebraic coefficient $W_L$ with central character $\zeta$.
Write $\zeta_{\infty}$ and $\zeta_{\ell}$ for its evaluations at infinity (via $\iota^{-1}$) and above $\ell$.
Take an automorphic character $\omega$ of $Z_H(\A_F)$ with
\[
 \omega_\infty=\zeta_\infty^{-1},\qquad \omega_f|_{Z_H(\A_f)\cap U^\ell}=1.
\]
Put $\widehat\omega\coloneqq\iota(\omega_f)\zeta_\ell^{-1}$ on $Z_H(\A_f)$.
On a compact open subgroup $\omega_f$ has finite image, so $\widehat\omega$ has compact image there in a finite extension of $L$.
Since $\widehat\omega$ is trivial on $Z_H(F)$ and $Z_H$ has finite class number, its full image is compact and lies in $\mathcal O^\times$ after enlarging $L$.

Let $U\subset H(F\otimes\Q_\ell)$ be compact open and $\Lambda$ an $\mathcal O$-module with continuous $U$-action on which $Z_H(F\otimes\Q_\ell)\cap U$ acts via $\zeta_\ell$.
Write $M(U^\ell U,\Lambda)$ for the functions $f:H(\A_f)\to\Lambda$ satisfying
\[
 f(\gamma gzu)=\widehat\omega(z)\,u_\ell^{-1}f(g)\qquad(\gamma\in H(F),\ z\in Z_H(\A_f),\ u\in U^\ell U).
\]
The map $f(g)\mapsto g_\ell f(g)$ identifies $M(U^\ell U,W_L)$ via $\iota$ with classical algebraic automorphic forms of central character $\omega$ on $H(\A_F)$.

Where $v\nmid\ell$ and $U^\ell$ has hyperspecial factor $K_v$, an $\mathcal O$-valued spherical operator $\phi$ of Lemma~\ref{lem:integral-spherical} acts by
\[
 (\phi f)(g)=\sum_{x\in H(F_v)/K_v}\phi(x)f(gx).
\]
This commutes with $U$-equivariant maps of coefficients.

Let $J/\Q_\ell$ be connected reductive and $m\geq1$.
An \emph{omni-supercuspidal type} of level $\ell^m$ is a compact open $U_m\subset J(\Q_\ell)$ with a continuous surjection $\lambda_m:U_m\to\Z/\ell^m\Z$ satisfying the following condition \cite[Definition~2.2.1]{FintzenShin}.
Every irreducible smooth representation of $J(\Q_\ell)$ containing $\chi\circ\lambda_m$ for some nontrivial character $\chi$ of $\Z/\ell^m\Z$ is supercuspidal.

\begin{lemma}[Types trivial on the center]\label{lem:central-trivial-types}
If $J_{\der}\ne1$, every open subgroup of $J(\Q_\ell)$ contains an omni-supercuspidal type of level $\ell^m$ with $\lambda_m|_{U_m\cap Z_J(\Q_\ell)}=0$.
\end{lemma}
\begin{proof}
We use Beuzart-Plessis's proof of \cite[Theorem~D.1]{FintzenShin}, valid in arbitrary residue characteristic.
Write $\mathfrak j=\mathfrak z\oplus\mathfrak j_{\der}$ orthogonally for a nondegenerate invariant form.
A regular element in the Lie algebra of an elliptic maximal torus of $J_{\der}$ gives an elliptic functional $Y_1\in\mathfrak j^*(\Q_\ell)$ vanishing on $\mathfrak z$ \cite[Remark~D.1]{FintzenShin}.
Here elliptic means nonzero on the Lie algebra of the unipotent radical of every proper parabolic.

For a lattice $\mathfrak L\subset\mathfrak j(\Q_\ell)$ write $\mathfrak L^\perp\coloneqq\{Y:\langle Y,\mathfrak L\rangle\subset\Z_\ell\}$.
By \cite[Lemma~D.2]{FintzenShin}, choose $\mathfrak L$ such that $Y_1+\mathfrak L^\perp\subset\mathfrak j^*(\Q_\ell)_{\mathrm{ell}}$ and $\langle Y_1,\mathfrak L\rangle=\ell^{-1}\Z_\ell$.
For sufficiently large $n$, \cite[Lemma~D.3, Proposition~D.4]{FintzenShin} give the desired type inside the prescribed subgroup by
\[
U_m\coloneqq\exp(\ell^n\mathfrak L),\qquad
 \lambda_m(\exp X)\coloneqq\ell^{1-n-m}\langle Y_1,X\rangle+\Z_\ell
 \in\ell^{-m}\Z_\ell/\Z_\ell\simeq\Z/\ell^m\Z.
\]
Indeed, for $\exp X$ central, $\exp(\operatorname{ad}X)=1$ forces $\operatorname{ad}X=0$ by local injectivity of the exponential.
Thus $X\in\mathfrak z$ and $\lambda_m(\exp X)=0$.
\end{proof}

Suppose $H_{\der}\ne1$ and fix $q\mid\ell$.
For $U=\prod_{v\mid\ell}U_v$ apply Lemma~\ref{lem:central-trivial-types} to $\Res_{F_q/\Q_\ell}H$ and $U_q$, and extend the resulting character trivially across the other factors.
Denote the resulting pair by $(U_m,\lambda_m)$.
Set
\begin{equation}\label{eq:Am}
 A_m\coloneqq\mathcal O[T]/\Bigl(\sum_{a=0}^{\ell^m-1}T^a\Bigr),\qquad
 \psi_m(u)\coloneqq T^{\lambda_m(u)}\in A_m^\times.
\end{equation}
Then $A_m/(T-1)=\mathcal O/\ell^m$.
For any $U_m$-stable lattice $W_{\mathcal O}\subset W_L$ we let $U_m$ act on $W_{\mathcal O}\otimes A_m$ by the algebraic action tensored with $\psi_m$.

For $g\in H(\A_f)$ and $K\coloneqq U^\ell U$ put
\[
 \Gamma_g\coloneqq H(F)\cap gKZ_H(\A_f)g^{-1}.
\]

\begin{lemma}[Arithmetic stabilizers]\label{lem:uniform-stabilizers}
There is a compact open $U_0\subset H(F\otimes\Q_\ell)$ stabilizing a lattice in $W_L$ such that for every compact open $U\subset U_0$,
\[
 \omega_f|_{Z_H(\A_f)\cap K}=1,\qquad \Gamma_g\subset Z_H(F)\quad(g\in H(\A_f)).
\]
Evaluation at representatives of $H(F)\backslash H(\A_f)/KZ_H(\A_f)$ identifies $M(K,\Lambda)$ with a finite direct sum of copies of $\Lambda$, compatibly with reduction and the twists in~\eqref{eq:Am}.
\end{lemma}
\begin{proof}
Put $H_{\mathrm{ad}}\coloneqq H/Z_H$.
Shrink $U_0$ to satisfy the condition on $\omega_f$, preserve a lattice and map into a torsion-free compact open in $H_{\mathrm{ad}}(F\otimes\Q_\ell)$.
The last condition follows by taking logarithms near $1$ in a faithful representation, also at $\ell=2$.
The image of $\Gamma_g$ in $H_{\mathrm{ad}}(F)$ is finite by compactness at infinity and the finite level condition.
It is therefore trivial by the choice at $\ell$.

The double quotient is finite by compactness modulo center.
If $\gamma=guzg^{-1}\in\Gamma_g$, with $u\in K$ and $z\in Z_H(\A_f)$, then $\gamma=uz$ and $u$ is central.
Thus $\widehat\omega(z)\zeta_\ell(u_\ell)^{-1}=\widehat\omega(\gamma)\iota(\omega_f(u))^{-1}=1$.
There is consequently no restriction on the values at the representatives.
\end{proof}

Assume $H_{\der}\ne1$. Take a second coefficient $W'_L$ with the same central character $\zeta$ as $W_L$, keeping $\omega$ fixed.
Let $S\supset S_\infty\cup\Sigma_\ell$ contain all places where $H$ is ramified or $U^\ell$ is not hyperspecial.
Let $\mathbb T$ be an $\mathcal O$-algebra of integral spherical operators outside $S$ as in Lemma~\ref{lem:integral-spherical}.

Fix an automorphic representation of $H$ with coefficient $W_L$, central character $\omega$ and nonzero $U^\ell$-invariants.
After enlarging $L$ finitely write $\lambda:\mathbb T\to\mathcal O$ for its eigencharacter.
For a type at $q$ as above and a $U_m$-stable lattice $W'_{\mathcal O}\subset W'_L$, put
\[
 M_m\coloneqq M(U^\ell U_m,W'_{\mathcal O}\otimes A_m),\qquad B_m\coloneqq\operatorname{im}(\mathbb T\to\End_{\mathcal O}M_m).
\]

\begin{proposition}[Approximation on the compact form]\label{prop:deep-level-weight-change}
For every $m\geq1$ one can choose the type and lattice so that the following hold.

\GSpPart{i} $M_m$ is finite free over $\mathcal O$ and $B_m$ is finite, reduced and torsion-free over $\mathcal O$.

\GSpPart{ii} The character $\lambda\bmod\ell^m$ factors through $B_m$ as in~\eqref{eq:approx-algebras}.

\GSpPart{iii} Every character of $B_m[1/\ell]$ over $\overline\Q_\ell$ occurs in an automorphic representation of $H$ with coefficient $W'_L$, central character $\omega$, nonzero $U^\ell$-invariants and supercuspidal component at $q$.
\end{proposition}
\begin{proof}
Choose $U_0=\prod_{v\mid\ell}U_{0,v}$ as in Lemma~\ref{lem:uniform-stabilizers} for both coefficients, fixing a nonzero vector in the $\ell$-component of the chosen representation.
Fix stable lattices $W_{\mathcal O},W'_{\mathcal O}$ and a primitive $\lambda$-eigenvector $f\in M(U^\ell U_0,W_{\mathcal O})$.
For some $g\in H(\A_f)$ and $\phi:W_{\mathcal O}\to\mathcal O$ we have $\phi(f(g))\in\mathcal O^\times$.

Choose a product subgroup $U\subset U_0$ acting trivially on both lattices modulo $\ell^m$.
Then $\widehat\omega$ is trivial modulo $\ell^m$ on $Z_H(\A_f)\cap K$ for $K=U^\ell U$.
Write $\mathcal F_m$ for the scalar-valued forms at level $K$ over $\mathcal O/\ell^m$ with this reduced central character.
By Lemma~\ref{lem:uniform-stabilizers}, for $\Lambda=W_{\mathcal O}$ or $W'_{\mathcal O}$ we have
\[
 M(K,\Lambda)/\ell^m=M(K,\Lambda/\ell^m)
 =\mathcal F_m\otimes_{\mathcal O/\ell^m}(\Lambda/\ell^m),
\]
with $\mathbb T$ acting on $\mathcal F_m$ alone.
Thus $u\coloneqq(1\otimes\phi)(f\bmod\ell^m)$ and any primitive $w'\in W'_{\mathcal O}/\ell^m$ give an eigenvector $u\otimes w'$ of character $\lambda\bmod\ell^m$ and annihilator $\ell^m\mathcal O$.

Choose $(U_m,\lambda_m)$ inside $U$.
By the same lemma $M_m$ is finite free, and $u\otimes w'$ belongs by restriction of level to
\[
 M(U^\ell U_m,W'_{\mathcal O}/\ell^m)=M_m/(T-1),
\]
a quotient of $M_m/\ell^m$ since $\ell^m\in(T-1)A_m$ by~\eqref{eq:Am}.
Compactness modulo center at infinity gives semisimplicity of the spherical action on $M_m[1/\ell]$, so Lemma~\ref{lem:finite-hecke-algebra} proves~\textup{(i)} and~\textup{(ii)}.

Finally $A_m\otimes_{\mathcal O}\overline\Q_\ell\simeq\prod_{\epsilon^{\ell^m}=1,\epsilon\ne1}\overline\Q_\ell$.
Each factor imposes a nontrivial character through $\lambda_m$, forcing supercuspidality at $q$ without changing $\omega$, $W'_L$ or $U^\ell$.
\end{proof}

\subsection{Changing the coefficient at fixed central character}
Let $J$ be a quasi-split common-multiplier group of real-elliptic classical factors and CM norm tori over a totally real field $F$ of arbitrary degree.

\begin{lemma}[Regularity on each constituent]\label{lem:toric-constituent-weights}
Any algebraic coefficient can be made regular on each constituent \textup{(}Definition~\ref{def:source-regularity}\textup{)} without changing its restriction to $Z_J$.

If $[F:\Q]$ is even and $J_{\der}\ne1$, Proposition~\ref{prop:deep-level-weight-change} then applies on $J^c$ of \cite[Proposition~\ref{BC-prop:low-rank-compact-transfer}\textup{(a)}]{BC} without changing the automorphic central character.
\end{lemma}
\begin{proof}
Translation by the product root lattice preserves the character on $Z_J$.
Within a constituent the toric factors contribute a common shift.
The minuscule spin and half-spin modules have multiplicity-one weights with distinct restrictions to the derived torus.

At each embedding the product root lattice has full rank in the derived weight space.
A sufficiently large translation along a generic dominant ray in this lattice therefore avoids all the finitely many hyperplanes where two of the required weights coincide, including those for the nontoric standard representations.
\end{proof}

\section{Construction and descent of the linear representations}\label{s:construction-main}
We induct on $\dim J_{\der}$ \cite[Lemma~\ref{BC-lem:complexity}]{BC}.
Let $F$ range over totally real fields of even degree and $J/F$ over quasi-split real-elliptic common-multiplier groups.
This includes pure tori, individual factors and basic CM pairs.
By \S\ref{ss:endo-hyper-endo-data}, every proper spectral source that contributes belongs to the same family.

For $d\geq0$, write $\mathcal A(d)$ for the following assertion, for all $\ell$ and $\iota$.
If $\dim J_{\der}\leq d$, every discrete L-cohomological $\sigma$ on $J$ admits a continuous semisimple representation
\[
 R_\sigma:\Gamma_{F,S_\sigma}\longrightarrow\GL_{\dim r_J}(\overline\Q_\ell)
\]
over a finite extension of $\Q_\ell$, unique up to isomorphism, with
\begin{equation}\label{eq:linear-induction-assertion}
 \det(1-XR_\sigma(\Frob_v))=\det(1-X\,\iota r_J(c_v(\sigma)))\qquad(v\notin S_\sigma).
\end{equation}
We call such an $R_\sigma$ a \emph{full-spin realization} of $\sigma$.

Assume $\mathcal A(<d)$, meaning $\mathcal A(d')$ for every $d'<d$.
We first treat individual factors and basic CM pairs by congruences and cohomology.
We then deduce the result for products by extracting the classical factors over CM fields.
All appeals to the induction hypothesis are over the same $F$.
Proposition~\ref{prop:even-basic-canonical} constructs the representations of the basic pairs of derived dimension $d$ before we use them in Propositions~\ref{prop:cm-pair-extraction} and~\ref{prop:toric-pair-reduction}.

\subsection{Initial and low-rank cases}\label{ss:initial-cases}
Let $K$ be CM or totally real and $\Xi^{\Cnorm}$ a regular C-algebraic cuspidal representation of $\GL_a(\A_K)$.
We normalize $\operatorname{rec}_v$ to send a spherical representation to its Satake parameter with geometric Frobenius.

\begin{proposition}[Normalization for $\GL_a$]\label{prop:GL-normalized-input}
There is a continuous semisimple representation $R(\Xi^{\Cnorm}):\Gamma_K\to\GL_a(\overline\Q_\ell)$ over a finite extension of $\Q_\ell$, unramified at every $v\nmid\ell$ where $\Xi_v^{\Cnorm}$ is spherical.
At each such $v$ the characteristic polynomial of $R(\Xi^{\Cnorm})(\Frob_v)$ agrees via $\iota$ with that of geometric Frobenius on $\operatorname{rec}_v(\Xi_v^{\Cnorm}|\det|_v^{(1-a)/2})$.
\end{proposition}
\begin{proof}
Existence follows from \cite[Theorem~A]{HLTT} and \cite[Corollary~V.4.2]{ScholzeTorsion}.
At a spherical place $v\nmid\ell$, \cite[Theorems~1 and~2]{Varma} give the asserted polynomial and trivial inertia on the semisimplification of the Weil representation.
The monodromy bound there forces the nilpotent operator to vanish as well.
For the coefficient field, a compact subgroup of $\GL_a(\overline\Q_\ell)$ is covered by the countably many closed subgroups obtained by intersecting with $\GL_a(L)$ for $L/\Q_\ell$ finite.
By Baire's theorem one is open.
Adjoin the entries of finitely many coset representatives to $L$.
\end{proof}

\begin{proposition}\label{prop:initial-cases}
Over any totally real $F$, Theorem~\ref{thm:main-thm} holds for discrete L-cohomological data on $\GSp_2$, on $\GSO_4^{D/F}$ for $D$ split, totally real or CM, and on $\GSO_2^{D/F}$ for any quadratic \'etale $D/F$.
Compatibility holds at every $v\nmid\ell$ where the datum and the discriminant algebra are unramified.
\end{proposition}
\begin{proof}
\emph{Rank one.}
For $\GSp_2=\GL_2$ the cuspidal data are Hilbert modular of weights $\geq2$.
With geometric Frobenius, \cite{CarayolHilbert,TaylorHilbert} realize $\pi^{\Cnorm}|\det|^{-1/2}$ by $r_{\mathrm{cl}}$.
By Brauer--Nesbitt and Chebotarev this is $R(\pi^{\Cnorm})$ of Proposition~\ref{prop:GL-normalized-input}, hence unramified at every spherical $v\nmid\ell$.
Thus $r_{\pi,\iota}\coloneqq r_{\mathrm{cl}}\otimes\varepsilon_\ell$ matches $\pi=\pi^{\Cnorm}|\det|^{1/2}$.
Residual data $\pi^{\Cnorm}$ are of the form $\chi\circ\det$ \cite{MoeglinWaldspurgerResidual} with $\chi$ algebraic, giving $\chi_\ell\otimes(1\oplus\varepsilon_\ell)$.
For $\GSO_2^{D/F}\simeq\Res_{D/F}\G_m$ we have $a_G=0$. Class field theory, followed by induction if $D$ is a field, works for every L-algebraic character.

\emph{Rank two.}
In the split case
\[
 \GSO_4\simeq(\GL_2\times\GL_2)/\{(zI_2,z^{-1}I_2)\},\qquad
 \GSpin_4\simeq\{(A,B)\in\GL_2^2:\det A=\det B\},
\]
with $\spin(A,B)=A\oplus B$.
Descending by interchange of the factors, we have for any quadratic \'etale $D/F$
\[
 1\longrightarrow\Res^1_{D/F}\G_m\longrightarrow\Res_{D/F}\GL_2
 \xrightarrow{p}\GSO_4^{D/F}\longrightarrow1,\qquad \simil\circ p=N_{D/F}\circ\det.
\]
Both adjoint groups are $\Res_{D/F}\PGL_2$.
The two maps to this group are surjective on rational and adelic points by Hilbert~90, since their kernels are $\Res_{D/F}\G_m$ and $\G_m$.
They are likewise surjective on hyperspecial subgroups at unramified places.
Thus each element of $\GSO_4^{D/F}(\A_F)$ lies in the image of $p$ up to the center, and the automorphic quotients modulo center agree.

It follows that the pullback $\tau^{\Cnorm}$ of $\pi^{\Cnorm}$ to $\GL_2(\A_D)$ is nonzero, irreducible and discrete, and spherical wherever $\pi$ and $D/F$ are unramified.
It is cohomological for the pulled-back coefficient, since $p$ induces an isomorphism of adjoint groups and the central characters match.
As $a_{\GSO_4}=1/2$, we must realize $\tau\coloneqq\tau^{\Cnorm}|\det|_D^{1/2}$.

For split $D$ take the direct sum of the two rank-one constructions.
For $D$ a field take $\Ind_{\Gamma_D}^{\Gamma_F}r_\tau$.
Use the rank-one construction over $D$ if $D$ is totally real or $\tau$ is residual, and $r_\tau\coloneqq R(\tau^{\Cnorm})\otimes\varepsilon_\ell$ from Proposition~\ref{prop:GL-normalized-input} for cuspidal $\tau$ over CM $D$.
This matches full spin at split places.
At an inert place Frobenius interchanges the summands, and
\[
 \det\Bigl(1-X\vierkant{0}{Q}{P}{0}\Bigr)=\det(1-X^2QP),
\]
as required for induction.
Induction across an unramified extension preserves unramifiedness.

All these constructions preserve semisimplicity and admit finite coefficient fields.
Uniqueness follows by Brauer--Nesbitt and Chebotarev.
\end{proof}

Let $K$ be a CM field containing a totally real field $F$ and fix a CM type of $K$.
Let $\omega$ be a Hecke character of $F$ with $\omega_y(r)=r^{2u_y}$ for $r>0$ and $u_y\in\C$ at $y\mid\infty$.
Choose integers $k_w$ at the infinite places of $K$.

\begin{lemma}[CM Hecke characters with prescribed infinity type]\label{lem:cm-hecke-calibration}
There is a Hecke character $\theta$ of $K$ with
\[
 \theta_w(z)=(z/|z|)^{k_w}|z|^{-2u_{w|_F}}\qquad(w\mid\infty).
\]
For any finite set $T$ of finite places of $F$, a finite-order Hecke character $\phi$ of $K$ can be chosen so that $\theta\phi$ is unramified above $T$.
If $\theta$ is already unramified there, one may prescribe the values of $\phi$ at the Frobenius elements above $T$ to be roots of unity of odd prime order or $1$.
\end{lemma}
\begin{proof}
The real parts $\operatorname{Re}(u_y)$ are parallel since $|\omega|$ is a power of the idelic norm.
After removing this norm twist, it suffices by \cite[Lemma~2.3.1]{PatrikisVariations} to check that the proposed infinity type has finite image on the units of $K$.

For $\beta\in\mathcal O_K^\times$, $\beta/\bar\beta$ is a root of unity, so the angular factors have finite image.
The square of the radial part on $\beta$ is
\[
 \prod_{w\mid\infty}|\iota_w(\beta)|^{-4u_{w|_F}}
 =\omega_f(N_{K/F}\beta),
\]
where $\iota_w$ denotes the chosen embedding and $y(N_{K/F}\beta)=\prod_{w\mid y}|\iota_w(\beta)|^2>0$.
The right side has finite image since $\omega_f$ is smooth on the compact group of finite idelic units.

At each $w\mid T$, prescribe $\phi_w=\theta_w^{-1}$ on the units and $\phi_w(\varpi_w)=1$, or take the specified unramified character in the second case.
Let $m$ be the least common multiple of the prescribed orders.
By Grunwald--Wang \cite[Chapter~X, Theorem~5]{ArtinTate}, a global character of order dividing $2m$ realizes these local characters.
Order dividing $m$ suffices unless the prescribed characters have nontrivial product on the exceptional class of \cite[Proposition~2.1 and Theorem~2.2]{WangGrunwald}.
Finite-order characters of $K$ are trivial at infinity.
\end{proof}

Let $D/F$ be CM quadratic and put $J\coloneqq J(G,D)$ with $G=\GSp_2$ or $G=\GSO_4^{B/F}$ for $B$ split or totally real quadratic.
Use $B\coloneqq F$ for $\GSp_2$ and $B\coloneqq F\times F$ for split $\GSO_4$.
Fix a CM type on $D$.
Write $B=\prod_a B_a$ as a product of fields and $K_a\coloneqq B_aD$.

\begin{proposition}[Basic CM pairs of low rank]\label{prop:low-rank-toric-closure}
Every discrete L-cohomological $\pi$ on $J$ admits a full-spin realization.
\end{proposition}
\begin{proof}
Extend $\pi^{\Cnorm}$ to a discrete product $\Sigma^{\Cnorm}\boxtimes\psi$ on $G\times\Res_{D/F}\G_m$ by \cite[Proposition~\ref{BC-prop:product-satake}]{BC}.
Pull $\Sigma^{\Cnorm}$ back to $\GL_2(\A_B)$ as in Proposition~\ref{prop:initial-cases}, obtaining a discrete product $\boxtimes_a\Pi_a^{\Cnorm}$.
The spin summands are indexed by the embeddings of $B$ over $F$.
Tensoring with the two coordinate characters of $\widehat T_D$, where $T_D\coloneqq\Res_{D/F}\G_m$, gives one Weil orbit for each $a$.
The stabilizer is $W_{K_a}$ since $B_a$ and $D$ are linearly disjoint.

\emph{Real weights.}
At $y\mid\infty$ write $z^Wu^{k_y}$ for the character of the coefficient on the connected center, in coordinates $(zI,zu)$ with $u\bar u=1$.
Here $W$ is parallel by \S\ref{ss:normalization}.
For a real place $x\mid y$ of $B_a$, let $m_{a,x}$ be the corresponding derived $\SL_2$ highest weight.
The K\"unneth formula for relative Lie algebra cohomology on the derived group gives cohomology of $\Pi_{a,x}^{\Cnorm}$ with this derived coefficient.
The action of $(-I,1)$ in $J$ gives
\begin{equation}\label{eq:low-rank-central-parity}
 m_{a,x}\equiv W+k_y\pmod2,
\end{equation}
since in orthogonal rank two both $(-I_2,I_2)$ and $(I_2,-I_2)$ map to $-I$.

Write $r^{2e_y}$ for the positive-scalar character of $\Pi_{a,x}^{\Cnorm}$.
The exponent $e_y$ is independent of $(a,x)$ above $y$ since in rank two the pullback is trivial on the norm-one torus.
The toric and scalar characters therefore satisfy
\[
 \psi_y(z)=(z/|z|)^{-k_y}|z|^{2b_y},\qquad 2e_y+2b_y=-W.
\]
Each $\Pi_a^{\Cnorm}$ is cuspidal or a character through the determinant \cite{MoeglinWaldspurgerResidual}.
In the first case $\Pi_{a,x}^{\Cnorm}$ is the discrete series of lowest weight $m_{a,x}+2$ twisted by $|\det|^{e_y}$, with parameters $(z/|z|)^{\pm(m_{a,x}+1)}|z|^{2e_y}$ on $\C^\times$.
In the second case $m_{a,x}=0$ and the parameters are $|z|^{2e_y\pm1}$.

\emph{Realization over $K_a$.}
Use the CM type on $K_a$ induced from $D$.
For an archimedean place $w\mid x\mid y$ of $K_a$ put $d_{a,w}\coloneqq m_{a,x}+1$.
Apply Lemma~\ref{lem:cm-hecke-calibration} to $K_a/B_a$ and the central character of $\Pi_a^{\Cnorm}$ to obtain $\theta_a$ with infinity type $(z/|z|)^{d_{a,w}}|z|^{-2e_y}$.

If $\Pi_a^{\Cnorm}$ is cuspidal, put $U_a\coloneqq\mathrm{BC}_{K_a/B_a}(\Pi_a^{\Cnorm})\otimes\theta_a$ using cyclic base change \cite{ArthurClozel}.
Its parameters at $w$ are $(z/\bar z)^{d_{a,w}}\oplus1$.
When $U_a$ remains cuspidal, $U_a|\det|^{1/2}$ is regular C-algebraic, so Proposition~\ref{prop:GL-normalized-input} gives $R_a\coloneqq R(U_a|\det|^{1/2})$ realizing $U_a$.
When the base change splits, take $R_a$ from the two algebraic characters by class field theory.
For $\Pi_a^{\Cnorm}=\chi\circ\det$ take $R_a$ to be the sum of the Galois characters of $(\chi\circ N_{K_a/B_a})\theta_a|\cdot|_{K_a}^{\pm1/2}$, whose infinity types are $z$ and $\bar z^{-1}$.

The character $\zeta_a\coloneqq(\psi\circ N_{K_a/D})|\cdot|_{K_a}^{1/2}\theta_a^{-1}$ has radial exponent $1-W$ and angular exponent $-k_y-d_{a,w}$.
These integers have the same parity by~\eqref{eq:low-rank-central-parity}, so $\zeta_a$ is algebraic.
Put
\begin{equation}\label{eq:low-rank-toric-galois}
 R_\pi\coloneqq\bigoplus_a\Ind_{\Gamma_{K_a}}^{\Gamma_F}
                 (R_a\otimes\zeta_{a,\ell}).
\end{equation}

\emph{Compatibility.}
At a good $v$ with all auxiliary data unramified above it, each Frobenius cycle in orbit $a$ corresponds to $w\mid v$ in $K_a$.
Its factor is $\det(1-X^{f(w/v)}(R_a\otimes\zeta_{a,\ell})(\Frob_w))$.
Indeed, $\theta_a$ cancels and $|\cdot|_{K_a}^{1/2}$ supplies the factor $q_w^{-a_J}$ taking $\pi^{\Cnorm}$ to $\pi$, since $a_J=1/2$.
This proves the prescribed polynomial and trivial inertia almost everywhere.

For any given good $v$, \cite[Proposition~\ref{BC-prop:product-good-extension}]{BC} makes $\Sigma^{\Cnorm}$ and $\psi$ spherical there by finite-order twists preserving their restriction to $J$ and their infinity types.
Lemma~\ref{lem:cm-hecke-calibration} likewise makes each $\theta_a$ unramified above $v$.
The new representation works at $v$ by spherical restriction \cite[Lemma~\ref{BC-lem:spherical-derived-restriction}\textup{(a)}]{BC} and agrees with the first almost everywhere, hence is isomorphic to it by Brauer--Nesbitt and Chebotarev.
\end{proof}

\subsection{Individual factors and basic CM pairs over even-degree fields}
Let $F$ be totally real of even degree and let $J,J^c$ be as in \cite[Proposition~\ref{BC-prop:low-rank-compact-transfer}]{BC}.
Take $S$ to be $S_\infty$ together with finitely many rational fibers containing $\Sigma_\ell$ and the ramification of $F$, $J$ and its factor discriminants.
Fix a discrete L-cohomological $\pi$ on $J$ or $J^c$, spherical outside $S$.
Put $d\coloneqq\dim J_{\der}$.
In the next corollary, a realization outside $S$ means a full-spin realization with $S$ in place of $S_\pi$.

For the canonical embedding $\eta_0$, the source $\sigma_0$ of \cite[Proposition~\ref{BC-prop:ordinary-local-source-alternative}\textup{(ii)}]{BC} is our $\sigma_0^{\Cnorm}$.
Then $\sigma_0\coloneqq\sigma_0^{\Cnorm}|\simil|^{a_H}$ is L-cohomological and spherical outside $S$.
Since $H$ is unramified outside $S$ and the finite part of $S$ is a union of rational fibers, the proposition gives
\[
 S_{\sigma_0}\subset S,\qquad \eta_0(c_v(\sigma_0))=c_v(\pi)\quad(v\notin S).
\]

\begin{corollary}[Stability or a proper source]\label{cor:regular-local-induction-alternative}\leavevmode\par\nobreak
\GSpPart{i} Suppose the coefficient is regular and standard-regular and the near-equivalence datum of $\pi$ fails ordinary \textup{(ST)}.
There is a proper real-elliptic ordinary block group $H$ of $J$, possibly iterated, with canonical Clifford embedding $\eta_0:{}^LH\to{}^LJ$, both unramified outside $S$.
For every finite union $T$ of rational fibers disjoint from $S$ there is a discrete L-cohomological $\sigma_T$ on $H$ with $T\cap S_{\sigma_T}=\varnothing$ and
\[
 \eta_0(c_v(\sigma_T))=c_v(\pi)\qquad(v\in T\text{ and almost everywhere}).
\]

\GSpPart{ii} Under the hypotheses of~\textup{(i)}, $\mathcal A(<d)$ gives a realization of $\pi$ outside $S$.

\GSpPart{iii} At arbitrary weight, $\mathcal A(<d)$ gives a realization of $\pi$ outside $S$ whenever a proper ordinary source $\sigma_0$ as above exists.
\end{corollary}
\begin{proof}
For~\textup{(i)} on $J$, apply \cite[Corollary~\ref{BC-cor:regular-common-generic} and Proposition~\ref{BC-prop:finite-place-source-repair}]{BC} to $\pi^{\Cnorm}$ since $S_\pi\subset S$.
On $J^c$, \cite[Proposition~\ref{BC-prop:ordinary-local-source-alternative}]{BC} applied to $\pi^{\Cnorm}$ gives either a cohomological representation of $J$ with the same Satake classes outside $S$, hence the same failure of \textup{(ST)}, or a proper source as in~\textup{(iii)}.
In the latter case take $\sigma_T\coloneqq\sigma_0$ for every $T$.

In both~\textup{(ii)} and~\textup{(iii)}, $\dim H_{\der}<d$ and $r_J\circ\eta_0\simeq r_H$ by \cite[Lemma~\ref{BC-lem:complexity} and Proposition~\ref{BC-prop:clifford-central-comparison}]{BC}.
For~\textup{(iii)} apply $\mathcal A(<d)$ directly to $\sigma_0$.

For~\textup{(ii)} apply $\mathcal A(<d)$ first to $\sigma_\varnothing$.
This gives the prescribed polynomial almost everywhere.
Take $T$ to consist of the rational fibers of all exceptional places outside $S$, including those of ramification.
The realization of $\sigma_T$ works on $T$ and agrees with the first one almost everywhere.
By Brauer--Nesbitt and Chebotarev they are isomorphic, giving the assertion outside $S$.
\end{proof}

\begin{proposition}[Individual factors and basic CM pairs]\label{prop:even-basic-canonical}
For an individual real-elliptic classical factor or a basic CM pair $J$ with $\dim J_{\der}=d$, the hypothesis $\mathcal A(<d)$ gives a full-spin realization of every discrete L-cohomological datum on $J$.
\end{proposition}
\begin{proof}
Propositions~\ref{prop:initial-cases} and~\ref{prop:low-rank-toric-closure} treat symplectic rank~$1$ and orthogonal rank~$2$.
For the other ranks use the Shimura form of Proposition~\ref{prop:toric-common-shimura} and the compact form $J^c$ of \cite[Proposition~\ref{BC-prop:low-rank-compact-transfer}\textup{(a)}]{BC}.
The Euler--Poincar\'e coefficient on $J$ is nonzero at arbitrary weight by part~\textup{(b)} of the same proposition.

Take $S\coloneqq S_\sigma$ for the given datum $\sigma$.
By \cite[Proposition~\ref{BC-prop:ordinary-local-source-alternative}]{BC}, we either have a proper source, treated by Corollary~\ref{cor:regular-local-induction-alternative}\textup{(iii)}, or the spherical character of $\sigma^{\Cnorm}$ outside $S$ occurs on $J^c$.

In the latter case choose $W'$ regular on each constituent with unchanged central character by Lemma~\ref{lem:toric-constituent-weights}.
Let $\mathbb T$ be the $\mathcal O$-algebra generated by the operators $e_{L,v}^{r_J,j}$ of~\eqref{eq:hecke-normalization} for $v\notin S$ and $1\le j\le\dim r_J$.
They are integral by Lemma~\ref{lem:integral-spherical} and on $\sigma^{\Cnorm}$ give the coefficients in~\eqref{eq:linear-induction-assertion} since $r_J$ has scalar weight one.

Fix $q\mid\ell$ and apply Proposition~\ref{prop:deep-level-weight-change} with $\omega=\omega_{\sigma^{\Cnorm}}$.
Each character of $B_m[1/\ell]$ occurs with coefficient $W'$ and a supercuspidal component at $q$.
If ordinary \textup{(ST)} fails, Corollary~\ref{cor:regular-local-induction-alternative}\textup{(ii)} gives the required representation on $\Gamma_{F,S}$.

Otherwise Proposition~\ref{prop:toric-stable-transfer}\textup{(i)} transfers the constituent to a cuspidal $(\sigma')^{\Cnorm}$ on $J$ with the same finite components.
Then $\sigma'$ is L-cohomological, is supercuspidal at $q$ and satisfies $S_{\sigma'}\subset S$.
Theorem~\ref{thm:toric-stable-seed} gives the representation on $\Gamma_{F,S}$.
In both cases Proposition~\ref{prop:integral-interpolation} recovers the representation at the original weight.
\end{proof}

\subsection{Reduction of products to basic pairs and CM patching}\label{ss:patching}
Let $\Gamma$ be profinite, $\chi:\Gamma\to\overline\Q_\ell^\times$ a continuous character of infinite image and $V_0$ a continuous semisimple representation of dimension $2N$.

\begin{lemma}[Division by $1+\chi$]\label{lem:odd-character-division}
Suppose that for arbitrarily large $m$ there is a continuous semisimple representation $V_m$ with
\[
 [V_m]=(1-\chi+\chi^2-\cdots+\chi^{2m})[V_0]
\]
in the Grothendieck group.
Then $V_0\simeq W\oplus(W\otimes\chi)$ for a semisimple $N$-dimensional summand $W$, unique up to isomorphism.
\end{lemma}
\begin{proof}
For irreducible $U$ the twists $U\otimes\chi^a$ are distinct by their determinants.
Record their multiplicities in $V_0$ as the coefficients of $f\in\Z_{\geq0}[X,X^{-1}]$.
Then $P_m f$ has nonnegative coefficients for $P_m\coloneqq\sum_{j=0}^{2m}(-X)^j$.

For $2m$ larger than the width of the support of $f$, two successive coefficients in the middle are $f(-1)$ and $-f(-1)$ in some order.
Thus $f=(1+X)g$ with $g\in\Z[X,X^{-1}]$.
For $m$ large the two summands in $P_m f=g+X^{2m+1}g$ have disjoint supports, so $g$ has nonnegative coefficients.
These determine $W$ uniquely on each orbit.
\end{proof}

Let $G$ be a quasi-split real-elliptic symplectic or even orthogonal similitude factor with $G_{\der}\ne1$.
Take $D/F$ CM quadratic with involution $c$ and put $N\coloneqq\dim\spin_G$.
Let $\Sigma^{\Cnorm}$ be a discrete automorphic representation of $G$ with cohomological derived real components and central character $r\mapsto r^{u_y}$ on the positive scalars at $y$. Put $\Sigma\coloneqq\Sigma^{\Cnorm}|\simil|^{a_G}$.
Define $p_y\in\Z/2\Z$ by the action $(-1)^{p_y}$ of $-I$ on the derived coefficient.
This is also its action on $\Sigma_y^{\Cnorm}$, since real ellipticity puts $-I$ in the identity component of the derived maximal compact subgroup.

Choose $k_y\equiv p_y\pmod2$, not all zero.
Apply Lemma~\ref{lem:cm-hecke-calibration} to $K=D$ and $\omega_{\Sigma^{\Cnorm}}$, with $u_y/2$ in place of $u_y$, to obtain a Hecke character $\theta$ of $D$ with
\begin{equation}\label{eq:cm-pair-character}
 \theta_y(z)=(z/|z|)^{k_y}|z|^{-u_y}.
\end{equation}
Then $\chi\coloneqq\theta^c/\theta$ has infinity type $(z/\bar z)^{-k_y}$, so it is algebraic and its $\ell$-adic character $\chi_\ell$ has infinite image.

Call $w\mid v\mid p$ \emph{good for $(\Sigma,\theta)$} if $p\ne\ell$ is unramified in $F$ and $G,D/F,\Sigma,\theta$ are unramified everywhere above $p$.
For such $w$ put
\begin{equation}\label{eq:cm-pair-selected-parameter}
A_w\coloneqq\iota\bigl(\spin_G(c_v(\Sigma))^{f(w/v)}\theta_w(\varpi_w)\bigr).
\end{equation}
Here $\spin_G(c_v(\Sigma))^{f(w/v)}=q_w^{-a_G}\spin_G(c_v(\Sigma^{\Cnorm}))^{f(w/v)}$ by~\eqref{eq:normalization}.

\begin{proposition}[Extracting a classical factor over a CM field]\label{prop:cm-pair-extraction}
Assume that full-spin realizations exist for the discrete L-cohomological constituents of
\[
 (\Sigma\boxtimes\theta\chi^{-m}\phi)|_{J(G,D)}
\]
for all $m\geq0$ and all finite-order Hecke characters $\phi$ of $D$.
Then there is a continuous semisimple $W_{\Sigma,\theta}:\Gamma_D\to\GL_N(\overline\Q_\ell)$ over a finite extension of $\Q_\ell$ with the following properties.

\GSpPart{i} At each $w$ good for $(\Sigma,\theta)$ it is unramified with Frobenius polynomial $\det(1-XA_w)$.

\GSpPart{ii} For every such $\phi$ one has $W_{\Sigma,\theta\phi}\simeq W_{\Sigma,\theta}\otimes\phi_\ell$.
\end{proposition}
\begin{proof}
Fix $\phi$ and $m$. Translate an automorphic form in $\Sigma^{\Cnorm}\boxtimes\theta\chi^{-m}\phi$ so that its restriction to $J(G,D)$ is nonzero.
The exponents $u_y$ and $-u_y$ cancel, so the restricted central character is unitary. The square-integrability criterion for constant terms is unchanged since the groups have the same derived group \cite[Lemma~I.4.11]{MoeglinWaldspurgerSpectral}.
Thus the restriction has a discrete constituent $\tau^{\Cnorm}$. It is cohomological for scalar weight $0$ and toric weight $-(2m+1)k_y$ since $(2m+1)k_y\equiv p_y\pmod2$.

Since $a_{J(G,D)}=a_G$, $\tau$ occurs in the restriction in the statement. Let $R_m$ be its full-spin realization.
For any $p$ good for the twisted data, the local constituents above $p$ form a single orbit with open stabilizers and include a spherical constituent by \cite[Lemma~\ref{BC-lem:spherical-derived-restriction}\textup{(a)}]{BC}.
Since the torus is central, weak approximation for $G$ \cite[Lemma~\ref{BC-lem:similitude-weak-approximation}]{BC} gives a rational conjugate spherical throughout the fiber of $p$.
The Satake classes are unchanged almost everywhere by the same restriction formula, so Brauer--Nesbitt and Chebotarev identify the new realization with $R_m$.

Take $\phi=1$ and put $V_m\coloneqq(R_m|_{\Gamma_D}\otimes\chi_\ell^m)^{\ssimple}$.
At a good $w$ let $x\coloneqq\chi_\ell(\Frob_w)$.
The two toric characters give
\[
 V_m(\Frob_w)^{\ssimple}\sim A_w\oplus x^{2m+1}A_w.
\]
Since $1+x^{2m+1}=(1+x)\sum_{j=0}^{2m}(-x)^j$, comparison of traces by Chebotarev gives
$[V_m]=(1-\chi_\ell+\cdots+\chi_\ell^{2m})[V_0]$.
Lemma~\ref{lem:odd-character-division} gives $W_{\Sigma,\theta}$.
It is defined over a finite extension since the idempotent cutting it out of $V_0$ has only finitely many entries.

The decomposition of $V_0$ gives
\[
 (1+x^j)\Tr\bigl(W_{\Sigma,\theta}(\Frob_w)^j\bigr)=(1+x^j)\Tr(A_w^j)
 \qquad(1\leq j\leq N).
\]
By \cite[Lemma~\ref{BC-lem:finite-character-values}]{BC} all these factors $1+x^j$ are nonzero on a set of density one.
This proves~\textup{(i)} there.
The same argument applies with $\theta\phi$ in place of $\theta$, since the ratio changes only by a finite-order character.
Comparing on the intersection of these sets proves~\textup{(ii)} by Brauer--Nesbitt and Chebotarev.

If some $1+x^j=0$, then $cw\ne w$ since otherwise $x=1$.
By Lemma~\ref{lem:cm-hecke-calibration} choose $\phi$ unramified above $p$ and trivial at the places above $p$ other than $w,cw$, with
\[
1+\Bigl(x\,\iota\Bigl(\frac{\phi_{cw}(\varpi_{cw})}{\phi_w(\varpi_w)}\Bigr)\Bigr)^j\ne0
 \qquad(1\leq j\leq N).
\]
Only finitely many ratios are excluded, so roots of unity of sufficiently large odd prime order suffice.
Apply the nonexceptional formula to $W_{\Sigma,\theta\phi}$ at $w$ and twist back using~\textup{(ii)}.
\end{proof}

Let $J$ be the common-multiplier group of quasi-split real-elliptic classical factors $G_1,\ldots,G_r$ with $G_{i,\der}\ne1$ and CM norm tori $T_j\coloneqq\Res_{D'_j/F}\G_m$ for $1\leq j\leq s$.

\begin{proposition}[Products with CM tori]\label{prop:toric-pair-reduction}
Suppose $s\geq1$.
If every discrete L-cohomological datum on each $J(G_i,D'_1)$ admits a full-spin realization, so does every such datum on $J$.
\end{proposition}
\begin{proof}
Fix a discrete L-cohomological $\pi$ on $J$. Extend $\pi^{\Cnorm}$ to a discrete product $(\boxtimes_i\Sigma_i^{\Cnorm})\boxtimes(\boxtimes_j\psi_j)$ by \cite[Proposition~\ref{BC-prop:product-satake}]{BC}.
Since $J_{\der}=\prod_i G_{i,\der}$, K\"unneth for relative Lie algebra cohomology gives cohomological derived real components for each $\Sigma_i^{\Cnorm}$.
Write $u_{i,y}^{\Cnorm}$ for the exponent of $\Sigma_i^{\Cnorm}$ on positive scalars, $p_{i,y}$ for its derived parity and $\psi_{j,y}(z)=(z/|z|)^{n_{j,y}}|z|^{2b_{j,y}}$.
Let $(W,(k_{j,y}))$ be the central weights of the coefficient.
Evaluation on the common sign, the norm-one tori and positive scalars gives
\begin{equation}\label{eq:toric-pair-central-relations}
 \sum_i p_{i,y}\equiv W+\sum_j k_{j,y}\pmod2,\qquad n_{j,y}=-k_{j,y},\qquad \sum_i u_{i,y}^{\Cnorm}+2\sum_j b_{j,y}=-W.
\end{equation}

For each $i$ choose $k'_{i,y}\equiv p_{i,y}\pmod2$, not all zero, and a character $\theta_i$ of $D'_1$ as in~\eqref{eq:cm-pair-character}.
Set $\Sigma_i\coloneqq\Sigma_i^{\Cnorm}|\simil|^{a_{G_i}}$ and take $W_i\coloneqq W_{\Sigma_i,\theta_i}$ from Proposition~\ref{prop:cm-pair-extraction}.
Put $K\coloneqq D'_1\cdots D'_s$ and $\Delta\coloneqq\Gal(K/F)$.

For $\epsilon\in\{+,-\}^s$ let $\psi_\epsilon$ be the product of the $\psi_j\circ N_{K/D'_j}$, conjugating $\psi_j$ when $\epsilon_j=-$.
By~\eqref{eq:toric-pair-central-relations} the character
$\zeta_\epsilon\coloneqq\psi_\epsilon\prod_i(\theta_i\circ N_{K/D'_1})^{-1}$
has radial exponent $-W$ and angular exponent congruent to $W$ modulo $2$.
It is therefore algebraic.
Set
\begin{equation}\label{eq:toric-pair-galois}
 \rho_\epsilon\coloneqq\Bigl(\bigotimes_i W_i|_{\Gamma_K}\otimes\zeta_{\epsilon,\ell}\Bigr)^{\ssimple},\qquad
 R_\pi\coloneqq\bigoplus_{[\epsilon]_\Delta}\Ind_{\Gamma_K}^{\Gamma_F}\rho_\epsilon.
\end{equation}
The action of $\Delta$ on the choices is free since a stabilizer fixes each $D'_j$.
Thus $\dim R_\pi=2^s\prod_i\dim\spin_{G_i}$.
Where all data are unramified above a good rational prime, the factors from the $\theta_i$ in~\eqref{eq:cm-pair-selected-parameter} cancel those from $\zeta_\epsilon$.
Since $\sum_i a_{G_i}=a_J$, each Frobenius cycle gives the required factor of the polynomial for $r_J$, as in~\eqref{eq:low-rank-toric-galois}.

For a given good place $v\mid p$, apply \cite[Proposition~\ref{BC-prop:product-good-extension}]{BC} to make all factors spherical at every $v'\mid p$.
The finite-order twists are trivial on $J$ and at infinity.
Lemma~\ref{lem:cm-hecke-calibration} also makes the $\theta_i$ unramified above $p$ by finite-order twists.
Satake restriction to $J$ and to each $J(G_i,D'_1)$ is compatible with the dual maps by \cite[Lemma~\ref{BC-lem:spherical-derived-restriction}\textup{(a)}]{BC}.
Thus the new representation works at $v$ and agrees with the old one almost everywhere.
Apply Brauer--Nesbitt and Chebotarev.
\end{proof}

Let $\mathscr E$ be a family of quadratic extensions of a totally real field $F$.
For every finite extension $M/F$ and finite set $T$ of finite places of $F$, we require an $E\in\mathscr E$ linearly disjoint from $M$ over $F$ in which all $v\in T$ split.
This holds for the family of totally real quadratic extensions for which $\chi_{E/F}=\nu^2$ for some Hecke character $\nu$ with $\nu_\infty=1$, by \cite[Proposition~\ref{BC-prop:quartic-quadratic-supply}]{BC}.
Lemma~\ref{lem:cm-quadratic-supply} below treats the CM family.

Fix a finite set $S\supset S_\infty\cup\Sigma_\ell$ and polynomials $P_v\in\overline\Q_\ell[X]$ for $v\notin S$.
For each $E\in\mathscr E$ let $r_E$ be a continuous finitely ramified semisimple $N$-dimensional representation of $\Gamma_E$ over $\overline\Q_\ell$.

\begin{corollary}[Linear quadratic patching]\label{cor:split-prime-patching}
Suppose that whenever $v\notin S$ splits in $E$ and its entire rational fiber is unramified in $E$, the representation $r_E$ is unramified at all $w\mid v$ with
\[
 \det(1-Xr_E(\Frob_w))=P_v.
\]
Then there is a unique continuous semisimple $r_F$ of $\Gamma_F$ up to isomorphism with $r_F|_{\Gamma_E}\simeq r_E$ for all $E\in\mathscr E$.
It is unramified with Frobenius polynomial $P_v$ at every $v\notin S$, and is defined over a finite extension of $\Q_\ell$ if some $r_E$ is.
\end{corollary}
\begin{proof}
Places of $EE'$ of degree one over $F$ have density one in $EE'$.
Comparing there gives $r_E|_{\Gamma_{EE'}}\simeq r_{E'}|_{\Gamma_{EE'}}$ by Brauer--Nesbitt and Chebotarev.
The same argument for places of $E$ gives $\Gal(E/F)$-invariance of $r_E$.
Thus \cite[\S4.3, Lemma~1]{SorensenHS} patches the $r_E$ to a continuous semisimple $r_F$.

For $v\notin S$, take $E$ splitting the entire rational fiber of $v$.
Then $E_w=F_v$ for $w\mid v$, giving trivial inertia and polynomial $P_v$.
These determine $r_F$ up to isomorphism.

If $r_{E_0}$ is defined over a finite extension $L_0/\Q_\ell$, conjugate $r_F$ so that $r_F|_{\Gamma_{E_0}}=r_{E_0}$.
Adjoin to $L_0$ the entries of $r_F(\tau)$ for one $\tau\notin\Gamma_{E_0}$.
\end{proof}

\begin{lemma}[CM quadratic fields]\label{lem:cm-quadratic-supply}
The family of CM quadratic extensions of $F$ satisfies the condition preceding Corollary~\ref{cor:split-prime-patching}.
\end{lemma}
\begin{proof}
Given $M$ and $T$, choose by Chebotarev a finite place $u\notin T$ of odd residue characteristic split completely in the Galois closure of $M/F$.
By weak approximation take $d\in F^\times$ totally negative, a square at each $v\in T$ and a nonsquare unit at $u$.
Then $F(\sqrt d)$ is CM, splits $T$ and is inert at $u$, hence disjoint from $M$.
\end{proof}

\begin{corollary}[Products without CM tori]\label{cor:scalar-common-even}
Suppose $J$ has $r\geq2$ real-elliptic classical factors and $s=0$.
If every discrete L-cohomological datum on each $J(G_i,D)$ with $D/F$ CM quadratic admits a full-spin realization, so does every such datum on $J$.
\end{corollary}
\begin{proof}
Fix a discrete L-cohomological $\sigma$ on $J$. By \cite[Proposition~\ref{BC-prop:product-satake}]{BC}, choose discrete $\Sigma_i^{\Cnorm}$ on $G_i$ whose product contains $\sigma^{\Cnorm}$ on restriction to $J$.
As in Proposition~\ref{prop:toric-pair-reduction}, K\"unneth gives cohomological derived real components, and evaluation on the common sign and positive scalars gives~\eqref{eq:toric-pair-central-relations} with $s=0$.

For each $i$ put $\Sigma_i\coloneqq\Sigma_i^{\Cnorm}|\simil|^{a_{G_i}}$ and fix $k_{i,y}\equiv p_{i,y}\pmod2$, not all zero.
For every CM quadratic $D/F$, choose $\theta_i$ as in~\eqref{eq:cm-pair-character} and take $W_i\coloneqq W_{\Sigma_i,\theta_i}$ from Proposition~\ref{prop:cm-pair-extraction}.
As in Proposition~\ref{prop:toric-pair-reduction}, $\alpha\coloneqq\prod_i\theta_i^{-1}$ is algebraic.
Thus
\[
\rho_D\coloneqq\Bigl(\bigotimes_i W_i\otimes\alpha_\ell\Bigr)^{\ssimple}
\]
has dimension $\dim r_J$.

Let $v\notin S_\sigma$ lie above a rational prime whose fiber in $F$ is unramified in $D$.
Twist $\Sigma_i^{\Cnorm}$ and $\theta_i$ and compare by Chebotarev as in Proposition~\ref{prop:toric-pair-reduction}.
Then $\rho_D$ is unramified at every $w\mid v$ with the polynomial of $\iota r_J(c_v(\sigma))^{f(w/v)}$.
Lemma~\ref{lem:cm-quadratic-supply} and Corollary~\ref{cor:split-prime-patching} now give $R_\sigma$.
\end{proof}

\subsection{Completion of the induction}

\begin{theorem}[Linear representations for common-multiplier groups]\label{thm:canonical-common-construction}
Let $F$ be totally real of even degree and $J/F$ a quasi-split common-multiplier group of real-elliptic classical factors and CM norm tori, including individual factors and pure tori.
For every discrete L-cohomological $\sigma$ on $J$ there is a continuous semisimple representation
\[
 R_\sigma:\Gamma_{F,S_\sigma}\longrightarrow\GL_{\dim r_J}(\overline\Q_\ell)
\]
over a finite extension of $\Q_\ell$, unique up to isomorphism, satisfying~\eqref{eq:linear-induction-assertion}.
This includes residual representations at arbitrary weight.
\end{theorem}
\begin{proof}
We prove $\mathcal A(d)$ by induction on $d=\dim J_{\der}$.
For $d=0$ use Proposition~\ref{prop:toric-pair-reduction} with $r=0$, so that its hypothesis is empty.
In this case~\eqref{eq:toric-pair-galois} is the realization by class field theory of the torus parameter of \cite[Theorem~2]{LanglandsTori}.

Suppose $d>0$ and assume $\mathcal A(<d)$.
Proposition~\ref{prop:even-basic-canonical} treats individual factors and basic CM pairs with $\dim J_{\der}=d$.
For $r\geq2$ and $s=0$ each pair $J(G_i,D')$ has smaller derived dimension, so Corollary~\ref{cor:scalar-common-even} applies.
For $s\geq1$ each pair $J(G_i,D'_1)$ has derived group of dimension at most $d$ and has already been treated.
Apply Proposition~\ref{prop:toric-pair-reduction}.
Uniqueness follows by Brauer--Nesbitt and Chebotarev.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main-thm} over fields of even degree]
The low-rank cases $\GSO_2^{D/F}$, $\GSp_2$ and $\GSO_4^{D/F}$ follow from Proposition~\ref{prop:initial-cases}, even for $D$ CM.
For the remaining real-elliptic factors take $J=G$ in Theorem~\ref{thm:canonical-common-construction}.
\end{proof}

\part{The eigenvariety construction}\label{part:eigenvariety}
Let $F$ be totally real of even degree and $n\ge2$.
We prove Theorem~\ref{thm:group-valued} for cuspidal $\pi$ with Iwahori invariants above $\ell$.
Comparing the linear spin and standard representations at Frobenius gives elementwise projective conjugacy.
For small or disconnected monodromy this need not give a single conjugating element.

By \cite[Theorem~\ref{QS-thm:QS-automorphic}]{QS}, we can approximate the Hecke eigensystem of $\pi^{\Cnorm}$ on the quasi-split eigenvariety by those of regular classical points.
At each approximating point the algebraic monodromy group of the standard representation contains a copy of $\SO_{2n}$.
Proposition~\ref{prop:local-global-spin} then gives global projective conjugacy.
In \cite{KS-GSp} a Steinberg place supplied a regular unipotent element for this purpose.

The characteristic polynomials of $\spin$, $\std$ and $\cN$ determine a semisimple conjugacy class in $\GSpin_{2n+1}$ \cite[Lemma~1.1]{KS-GSp}.
That lemma uses $\stdzero=\cN\otimes\std$, an equivalent choice once $\cN$ is fixed.
We impose simultaneous congruences on the traces of powers in all three representations and use closed orbits to recover the limiting $\GSpin_{2n+1}$-representation in \S\ref{sec:construction}.

\section{Local versus global conjugacy}\label{sec:local-global}
Let $P:\GL_{2^n}\to\PGL_{2^n}$ be the quotient map.
Since $\spin$ identifies the kernel of $\operatorname{pr}$ with the scalar matrices, the square
\begin{equation}\label{eq:cartesian-spin}
\begin{CD}
 \GSpin_{2n+1} @>{\spin}>> \GL_{2^n}\\
 @V{\operatorname{pr}}VV @VV{P}V\\
 \SO_{2n+1} @>{\overline{\spin}}>> \PGL_{2^n}
 \end{CD}
\end{equation}
is Cartesian. Thus representations $\rho^{\SO}$ and $\rho^{\spin}$ lift together to $\GSpin_{2n+1}$, up to conjugacy, if
$\overline{\spin}\circ\rho^{\SO}$ and $P\circ\rho^{\spin}$ are conjugate by a single element of $\PGL_{2^n}$.
We give a criterion for this in terms of the image of $\rho^{\SO}$.

Fix $n\ge2$ and put $k\coloneqq\overline\Q_\ell$ with its $\ell$-adic topology.
Let $(V,q)\coloneqq(k^{2n+1},q_{2n+1}^{\mathrm{spt}})$.
For each non-isotropic line $U\subset V$, write $H_U$ and $N_U$ for its pointwise and setwise stabilizers in $\SO(V,q)$.
Relative to $V=U^\perp\oplus U$ we have
\[
 H_U=\{g\oplus1:g\in\SO(U^\perp)\},\qquad
 N_U=\{g\oplus\det(g)^{-1}:g\in\operatorname O(U^\perp)\}.
\]

\begin{lemma}[Line stabilizers in $\SO_{2n+1}$]\label{lem:SO-line}\leavevmode\par\nobreak
\GSpPart{i} Every closed subgroup of $\SO(V,q)$ isomorphic to $\SO_{2n}$ is of the form $H_U$. All these subgroups are conjugate under $\SO(V,q)(k)$.

\GSpPart{ii} The normalizer of $H_U$ is $N_U$, the only closed subgroup strictly between $H_U$ and $\SO(V,q)$.
\end{lemma}
\begin{proof}
\textup{(i)}\enspace The only faithful representation of $\SO_{2n}$ of dimension $2n+1$ is $\std\oplus\mathbf1$.
For $n\ge3$ this follows from the weights and dimensions in \cite[Chapter~VIII, \S13, Tables~1--2]{BourbakiLie}, since neither half-spin module descends to $\SO_{2n}$.
For $n=2$ a representation of $\Spin_4\simeq\SL_2\times\SL_2$ descending faithfully to $\SO_4$ kills $(-I,-I)$ but not $(-I,I)$.
Thus some irreducible summand has both highest weights odd.
In dimension five this leaves only the tensor product of the standard modules plus a trivial line.

For such a subgroup $H$, the line $U\coloneqq V^H$ is orthogonal to the nontrivial irreducible summand, hence non-isotropic.
The inclusion $H\subset H_U$ is an equality by dimension and connectedness.
Witt's theorem \cite[Theorem~I.5.3]{Sch85} carries any non-isotropic line to any other by an isometry.
A reflection in a non-isotropic vector perpendicular to the target line corrects the determinant if necessary.

\GSpPart{ii} Any element normalizing $H_U$ preserves its fixed line, and $N_U$ normalizes $H_U=N_U^{\circ}$.
The $H_U$-module
\[
 \Lie\SO(V,q)/\Lie H_U\simeq U^\perp
\]
is irreducible. Thus any proper closed subgroup containing $H_U$ has identity component $H_U$ and lies in $N_U$, where $[N_U:H_U]=2$.
\end{proof}

Let $U$ be the middle coordinate line and put $W\coloneqq U^\perp$.
Identify $\SO_{2n}$ and $\operatorname O_{2n}$ with $H_U$ and $N_U$.
Under $\operatorname{pr}$ the inverse image of $H_U$ is $\GSpin(W)$, since this subgroup maps onto $H_U$ and contains the scalar kernel.
Write $S=S^+\oplus S^-$ for the restriction of the spin module to $\GSpin(W)$ and put
\[
 C\coloneqq \Cent_{\PGL(S)}(\overline{\spin}(\SO_{2n})).
\]

\begin{lemma}\label{lem:projective-normalizer}
The group $C$ is the one-dimensional torus of classes $[\diag(aI_{S^+},bI_{S^-})]$.
The nonidentity component of $\operatorname O_{2n}$ acts on $C$ by inversion.
\end{lemma}
\begin{proof}
If $y\in\GL(S)$ represents an element of $C$, then
$y\spin(h)y^{-1}=\lambda(h)\spin(h)$ for a character $\lambda$ of $\Spin_{2n}$.
Since $\lambda=1$ and the half-spin modules are inequivalent, Schur's lemma gives the description of $C$.
Under $\operatorname O(W)\simeq N_U$, a reflection $s$ in $W$ acts on $V=W\perp U$ by $s\oplus(-\mathrm{id}_U)$.
It lifts to the product of the two corresponding Clifford vectors, which interchanges the half-spin spaces and hence inverts $C$.
\end{proof}

\begin{definition}\label{def:locally-conjugate}
Let $\Gamma$ be a topological group and $H$ a connected reductive group over $k$.
Continuous homomorphisms $r_1,r_2:\Gamma\to H(k)$ are \emph{locally conjugate} if
\[
 r_1(\gamma)^{\ssimple}\sim_H r_2(\gamma)^{\ssimple}
\]
for a dense set of $\gamma\in\Gamma$.
\end{definition}
The relation then holds for every $\gamma$ by continuity, since invariant regular functions separate semisimple conjugacy classes and are unchanged on taking semisimple parts \cite[Lemma~1.3, Definition~1.4]{KS-GSp}.

Let $\Gamma$ be profinite and let $r:\Gamma\to\SO_{2n+1}(k)$ and $s:\Gamma\to\PGL(S)(k)$ be continuous semisimple homomorphisms.
Put $u\coloneqq\overline{\spin}\circ r$.

\begin{proposition}\label{prop:local-global-spin}
Suppose $G_r$ contains a conjugate of $\SO_{2n}$. If $u$ and $s$ are locally conjugate, they are conjugate by a single element of $\PGL(S)(k)$.
\end{proposition}
\begin{proof}
After conjugation we may assume $\SO_{2n}\subset G_r$.
If $G_r$ is connected, so is $G_u$. The assertion then follows from \cite[Proposition~4.6, Example~4.7]{KS-GSp}, since $\PGL(S)$ is centerless and weakly acceptable \cite[Lemma~4.4(2)]{KS-GSp}.

If $G_r$ is disconnected, then $G_r=\operatorname O_{2n}$ by Lemma~\ref{lem:SO-line}\textup{(ii)}.
Put $\Delta\coloneqq r^{-1}(\SO_{2n}(k))$, an open subgroup of index two.
The restrictions to $\Delta$ remain semisimple and $r(\Delta)$ is Zariski dense in $\SO_{2n}$.
Thus the connected case allows us to conjugate $s$ so that $s|_\Delta=u|_\Delta$.

Fix $\gamma\in\Gamma\setminus\Delta$.
Since $s(\gamma)$ and $u(\gamma)$ act identically by conjugation on $u(\Delta)$, we have $c\coloneqq s(\gamma)u(\gamma)^{-1}\in C(k)$.
Choose $d\in C(k)$ with $d^2=c$.
By Lemma~\ref{lem:projective-normalizer}, $u(\gamma)$ inverts $C$. Hence
\[
 d\,u(\gamma)d^{-1}=d^2u(\gamma)=s(\gamma).
\]
As $d$ centralizes $u(\Delta)$, it conjugates $u$ to $s$ on all of $\Gamma$.
\end{proof}

\section{Automorphic and eigenvariety inputs}\label{sec:standard-galois}
Let $F$ be totally real of even degree and $n\ge2$.
Put $G\coloneqq\GSp_{2n,F}$.
Theorem~\ref{thm:main-thm}, proved over $F$ in Part~\ref{part:linear}, supplies the linear spin representation at every weight.
The standard representation below will be needed only for coefficients satisfying \textup{(reg)} of \S\ref{ss:normalization}.

\begin{theorem}[\cite{QS}]\label{thm:standard-galois}
For every cuspidal L-cohomological representation $\tau$ of $G(\A_F)$ with regular coefficient there is a continuous semisimple representation
\[
 \rho^{\std}_{\tau,\iota}:\Gamma_{F,S_\tau}\longrightarrow\GL_{2n+1}(\overline\Q_\ell),
 \qquad
 \rho^{\std}_{\tau,\iota}(\Frob_v)^{\ssimple}\sim\iota\std(c_v(\tau))\quad(v\notin S_\tau).
\]
It has determinant one and preserves a nondegenerate symmetric form, hence is conjugate into $\SO_{2n+1}(\overline\Q_\ell)$.
\end{theorem}
\begin{proof}
See \cite[Theorem~\ref{QS-thm:standard-galois}\textup{(i),(ii)} and Corollary~\ref{QS-cor:orthogonal-standard}]{QS}.
\end{proof}

In type $C_n$ regular coefficients are automatically standard-regular.
Thus \cite[Proposition~\ref{BC-prop:standard-good-places}\textup{(a)}]{BC} also applies to $\tau$.
The Frobenius polynomials agree almost everywhere, so the two semisimple representations are isomorphic by Chebotarev and Brauer--Nesbitt.
The approximation argument in \cite[Proposition~\ref{QS-prop:crystalline-data}]{QS} also needs the crystalline comparison of \cite[Theorem~\ref{QS-thm:standard-galois}\textup{(iv)}]{QS} at $v\mid\ell$ with $\tau_v$ unramified.

Let $S\supset S_\infty\cup\Sigma_\ell$ be a finite set of places of $F$.
Fix a finite extension $L_0/\Q_\ell$ in $k$ containing the images of all embeddings $F\hookrightarrow k$.
Put $\mathcal O\coloneqq\mathcal O_{L_0}$ and take the integral spherical Hecke algebra $\mathcal H^S_{\mathcal O}$ of \cite[\S\ref{QS-subsec:interior-cohomology}]{QS}, where $L_0$ is denoted by $L$.
Choose a finite extension $L/L_0$ in $k$ as in Lemma~\ref{lem:integral-spherical} for $\spin$, $\std$ and $\cN$.
We require $L$ to contain the field $L'\coloneqq L_0(\iota(q_v^{1/2}):v\notin S)$ of \cite{QS}.
Put
\[
 \mathcal H^S_{\mathcal O_L}\coloneqq\mathcal H^S_{\mathcal O}\otimes_{\mathcal O}\mathcal O_L.
\]

For $r=\spin,\std,\cN$ the scalar weights are $1,0,2$, respectively.
Thus the power operators $h_{L,v}^{r,j}$ of~\eqref{eq:hecke-normalization} belong to $\mathcal H^S_{\mathcal O_L}$ for $v\notin S$ and $j\ge1$.
Compare \cite[\eqref{QS-eq:L-hecke-functions}]{QS}.
For $\sigma^{\Cnorm}$ unramified outside $S$, write $\psi_{\sigma^{\Cnorm}}$ for its Hecke character on this algebra and $\operatorname{Tr}_r\coloneqq\Tr\circ r$.
By~\eqref{eq:normalization},
\begin{equation}\label{eq:L-Hecke-traces}
 \psi_{\sigma^{\Cnorm}}(h_{L,v}^{r,j})=\operatorname{Tr}_r\bigl((\iota c_v(\sigma))^j\bigr).
\end{equation}

Now fix a cuspidal L-cohomological representation $\pi$ of $G(\A_F)$
with nonzero Iwahori-fixed vectors at every $v\mid\ell$.
The twist in~\eqref{eq:LC} is trivial on compact subgroups at finite places,
so $\pi^{\Cnorm}$ has the same invariants.
Choose a factorizable tame level $K^\ell$ such that
\[
 (\pi_f^{\Cnorm,\ell})^{K^\ell}\ne0,\qquad
 K^\ell\prod_{v\mid\ell}G(\mathcal O_{F_v})\ \text{is neat}.
\]
From now on take $S\supset S_\pi$ containing the non-hyperspecial places of $K^\ell$, with finite part a union of rational fibers.

\begin{theorem}[\cite{QS}]\label{thm:qs-approx}
For every $m\ge1$ there is a cuspidal cohomological representation $\sigma^{\Cnorm}$ with regular coefficient, unramified outside $S$ and with $(\sigma_f^{\Cnorm,\ell})^{K^\ell}\ne0$, satisfying the following conditions.

\GSpPart{i} For every $h\in\mathcal H^S_{\mathcal O_L}$ we have
$|\psi_{\sigma^{\Cnorm}}(h)-\psi_{\pi^{\Cnorm}}(h)|_\ell\le\ell^{-m}$.
In particular this holds for every $h_{L,v}^{r,j}$ in~\eqref{eq:L-Hecke-traces}.

\GSpPart{ii} The algebraic monodromy group of $\rho^{\std}_{\sigma,\iota}$ over $k$ contains a subgroup isomorphic to $\SO_{2n}$.
\end{theorem}
\begin{proof}
Apply \cite[Theorem~\ref{QS-thm:QS-automorphic}\textup{(ii)}]{QS} directly to $\pi^{\Cnorm}$.
The theorem allows arbitrary scalar weight $W$ (denoted by $b$ in \cite{QS}), so the Hecke character
in \textup{(i)} requires no twist by $|\simil|^{W/2}$.
There $S'=S$ since the finite part of $S$ is a union of rational fibers.
The bound in~\textup{(i)} extends from $\mathcal H^S_{\mathcal O}$ by $\mathcal O_L$-linearity.
\end{proof}

\section{Closed orbits, limits, and descent}\label{sec:pseudocharacters}
For a linear algebraic group $H/k$ with reductive identity component acting on an affine variety $X$, write $\pi_H:X\to X/\!/H$ for the quotient morphism.
We use simultaneous conjugation on $H^I$ for a nonempty finite set $I$.

\begin{theorem}[Procesi, Vinberg]\label{thm:Procesi}\leavevmode\par\nobreak
\GSpPart{i} For any finite-dimensional $k$-vector space $V$, the algebra $k[\GL(V)^I]^{\GL(V)}$ is generated by the functions $g\mapsto\Tr(w(g))$, where $w$ ranges over words in the $g_i$ and $g_i^{-1}$.

\GSpPart{ii} For a reductive group $G/k$ and a closed subgroup $H\subset G$ with reductive identity component, the natural morphism $H^I/\!/H\to G^I/\!/G$ is finite.
\end{theorem}
\begin{proof}
For~\textup{(i)}, localize Procesi's theorem on $k[\operatorname{End}(V)^I]^{\GL(V)}$ \cite{Pro76} at the invariant $\prod_i\det(g_i)$.
Newton's identities express $\det(g_i)^{-1}$ in terms of $\Tr(g_i^{-j})$ for $1\le j\le\dim V$.
Part~\textup{(ii)} is \cite[Theorem~1]{VinbergMatrices}, which does not require $H$ to be connected.
\end{proof}

Each fiber of $\pi_H:H^I\to H^I/\!/H$ contains a unique closed orbit.
By Richardson's criterion \cite[Theorem~3.6]{Richardson88} (see also \cite[\S2.2, Corollary~3.7, \S\S6.2--6.3]{BMR05}), the orbit of $h\in H^I$ is closed if and only if the algebraic subgroup generated by its entries has reductive identity component.
For $H=\prod_i\GL(V_i)$ this means that $\bigoplus_i V_i$ is semisimple under that subgroup.

Let $\Gamma$ be a group and put $\mathbf P\coloneqq\prod_{i=1}^s\GL(V_i)$.
Fix a closed subgroup $H\subset \mathbf P$ with $H^\circ$ reductive and a homomorphism $R\coloneqq(R_i)_i:\Gamma\to \mathbf P(k)$ with each $R_i$ semisimple.
For finite $I\subset\Gamma$, write $R(I)$ for the tuple $(R(\gamma))_{\gamma\in I}$.
We will test whether $R$ is conjugate into $H$ by checking that
\[
 \pi_{\mathbf P}(R(I))\in\pi_{\mathbf P}(H^I(k))\qquad\text{for every nonempty finite }I\subset\Gamma.
 \tag{$*$}
\]

To prescribe a finite quotient, let $q:H\twoheadrightarrow\Delta$ be a surjection onto a finite abelian group, $\delta:\Gamma\to\Delta$ a homomorphism, and $\chi_1,\ldots,\chi_t$ generators of the character group of $\Delta$.
Set
\[
 \mathbf P'\coloneqq \mathbf P\times\G_m^t,\qquad
 H'\coloneqq\operatorname{graph}\bigl((\chi_j\circ q)_j\bigr)\subset \mathbf P',\qquad
 R'\coloneqq(R,(\chi_j\circ\delta)_j).
\]

\begin{lemma}\label{lem:closed-orbit}\leavevmode\par\nobreak
\GSpPart{i} Under \textup{($*$)} there exists $p\in \mathbf P(k)$ such that $pR(\Gamma)p^{-1}\subset H(k)$.
The resulting $H(k)$-valued representation is semisimple and is continuous if $R$ is continuous.

\GSpPart{ii} Condition \textup{($*$)} holds if there are homomorphisms $\rho_m:\Gamma\to H(k)$ such that for each $i$ the traces of their $i$th projections converge pointwise to $\Tr R_i$.

\GSpPart{iii} If \textup{($*$)} holds for $(\mathbf P',H',R')$, we may choose $p$ with $q\circ(pRp^{-1})=\delta$.
This applies in~\textup{(ii)} whenever $q\circ\rho_m=\delta$ for all $m$.
\end{lemma}
\begin{proof}
\textup{(i)}\enspace Choose a nonempty finite $I_0\subset\Gamma$ such that $R(I_0)$ is a basis of the $k$-linear span of $R(\Gamma)$ in $\prod_i\operatorname{End}(V_i)$.
For any finite $I\supseteq I_0$, the entries of $R(I)$ therefore have exactly the same invariant subspaces in $\bigoplus_i V_i$ as $R(\Gamma)$.
By semisimplicity and Richardson's criterion the orbit $\mathbf P\cdot R(I)$ is closed.

By \textup{($*$)} the fiber of $\pi_{\mathbf P}$ through $R(I)$ meets $H^I$.
Choose $h$ on a closed $H$-orbit in this intersection.
Richardson's criterion for $H$ and then $\mathbf P$ shows that $\mathbf P\cdot h$ is closed too.
Uniqueness of the closed $\mathbf P$-orbit in the fiber gives $h\in \mathbf P\cdot R(I)$.

Thus the closed sets
\[
 C_I\coloneqq\{p\in \mathbf P:pR(\gamma)p^{-1}\in H\text{ for all }\gamma\in I\}
\]
are nonempty and $C_I\cap C_{I'}=C_{I\cup I'}$.
By noetherianity a minimal $C_I$ lies in all the others. Take any $p$ in its set of $k$-points.
Semisimplicity follows from that of $\bigoplus_i V_i$ and continuity from the subspace topology.

\GSpPart{ii} A word in the entries of $\rho_m(I)$ and their inverses is the value of $\rho_m$ on an element of $\Gamma$.
By Theorem~\ref{thm:Procesi}\textup{(i)} the assumed convergence therefore gives
\[
 f(\rho_m(I))\longrightarrow f(R(I))
 \qquad\left(f\in k[\mathbf P^I]^{\mathbf P}=\bigotimes_i k[\GL(V_i)^I]^{\GL(V_i)}\right).
\]
Theorem~\ref{thm:Procesi}\textup{(ii)} makes $\pi_{\mathbf P}(H^I(k))$ Zariski closed, hence $\ell$-adically closed. This proves \textup{($*$)}.

\GSpPart{iii} Apply~\textup{(i)} and, in the last assertion,~\textup{(ii)} to $H'\simeq H$ in $\mathbf P'$.
Conjugation fixes the torus coordinates and the $\chi_j$ separate the elements of $\Delta$.
\end{proof}

For descent, let $F$ be a number field and $\mathcal H/k$ a possibly disconnected reductive group with a closed immersion $j:\mathcal H\hookrightarrow \mathbf P$ defined over a finite extension of $\Q_\ell$.
Let $\sigma:\Gamma_F\to \mathbf P(k)$ be continuous and semisimple over a finite extension of $\Q_\ell$.
Write $M/F$ for the finite Galois extension cut out by $\Gamma_F\to\pi_0(G_\sigma)$.

\begin{lemma}[Descent from a disjoint extension]\label{lem:group-closed-image-descent}
Suppose $K/F$ is finite, $K\cap M=F$, and $j\circ\rho_K\sim_{\mathbf P}\sigma|_{\Gamma_K}$ for a continuous semisimple representation $\rho_K:\Gamma_K\to\mathcal H(k)$.
Then $\sigma\sim_{\mathbf P} j\circ\rho$ for a continuous semisimple $\rho:\Gamma_F\to\mathcal H(k)$ defined over a finite extension of $\Q_\ell$.
More precisely, if $p\sigma|_{\Gamma_K}p^{-1}=j\circ\rho_K$, we may take $j\circ\rho=p\sigma p^{-1}$.
\end{lemma}
\begin{proof}
After conjugation we may assume $\sigma|_{\Gamma_K}=j\circ\rho_K$.
The subgroup $G_{\sigma|_{\Gamma_K}}$ contains $G_\sigma^\circ$ since $\Gamma_K$ has finite index, and meets every component of $G_\sigma$ since $K\cap M=F$.
Thus $G_\sigma=G_{\sigma|_{\Gamma_K}}\subset j(\mathcal H)$.
Take $\rho\coloneqq j^{-1}\circ\sigma$, adjoining the entries of the conjugating element to a field of definition of $j$ and $\sigma$.
\end{proof}

\section{The Iwahori case over fields of even degree}\label{sec:construction}
Return to $\pi$, $K^\ell$ and $S$ as in Theorem~\ref{thm:qs-approx}.
For each $m\ge1$ choose $\sigma_m^{\Cnorm}$ as in that theorem.
Set
\[
 \psi_m\coloneqq\psi_{\sigma_m^{\Cnorm}},\qquad
 \psi\coloneqq\psi_{\pi^{\Cnorm}}.
\]
For $v\notin S$, $j\ge1$ and $r\in\{\spin,\std,\cN\}$ we have
\begin{equation}\label{eq:approximation-congruence}
 \bigl|\psi_m(h^{r,j}_{L,v})-\psi(h^{r,j}_{L,v})\bigr|_\ell\le\ell^{-m}.
\end{equation}
By Theorem~\ref{thm:qs-approx}\textup{(ii)} and Lemma~\ref{lem:SO-line}\textup{(i)}, we may conjugate $\rho^{\std}_{\sigma_m,\iota}$ to a representation
\[
 r_m:\Gamma_{F,S}\to\SO_{2n+1}(k),\qquad \SO_{2n}\subset G_{r_m}.
\]
Here $S_{\sigma_m}\subseteq S$ since $S$ contains the full rational fibers of its finite places.
Put $s_{m,v}\coloneqq\iota c_v(\sigma_m)$ for $v\notin S$.

\begin{proposition}\label{prop:lift-xk}
There exists a continuous semisimple representation $\rho_m:\Gamma_{F,S}\to\GSpin_{2n+1}(k)$ such that $\rho_m(\Frob_v)^{\ssimple}\sim_{\GSpin_{2n+1}}s_{m,v}$ for all $v\notin S$.
In particular,
\begin{equation}\label{eq:three-traces-rhok}
 \operatorname{Tr}_{r}(\rho_m(\Frob_v^j))=\psi_m(h^{r,j}_{L,v})
 \qquad(v\notin S,\ j\ge1,\ r\in\{\spin,\std,\cN\}).
\end{equation}
\end{proposition}
\begin{proof}
\emph{The lift.}
Take $\rho_m^{\spin}\coloneqq r_{\sigma_m,\iota}$ from Theorem~\ref{thm:main-thm} over $F$.
That theorem and Theorem~\ref{thm:standard-galois} give
\begin{equation}\label{eq:two-frob-sides}
 r_m(\Frob_v)^{\ssimple}\sim_{\SO_{2n+1}}\operatorname{pr}(s_{m,v}),\qquad
 \rho_m^{\spin}(\Frob_v)^{\ssimple}\sim\spin(s_{m,v})\qquad(v\notin S).
\end{equation}
Indeed, the eigenvalues of a semisimple element of $\SO_{2n+1}$ determine its torus coordinates up to permutation and inversion, hence determine its $\SO_{2n+1}$-class.

For the quotient $P:\GL_{2^n}\to\PGL_{2^n}$, square~\eqref{eq:cartesian-spin} and Chebotarev show that $P\circ\rho_m^{\spin}$ and $\overline{\spin}\circ r_m$ are locally conjugate.
As $\SO_{2n}\subset G_{r_m}$, Proposition~\ref{prop:local-global-spin} allows us to conjugate $\rho_m^{\spin}$ so that
\begin{equation}\label{eq:projective-equality}
 P\circ\rho_m^{\spin}=\overline{\spin}\circ r_m.
\end{equation}
By~\eqref{eq:projective-equality} the Cartesian square~\eqref{eq:cartesian-spin} gives a unique continuous homomorphism $\rho_m$ with
$\spin\circ\rho_m=\rho_m^{\spin}$ and $\operatorname{pr}\circ\rho_m=r_m$.
It is semisimple since $\spin$ is faithful.

\emph{The Clifford norm.}
Let $W_m$ be the scalar weight of the coefficient of $\sigma_m$.
By~\eqref{eq:central-avatar},
\[
 \omega_{\sigma_m,\ell}
 =\chi_{\sigma_m,\ell}\varepsilon_\ell^{\,2a_G-W_m},
 \qquad
 \omega_{\sigma_m,\ell}(\Frob_v)=\cN(s_{m,v})\quad(v\notin S).
\]
We show that $\eta_m\coloneqq\omega_{\sigma_m,\ell}(\cN\circ\rho_m)^{-1}$
is trivial.

Choose $i\in k$ with $i^2=-1$.
Use the cocharacters of the dual torus corresponding to $e_0,\ldots,e_n$ in \S\ref{ss:global-gsp} to write $t=(t_0;t_1,\ldots,t_n)$.
The scalar cocharacter of $G$ gives $\cN(t)=t_0^2\prod_j t_j$.
The spin weights $t_0\prod_{j\in I}t_j$ for $I\subseteq\{1,\ldots,n\}$ give
\[
 \Tr(\spin(t)^2)
 =t_0^2\prod_{j=1}^n(1+t_j^2)
 =\cN(t)\prod_{j=1}^n(t_j+t_j^{-1}).
\]
The standard weights $1,t_1^{\pm1},\ldots,t_n^{\pm1}$ give
$\det(1+i\,\std(t))=(1+i)i^n\prod_j(t_j+t_j^{-1})$.
By density of the semisimple elements,
\[
 (1+i)i^n\Tr(\spin(g)^2)=\cN(g)\det(1+i\,\std(g))\qquad(g\in\GSpin_{2n+1}(k)).
\]
Apply this identity to $\rho_m(\Frob_v)$ and $s_{m,v}$.
The spin and standard characteristic polynomials agree by~\eqref{eq:two-frob-sides}, so
\[
 (\eta_m(\Frob_v)-1)\det(1+i\,r_m(\Frob_v))=0 \qquad(v\notin S).
\]

By Chebotarev and continuity, $(c-1)\det(1+i b)$ vanishes on the Zariski closure
$H\coloneqq G_{(r_m,\eta_m)}\subset\SO_{2n+1}\times\G_m$, with coordinates $(b,c)$.
The surjection $H\to G_{r_m}$ maps $H^\circ$ onto $G_{r_m}^\circ$ by finite index, hence each component onto a component.
By Lemma~\ref{lem:SO-line}\textup{(ii)},
\[
 G_{r_m}\in\{\SO_{2n},\operatorname O_{2n},\SO_{2n+1}\}.
\]
The function $\det(1+i b)$ does not vanish at the identity or at $u\oplus(-1)$ for a reflection $u\in\operatorname O_{2n}$.
It is therefore nonzero somewhere on each component of $H$. Since these components are irreducible, $c=1$ throughout $H$. Thus
\begin{equation}\label{eq:norm-rhok}
 \cN\circ\rho_m=\omega_{\sigma_m,\ell}.
\end{equation}

The Frobenius conjugacy assertion follows from~\eqref{eq:two-frob-sides}, \eqref{eq:norm-rhok} and \cite[Lemma~1.1]{KS-GSp}.
Now~\eqref{eq:L-Hecke-traces} gives~\eqref{eq:three-traces-rhok}.
\end{proof}

By \cite[Theorem~\ref{QS-thm:QS-automorphic}\textup{(i)}]{QS}, $\psi$ takes $\mathcal H^S_{\mathcal O}$ into the residue field $k(x)\subset k$ of the point $x$ attached to $\pi^{\Cnorm}$.
Since $k(x)$ is finite over $L_0$, the compositum $\kappa\coloneqq L\,k(x)\subset k$ is finite over $L$ and contains $\psi(\mathcal H^S_{\mathcal O_L})$.

\begin{lemma}\label{lem:limit-pseudocharacters}
As $m\to\infty$, the three functions $\operatorname{Tr}_r\circ\rho_m$ converge uniformly on $\Gamma_{F,S}$ to continuous $\kappa$-valued pseudocharacters $T^r$ of dimensions $2^n,2n+1,1$ for $r=\spin,\std,\cN$, respectively.
We have $T^{\cN}=\omega_{\pi,\ell}$ and, for all three representations,
\[
 T^r(\Frob_v^j)=\psi(h^{r,j}_{L,v}) \qquad(v\notin S,\ j\ge1).
\]
\end{lemma}
\begin{proof}
For $m'\ge m$, Proposition~\ref{prop:lift-xk} and~\eqref{eq:approximation-congruence} give
\[
 \bigl|\operatorname{Tr}_r(\rho_m(\gamma))-
 \operatorname{Tr}_r(\rho_{m'}(\gamma))\bigr|_\ell\le\ell^{-m}
\]
on Frobenius classes, hence on $\Gamma_{F,S}$ by Chebotarev and continuity.
The uniform limits in $\C_\ell$ are continuous and satisfy the same pseudocharacter identities.
Taking limits in~\eqref{eq:three-traces-rhok} gives the stated Frobenius values.
Since $\kappa$ is closed in $\C_\ell$, density gives $T^r(\Gamma_{F,S})\subset\kappa$.
For $r=\cN$, \eqref{eq:L-Hecke-traces} and~\eqref{eq:central-avatar} give
$T^{\cN}(\Frob_v)=\omega_{\pi,\ell}(\Frob_v)$ for $v\notin S$.
Thus $T^{\cN}=\omega_{\pi,\ell}$ by continuity and Chebotarev.
\end{proof}

\begin{proposition}\label{prop:one-run-output}
For the chosen $K^\ell$ and $S$ there exists a continuous semisimple representation
\[
 \rho_{\pi,K^\ell,S}:\Gamma_{F,S}\longrightarrow\GSpin_{2n+1}(k)
\]
over a finite extension of $\Q_\ell$ satisfying $\rho_{\pi,K^\ell,S}(\Frob_v)^{\ssimple}\sim\iota c_v(\pi)$ for every $v\notin S$.
\end{proposition}
\begin{proof}
By Lemma~\ref{lem:continuous-reconstruction}, each $T^r$ of Lemma~\ref{lem:limit-pseudocharacters} is the trace of a continuous semisimple representation $R^r$ over a finite extension of $\kappa$.
The map $j\coloneqq(\spin,\std,\cN)$ is a closed immersion since $\spin$ is faithful.
Applying Lemma~\ref{lem:closed-orbit}\textup{(ii),(i)} to $j\rho_m$ conjugates $(R^r)_r$ into the image of $j$.
Composing with $j^{-1}$ gives $\rho_{\pi,K^\ell,S}$ over a finite extension of $\kappa$, after adjoining the entries of the conjugator.
By~\eqref{eq:L-Hecke-traces} the traces of all positive powers agree with the prescribed ones. Newton's identities and \cite[Lemma~1.1]{KS-GSp} thus give the desired classes.
\end{proof}

\begin{theorem}[The Iwahori case]\label{thm:group-valued}
Let $F$ be totally real of even degree and $n\ge2$.
Let $\pi$ be a cuspidal L-cohomological representation of $\GSp_{2n}(\A_F)$ with nonzero Iwahori-fixed vectors at every $v\mid\ell$.
Then Theorem~\ref{thm:group-valued-final} holds for $\pi$.
\end{theorem}
\begin{proof}
Start with a factorizable tame level fixing a nonzero vector of $\pi_f^{\Cnorm,\ell}$ and hyperspecial outside $S_\pi$.
Choose distinct rational primes $q_1,q_2\ne\ell$ outside $\Sigma_{\mathrm{bad},\Q}(\pi)$.
For $i=1,2$, shrink the level only at $q_i$ to obtain $K_i^\ell$ satisfying the neatness condition of Theorem~\ref{thm:qs-approx}.
Set
\[
 S_i\coloneqq S_\pi\cup\{v:v\mid q_i\},\qquad
 \rho_i\coloneqq\rho_{\pi,K_i^\ell,S_i}
\]
as in Proposition~\ref{prop:one-run-output}.

For each $r\in\{\spin,\std,\cN\}$, the representations $r\circ\rho_i$ of $\Gamma_F$ agree up to isomorphism by Brauer--Nesbitt and Chebotarev applied outside $S_1\cup S_2$.
Thus both are unramified with the prescribed characteristic polynomials outside $S_1\cap S_2=S_\pi$.
Since $\spin$ is faithful, $\rho_{\pi,\iota}\coloneqq\rho_1$ is unramified outside $S_\pi$.
The Frobenius classes there follow from \cite[Lemma~1.1]{KS-GSp}.

Uniqueness in Theorem~\ref{thm:main-thm} gives $\spin\circ\rho_{\pi,\iota}\simeq r_{\pi,\iota}$.
\end{proof}

Keep $F$ totally real of even degree and $n\ge2$.
Let $\pi$ be cuspidal and L-cohomological on $\GSp_{2n}(\A_F)$.

\begin{corollary}\label{cor:strong-group-valued}
Theorem~\ref{thm:group-valued-final} holds for $\pi$ under either of the following hypotheses.

\GSpPart{i} For every $v\mid\ell$, $\pi_v$ has nonzero Iwahori-fixed vectors.

\GSpPart{ii} A constituent of $\pi^{\Cnorm}|_{\Sp_{2n}(\A_F)}$ has generic Arthur parameter $\phi$ \textup{(}trivial Arthur $\SL_2$\textup{)} with $\mathcal S_{\widetilde\phi}=1$ in the notation of \cite[Lemma~\ref{BC-lem:stable-generic-component}\textup{(a)}]{BC}.
\end{corollary}
\begin{proof}
Part~\textup{(i)} is Theorem~\ref{thm:group-valued}.
Assume~\textup{(ii)}. For $\phi=\boxplus_i\Pi_i$ put
$R_\phi\coloneqq\bigoplus_i R_i$ with $R_i$ as in
\cite[Lemma~\ref{BC-lem:generic-standard-galois}]{BC}. Set
\[
 R\coloneqq(r_{\pi,\iota},R_\phi,\omega_{\pi,\ell}).
\]
By that lemma, Theorem~\ref{thm:main-thm} and~\eqref{eq:central-avatar},
$R$ is continuous and semisimple over a finite extension of $\Q_\ell$,
with the prescribed $(\spin,\std,\cN)$-classes outside $S_\pi$.
Let $M/F$ be the extension cut out by $\pi_0(G_R)$.

By \cite[Proposition~\ref{BC-prop:stable-generic-solvable-refinement}]{BC}, choose a totally real solvable extension $K/F$ disjoint from $M$ and a cuspidal L-cohomological weak base change $\tau$ of $\pi$ to $K$.
The same proposition gives a quadratic Hecke character $\gamma$ of $K$, trivial at infinity, such that
\[
 \tau'\coloneqq\tau\otimes(\gamma\circ\simil)
\]
is Iwahori-spherical above $\ell$.
The twist preserves cuspidality and the archimedean coefficient.
Since $[K:\Q]$ is even, \textup{(i)} applies to $\tau'$.

Undo the twist by putting
$\rho_K\coloneqq(\simil^\vee\circ\gamma_\ell)^{-1}\rho_{\tau',\iota}$.
At almost every finite place $w$ of $K$, with $v$ below $w$, we have
\[
 \rho_K(\Frob_w)^{\ssimple}\sim\iota c_w(\tau)
 \sim(\iota c_v(\pi))^{f(w/v)}.
\]
The first comparison cancels the quadratic twist at places where
$\gamma$ is unramified. The second is weak base change.
Thus $(\spin,\std,\cN)\circ\rho_K$ is conjugate to $R|_{\Gamma_K}$
by Brauer--Nesbitt and Chebotarev.
Lemma~\ref{lem:group-closed-image-descent} gives $\rho_{\pi,\iota}$ over $F$ with $(\spin,\std,\cN)\circ\rho_{\pi,\iota}$ conjugate to $R$.
Faithfulness of $\spin$ and \cite[Lemma~1.1]{KS-GSp} give the conclusion at every $v\notin S_\pi$.
\end{proof}

\part{Induction for the group-valued representation}\label{part:induction}
We now prove Theorem~\ref{thm:group-valued-final} and complete Theorem~\ref{thm:main-thm} over fields of odd degree.
For this we establish the assertion $\mathscr R(J)$ defined in \S\ref{ss:source-group-assertion} over all totally real fields and at all coefficient weights.
We induct lexicographically on $(n,0)$ for even orthogonal groups and $(n,1)$ for symplectic groups of rank $n$.

Section~\ref{s:group-valued-induction} introduces the models $\mathcal H_J$ and proves the interpolation and quadratic patching results.
Section~\ref{s:auxiliary-symplectic} embeds stable regular sources of rank $n$ over even-degree fields into auxiliary packets on $\GSp_{2n+2}$ and constructs the representations for products with a common multiplier from basic CM pairs.
Here Proposition~\ref{prop:group-stable-source} uses Theorem~\ref{thm:group-valued}, already proved in every rank $\geq2$ over fields of even degree.
Section~\ref{s:cyclic-rank-induction} treats restricted cyclic sources and completes the induction.

\section{Models of the \texorpdfstring{$L$}{L}-groups, interpolation and patching}\label{s:group-valued-induction}

\subsection{The source groups and their representations}\label{ss:source-group-assertion}
Put $k\coloneqq\overline\Q_\ell$ and identify $\{\pm1\}$ with $\Z/2\Z$.
Let $J$ be a quasi-split group with common multiplier over $F$, with classical factors $G_i$ and CM norm tori $\Res_{D'_j/F}\G_m$.
We allow a single factor or a product of tori, counting each rank-one orthogonal factor as a norm torus.
Write $\delta_{G_i}$ for the discriminant character of each even orthogonal factor and $\delta_{D'_j}\coloneqq\delta_{D'_j/F}$ for that of each torus.

\begin{definition}\label{def:finite-source-model}
We use the model
\[
 \Delta_J\coloneqq\prod_{i\text{ even orthogonal}}\Z/2\Z\times\prod_{j\text{ toric}}\Z/2\Z,\qquad
 \mathcal H_J\coloneqq\widehat J_k\rtimes\Delta_J.
\]
Each orthogonal coordinate acts by the pinned diagram involution and each toric coordinate interchanges the two factors of the dual torus.
These actions preserve the scalar relations of \cite[Lemma~\ref{BC-lem:dual-common}]{BC}.

Write $q_J:\mathcal H_J\to\Delta_J$ for the projection and put
\[
 \delta_J:\Gamma_F\longrightarrow\Delta_J,\qquad
 \gamma\longmapsto ((\delta_{G_i}(\gamma))_i,(\delta_{D'_j}(\gamma))_j).
\]
For a finite $S\supset S_\infty$ outside which $\delta_J$ is unramified, a representation in this model is a continuous homomorphism $\rho:\Gamma_{F,S}\to\mathcal H_J(L)$ with $[L:\Q_\ell]<\infty$ and $q_J\rho=\delta_J$.
We use split models over a sufficiently large such $L$.
We call $\rho$ \emph{semisimple} if $G_\rho^\circ$ is reductive.
\end{definition}

Via $\iota$, the map $(g,w)\mapsto(g,\delta_J(w))$ from ${}^LJ$ has image $\widehat J(k)\rtimes\operatorname{im}(\delta_J)$.
This can be a proper subgroup of $\mathcal H_J(k)$, for instance if two discriminants coincide.
The Satake class $\iota c_v(\sigma)$ is a $\widehat J(k)$-class in the component $\delta_J(\Frob_v)$.

Suppose the classical factors are real elliptic.
Let $\sigma$ be a discrete L-cohomological representation of $J(\A_F)$.
Write $\mathscr R(J,\sigma)$ for the existence of a continuous semisimple representation
\begin{equation}\label{eq:source-group-realization}
 \rho_\sigma:\Gamma_{F,S_\sigma}\longrightarrow\mathcal H_J(L),\qquad q_J\rho_\sigma=\delta_J,\qquad [L:\Q_\ell]<\infty,
\end{equation}
such that
\begin{equation}\label{eq:source-group-classes}
 \rho_\sigma(\Frob_v)^{\ssimple}\sim_{\mathcal H_J(k)}\iota c_v(\sigma)
 \qquad(v\notin S_\sigma).
\end{equation}
Write $\mathscr R(J)$ if this holds for every discrete L-cohomological datum on $J$.

We will test~\eqref{eq:source-group-classes} by the identities
\begin{equation}\label{eq:source-group-polynomials}
 \det(1-Xr(\rho_\sigma(\Frob_v)))=\det(1-Xr(\iota c_v(\sigma)))
 \qquad(r\in\mathcal V_J).
\end{equation}
Here $\mathcal V_J$ is a finite family of algebraic representations whose characters separate semisimple classes.
Such a family exists since $k[\mathcal H_J]^{\mathcal H_J}$ is a finitely generated algebra spanned by characters, by the algebraic Peter--Weyl theorem.
We include a faithful representation to detect inertia and each coordinate character of $\Delta_J$ composed with $q_J$ to determine the component.
All these representations are defined over a common finite extension of $\Q_\ell$.

Let $V_i/k$ denote the dual quadratic spaces of the factors of $J$, of dimension $2n_i+1$, $2n_i$ or $2$ in the symplectic, orthogonal or toric case.
Write $S(V)$ for the spin module and put
\[
 \mathcal C(V)\coloneqq
 \begin{cases}
 \GPin(V)&\dim V\text{ even},\\
 \GSpin(V)&\dim V\text{ odd}.
 \end{cases}
\]
Let $H$ be a block group as in \cite[Propositions~\ref{BC-prop:ordinary-clifford-inventory} and~\ref{BC-prop:cyclic-clifford-extension}, Corollary~\ref{BC-cor:auxiliary-source-inventory}]{BC}.
Write the orthogonal sum $V_i=\bigoplus_jV_{ij}$, with at most one odd block per $i$ and the original toric factors unchanged.
Only blocks of dimension at least two index factors of $H$.

Let $C_J,C_H$ be the scalar tuples of product one in the respective products below.
Let $\varphi:\Delta_H\to\Delta_J$ sum the coordinates of the even blocks in each even $V_i$.
Use the canonical $\eta_0:{}^LH\to{}^LJ$ of \cite[Proposition~\ref{BC-prop:clifford-central-comparison}]{BC} with the same choices of pinned involutions as in \S\ref{ss:global-gsp}.

\begin{lemma}[Clifford embeddings]\label{lem:group-source-composition}\leavevmode\par\nobreak
\GSpPart{i} There are identifications
\[
 \mathcal H_J\simeq\Bigl(\prod_i\mathcal C(V_i)\Bigr)/C_J,\qquad
 \mathcal H_H\simeq\Bigl(\prod_{i,j}\mathcal C(V_{ij})\Bigr)/C_H.
\]
The maps $q_J,q_H$ record Clifford degrees on the even spaces.
The tensors $r_J=\bigotimes_i\spin_{V_i}$ and $r_H=\bigotimes_{i,j}\spin_{V_{ij}}$ are faithful.

\GSpPart{ii} With the identifications $S(V_i)\simeq\bigotimes_jS(V_{ij})$ in the proof, there is a unique closed immersion $\xi_0:\mathcal H_H\hookrightarrow\mathcal H_J$ satisfying $r_J\xi_0=r_H$.
On $\widehat H$ it is the embedding of \cite[Lemma~\ref{BC-lem:spin-tensor}]{BC}, and
\[
 q_J\xi_0=\varphi q_H,\qquad \varphi\delta_H=\delta_J.
\]

\GSpPart{iii} The maps from ${}^LH$ and ${}^LJ$ to the two models intertwine $\eta_0$ and $\xi_0$.

\GSpPart{iv} If $\rho$ realizes $\mathscr R(H,\sigma)$, then $\xi_0\rho$ is continuous semisimple with component $\delta_J$ and
\[
 (\xi_0\rho)(\Frob_v)^{\ssimple}\sim_{\mathcal H_J(k)}
 \iota\,\eta_0(c_v(\sigma))\qquad(v\notin S_\sigma).
\]
If $\eta=\eta_0t_z$ and $\sigma=\tau\otimes\Omega_z$, the right side also represents the class of $\iota\,\eta(c_v(\tau))$ wherever $H,\tau,z$ are unramified.
\end{lemma}
\begin{proof}
\textup{(i)} For even $\dim V$, use the unit vector $\varepsilon_V$ of \S\ref{ss:global-gsp}.
Then $(g,d)\mapsto g\varepsilon_V^d$ identifies $\GSpin(V)\rtimes\Z/2\Z$ with $\GPin(V)$, with $\operatorname{pr}(\varepsilon_V)$ a reflection and $\cN(\varepsilon_V)=1$.
Apply \cite[Lemma~\ref{BC-lem:dual-common}]{BC} to obtain the two quotients.
Each $\spin_V$ is faithful since $C(V)$ in even dimension and $C^0(V)$ in odd dimension act as $\End(S(V))$.
The kernel of each tensor product therefore consists precisely of the indicated scalar tuples.

\GSpPart{ii} Treat one sum $V=V_1\perp\cdots\perp V_r$, placing the odd block last if there is one.
For a space $U$ of dimension $m$ with orthonormal basis $f_1,\ldots,f_m$ put
\[
 \omega_U\coloneqq\pm i^{\lfloor m/2\rfloor} f_1\cdots f_m,\qquad
 \omega_U^2=1,\qquad \cN(\omega_U)=(-1)^{\lfloor m/2\rfloor},\qquad i^2=-1.
\]
For $j<r$ write $\omega_j\coloneqq\omega_{V_j}$ and let $P_j$ denote its action on $S(V_j)$.
On $\bigotimes_j S(V_j)$ let $v\in V_j$ act by
\[
 P_1\otimes\cdots\otimes P_{j-1}\otimes v\otimes 1\otimes\cdots\otimes1.
\]
The actions on different blocks anticommute.
The dimension $2^{\lfloor\dim V/2\rfloor}$ identifies this module with a choice of $S(V)$.

Even elements of $C(V_j)$ act on their own factor alone.
For odd $x\in\GPin(V_j)$ in an even block the element
$y\coloneqq\omega_1\cdots\omega_{j-1}x$ acts by $x$ on that factor alone.
If $V$ is odd-dimensional, replace $y$ by $\omega_Vy\in\GSpin(V)$, where the central volume $\omega_V$ acts by $1$ on $S(V)$.
Thus the tensor product takes values in the closed subgroup $\spin_V(\mathcal C(V))$.
Composing with $\spin_V^{-1}$ and taking products over $i$ gives $\xi_0$ by~\textup{(i)}.
A one-dimensional block may be omitted since it contributes only scalars.

The even volumes do not change the Clifford degrees, giving $q_J\xi_0=\varphi q_H$.
For each even $V_i$ the product of the block determinants is the determinant on $V_i$, so $\varphi\delta_H=\delta_J$.

\GSpPart{iii} With these pinned operators the construction in \cite[Proposition~\ref{BC-prop:clifford-central-comparison}]{BC} gives
\[
 r_J(\eta_0(h,w))=r_H(h,\delta_H(w))=r_J(\xi_0(h,\delta_H(w))).
\]
Use faithfulness in~\textup{(i)}.

\GSpPart{iv} A closed immersion preserves semisimplicity.
Apply~\textup{(ii)}--\textup{(iii)} to~\eqref{eq:source-group-classes} and use \cite[Lemma~\ref{BC-lem:dual-central-character}]{BC} for the twist.
\end{proof}

Give a rank-$n$ orthogonal factor stage $(n,0)$ and a rank-$n$ symplectic factor stage $(n,1)$, ordered lexicographically.
Tori come first and $J(G,D)$ has the stage of $G$.

\begin{lemma}[The rank order]\label{lem:group-rank-order}
For an individual factor or a basic CM pair, every nontoric factor of a proper ordinary or descended cyclic source belongs to an earlier stage.
\end{lemma}
\begin{proof}
By \cite[Propositions~\ref{BC-prop:ordinary-clifford-inventory} and~\ref{BC-prop:cyclic-clifford-extension}, Corollary~\ref{BC-cor:auxiliary-source-inventory}]{BC}, it suffices to consider proper orthogonal block decompositions.
In dimension $2n$ all blocks have rank $<n$.
In dimension $2n+1$ the odd block has rank $<n$, and an even block has stage at most $(n,0)$.
\end{proof}

\subsection{Interpolation and quadratic patching}
Let $\mathcal H/k$ be a possibly disconnected reductive group and let a finite nonempty family of representations give a closed immersion
\begin{equation}\label{eq:group-faithful-family}
j\coloneqq\prod_i r_i:\mathcal H\hookrightarrow \mathbf P\coloneqq\prod_i\GL(V_i)
\end{equation}
defined over a finite extension $L/\Q_\ell$ with ring of integers $\mathcal O\coloneqq \mathcal O_L$.

If we wish to prescribe the projection to a finite abelian quotient $q:\mathcal H\to\Delta$, choose $L$ so that $q$ and the characters of $\Delta$ are defined over $L$.
Fix a finite set $S\supset S_\infty$ and polynomials $P_{v,i}\in\mathcal O[X]$ for $v\notin S$.

\begin{proposition}[Integral group-valued interpolation]\label{prop:group-integral-interpolation}
Assume that for every $m\geq1$ the following data exist.

\GSpPart{i} A finite reduced torsion-free $\mathcal O$-algebra $B_m$ with an $\mathcal O$-algebra homomorphism $\beta_m:B_m\to\mathcal O/\ell^m$.

\GSpPart{ii} Polynomials $P_{m,v,i}\in B_m[X]$ with $\beta_m(P_{m,v,i})\equiv P_{v,i}\pmod{\ell^m}$.

\GSpPart{iii} For each field factor $a$ of $B_m[1/\ell]$, a continuous semisimple $\rho_{m,a}:\Gamma_{F,S}\to\mathcal H(k)$ realizing all the specialized polynomials under the $r_i$.

\noindent Then there is a continuous semisimple $\rho:\Gamma_{F,S}\to\mathcal H(k)$ over a finite extension of $\Q_\ell$ with $r_i$-polynomials $P_{v,i}$ outside $S$.
For $q$ as above, suppose $q\rho_{m,a}=\delta$ for a fixed continuous homomorphism $\delta:\Gamma_{F,S}\to\Delta$ and all $m,a$.
Then we may require $q\rho=\delta$.
\end{proposition}
\begin{proof}
To prescribe $\delta$, adjoin generators of the character group of $\Delta$ composed with $q$ as in Lemma~\ref{lem:closed-orbit}\textup{(iii)}.
For each such character $\chi$, use the same polynomial $1-\chi(\delta(\Frob_v))X\in\mathcal O[X]$ for all $m$.

Apply Proposition~\ref{prop:integral-interpolation} with $K=F$ to each $i$.
We obtain $B_m$-valued pseudocharacters $T_{m,i}$, limits $T_i\equiv\beta_m T_{m,i}\pmod{\ell^m}$ and a semisimple tuple $\sigma=(\sigma_i)_i:\Gamma_{F,S}\to\mathbf P(k)$ over a finite extension of $L$ with traces $T_i$ and polynomials $P_{v,i}$.

For a finite nonempty $I\subset\Gamma_{F,S}$ the image $Z\coloneqq\pi_{\mathbf P}(j(\mathcal H)^I)$ in $\mathbf P^I/\!/\mathbf P$ is closed by Theorem~\ref{thm:Procesi}\textup{(ii)}.
Its ideal is defined over $L$, since invariants and the kernel of the pullback on coordinate rings commute with scalar extension.
By Theorem~\ref{thm:Procesi}\textup{(i)} the traces of words, defined over $L$, generate the invariant ring already over $L$ by faithful flatness.
Thus after clearing denominators each defining equation is a polynomial over $\mathcal O$ in these traces.
Evaluated on the $T_{m,i}$ it vanishes in every field factor of $B_m[1/\ell]$, hence in $B_m$.
Applying $\beta_m$ for all $m$ gives $\pi_{\mathbf P}(\sigma(I))\in Z(k)$.

Lemma~\ref{lem:closed-orbit}\textup{(i)} now conjugates $\sigma$ into $j(\mathcal H)(k)$.
Composing with $j^{-1}$ gives $\rho$ over a finite extension of $L$, with the prescribed characters unchanged.
\end{proof}

\begin{remark}\label{rem:group-whole-algebra}
In the applications to $\mathcal H_J$, take $S\supset S_\infty\cup\Sigma_\ell$ containing the ramification of $J$ and $\delta_J$.
The scalar cocharacter is fixed by the diagram actions, so decompose $\bigwedge^j r_i$ into its scalar-weight spaces.
For each weight $b$ use the trace operator on that space with factor $(-1)^j\iota(q_v^{-ba_J})$ as in~\eqref{eq:hecke-normalization}.
Their sum gives the coefficient of $X^j$ in the L-normalized polynomial on the C-normalized representation.
Lemma~\ref{lem:integral-spherical} gives $\mathcal O$-valued operators for all $i,j$ after a single finite extension $L/\Q_\ell$.
We use the algebra generated by all these coefficients in the congruences.
\end{remark}

Keep~\eqref{eq:group-faithful-family}.
Let $\mathscr E$ be a family of quadratic extensions of $F$ satisfying the splitting and disjointness condition preceding Corollary~\ref{cor:split-prime-patching}.
Fix $S\supset S_\infty\cup\Sigma_\ell$ and polynomials $P_{v,i}\in k[X]$ for $v\notin S$.

\begin{proposition}[Group-valued quadratic patching]\label{prop:group-quadratic-patching}
Suppose the following hold for each $E\in\mathscr E$.

\GSpPart{i} There are continuous finitely ramified semisimple representations $R_{E,i}$ of $\Gamma_E$ over a finite extension of $\Q_\ell$.
If $v\notin S$ splits in $E$ and its entire rational fiber is unramified in $E$, then $R_{E,i}$ is unramified with polynomial $P_{v,i}$ at every $w\mid v$.

\GSpPart{ii} There is a finite extension $E'/E$, possibly trivial, such that every intermediate field $F\subsetneq K\subseteq E'$ contains $E$.
There is a continuous semisimple $\rho_{E'}:\Gamma_{E'}\to\mathcal H(k)$ with $r_i\rho_{E'}\simeq R_{E,i}|_{\Gamma_{E'}}$ for all $i$.

\noindent Then there is a continuous semisimple $\rho:\Gamma_{F,S}\to\mathcal H(k)$ over a finite extension of $\Q_\ell$ with $r_i$-polynomials $P_{v,i}$.
Let $q:\mathcal H\to\Delta$ be a finite abelian quotient and $\delta:\Gamma_{F,S}\to\Delta$ a continuous homomorphism.
If the $r_i$ include generators of the character group of $\Delta$ composed with $q$, with prescribed polynomials $1-X\chi(\delta(\Frob_v))$ for these characters $\chi$, then $q\rho=\delta$.
\end{proposition}
\begin{proof}
Corollary~\ref{cor:split-prime-patching} gives $\sigma_i:\Gamma_{F,S}\to\GL(V_i)(k)$ with $\sigma_i|_{\Gamma_E}\simeq R_{E,i}$ for every $E$.
Take $E$ disjoint from the component field $M$ of $\sigma\coloneqq(\sigma_i)_i$.
Then $E'\cap M=F$ by~\textup{(ii)}.

The representations $\sigma|_{\Gamma_{E'}}$ and $j\rho_{E'}$ are conjugate in $\mathbf P$.
Lemma~\ref{lem:group-closed-image-descent} gives $\rho$ with $j\rho$ conjugate to $\sigma$.
On each one-dimensional factor $\chi\circ q$, Chebotarev gives $\chi q\rho=\chi\delta$.
The characters separate the elements of $\Delta$.
\end{proof}

\subsection{Even Clifford groups}
Let $\dim W=2n$ with $n\geq2$, $V\coloneqq W\perp ke_0$ with $q(e_0)=1$, and $i^2=-1$.
The map $x\mapsto ixe_0$ on $W$ extends to an isomorphism $C(W)\simeq C^0(V)$, since $(ixe_0)^2=q(x)$ and these elements generate $C^0(V)$.
Write $\jmath$ for its restriction to $\GPin(W)$.

\begin{lemma}[Semisimple classes in even Clifford groups]\label{lem:even-clifford-classes}
The map $\jmath$ identifies $\GPin(W)$ with the inverse image in $\GSpin(V)$ of the stabilizer of the line $ke_0$ in $\SO(V)$.
It identifies full even spin with odd spin and satisfies
\begin{equation}\label{eq:even-odd-clifford-norm}
\std_{2n+1}\circ\jmath=\std_{2n}\oplus\det(\std_{2n}),\qquad \cN_{2n+1}\circ\jmath=\det(\std_{2n})\,\cN_{2n}.
\end{equation}
Two semisimple elements of $\GPin_{2n}(k)$ are conjugate if they have the same full-spin polynomial, standard polynomial, and Clifford norm.
\end{lemma}
\begin{proof}
For $q(x)\ne0$ the image of $ixe_0$ in $\SO(V)$ is the reflection in $x$ on $W$ and $-1$ on $ke_0$.
Its norm is $-q(x)$.
These elements and the scalars prove~\eqref{eq:even-odd-clifford-norm} and generate the indicated inverse image.
The spin assertion follows from the Clifford algebra isomorphism.

For the last assertion compare \cite[Lemma~5.7]{KS-GSO} for the even subgroup.
Equal standard polynomials give conjugate semisimple images in $\OO(W)$ by pairing reciprocal eigenspaces.
Lift a conjugator to $\GPin(W)$.
The two elements now differ by a scalar of norm one, so it suffices to compare $g$ with $-g$.

If $g$ is odd, $\std(g)$ has determinant $-1$ in even dimension, hence has eigenvalue $1$.
Any non-isotropic vector in this eigenspace anticommutes with $g$.
If $g$ is even, equality of the spin traces of $g$ and $-g$ implies $\Tr\spin(g)=0$.
Conjugation on $C(W)\simeq\End(S(W))$ has the same trace as the action on $\bigwedge^\bullet W$, so
\[
 \det(1+\std(g))=\Tr\spin(g)\,\Tr\spin(g^{-1})=0.
\]
Now a non-isotropic vector in the $(-1)$-eigenspace anticommutes with $g$.
In both cases this vector conjugates $g$ to $-g$.
\end{proof}

\section{Auxiliary symplectic packets and products with common multiplier}\label{s:auxiliary-symplectic}

\subsection{Stable sources and an auxiliary symplectic group}
Let $G$ be a real-elliptic classical similitude group of rank $n$ with $G_{\der}\ne1$, and let $D/F$ be CM quadratic.
Put $J\coloneqq J(G,D)$ and $M\coloneqq\GSp_{2n+2}$.
Write $W_1,W_2$ for the dual quadratic spaces of $G$ and the norm torus.
Thus $\dim W_2=2$.
Write $s_D$ for its standard representation, $\delta_D$ for its determinant, and $\delta_G$ for the determinant on $W_1$ in the orthogonal case.
We use the same letters for the corresponding Galois characters.
In the toric coordinates of \S\ref{ss:endo-hyper-endo-data}, $s_D(a,b)=\diag(a/b,b/a)$ in a suitable basis of $W_2$, and the toric involution interchanges its two basis vectors.
Let $\cN_J$ be the product of the two Clifford norms, extended by $1$ on the pinned unit-vector involutions.

\begin{lemma}[The auxiliary embedding]\label{lem:auxiliary-clifford-embedding}\leavevmode\par\nobreak
\GSpPart{i} There is a closed immersion $\eta_M:\mathcal H_J\hookrightarrow\widehat M=\GSpin_{2n+3}$ with
\begin{equation}\label{eq:auxiliary-clifford-representations}
 \spin_M\circ\eta_M=r_J,\qquad
\std_M\circ\eta_M\simeq\begin{cases}
  (\std_G\otimes\delta_D)\oplus s_D,&G\text{ symplectic},\\
(\std_G\otimes\delta_D)\oplus s_D\oplus\delta_G\delta_D,&G\text{ orthogonal}.
 \end{cases}
\end{equation}
Its image is the inverse image under $\operatorname{pr}:\GSpin_{2n+3}\to\SO_{2n+3}$ of the subgroup preserving each displayed block.
The block determinants determine the component in $\Delta_J$, and
\begin{equation}\label{eq:auxiliary-clifford-norm}
 \cN_M\circ\eta_M=\begin{cases}
  \cN_J\,\delta_D^{n+1},&G\text{ symplectic},\\
  \cN_J\,\delta_G\delta_D^{n+1},&G\text{ orthogonal}.
 \end{cases}
\end{equation}
\GSpPart{ii} Let $x,y$ be semisimple elements in the same component of $\mathcal H_J$.
They are conjugate in $\mathcal H_J$ if and only if $\eta_M(x)$ and $\eta_M(y)$ have the same spin polynomial and Clifford norm, and the same standard polynomial on each labeled block.
\end{lemma}
\begin{proof}
\textup{(i)} On the identity component both constructions below give the tensor product on spin modules, the orthogonal direct sum on the two blocks and the product of the norms.
We compute on the pinned unit vectors $\varepsilon_i$ to determine the other components.

\emph{Symplectic case.}
Apply Lemma~\ref{lem:group-source-composition}\textup{(ii)} to $V\coloneqq W_2\perp W_1$ in that order.
Then $\eta_M(\varepsilon_2)=\omega_V\varepsilon_2$.
Since $\dim V=2n+3$, the normalized central volume has projection $-I_V$ and norm $(-1)^{n+1}$.
Thus $\eta_M(\varepsilon_2)$ negates $W_1$ and acts on $W_2$ by $-s_D(\varepsilon_2)$.
Here $s_D\otimes\delta_D\simeq s_D$ by conjugating the swap by $\diag(1,-1)$.

\emph{Orthogonal case.}
Apply the same lemma to $W\coloneqq W_1\perp W_2$, then compose the resulting map $\xi_W$ with $\jmath$ of Lemma~\ref{lem:even-clifford-classes}.
Here
\[
 \xi_W(\varepsilon_1)=\varepsilon_1,\qquad
 \xi_W(\varepsilon_2)=\omega_{W_1}\varepsilon_2,\qquad
 \cN(\omega_{W_1})=(-1)^n.
\]
The volume $\omega_{W_1}$ negates $W_1$.
Formula~\eqref{eq:even-odd-clifford-norm} supplies both the extra line and the determinant in the norm.

In either case the image contains the scalar kernel and projects onto the connected block stabilizer and every component of the full block stabilizer.
This proves~\textup{(i)}.

\GSpPart{ii} Suppose the invariants agree. By \cite[Lemma~1.1]{KS-GSp} there is a $g\in\GSpin_{2n+3}$ with $g\eta_M(x)g^{-1}=\eta_M(y)$.
In each eigenspace of $\operatorname{pr}(\eta_M(y))$, the blocks transported by $\operatorname{pr}(g)$ have the same dimensions as the corresponding prescribed blocks.
The identity component $C$ of the centralizer of $\operatorname{pr}(\eta_M(y))$ in $\SO_{2n+3}$ carries the transported decomposition to the prescribed one.
Indeed, on a reciprocal pair of eigenspaces one may choose any change of basis on the first and its dual on the second.
On each nonzero $\pm1$-eigenspace one can correct the determinant of an isometry by a reflection within a nonzero summand.

The group $\operatorname{pr}^{-1}(C)$ is connected since $\ker\operatorname{pr}=\G_m$.
The commutator map $h\mapsto[h,\eta_M(y)]$ on this group takes values in $\mu_2$, since its projection and norm are trivial.
It is therefore constant with value $1$.
Thus we may multiply $g$ on the left by a lift of the chosen element of $C$.
The resulting conjugator belongs to $\eta_M(\mathcal H_J)$ by~\textup{(i)}.
The converse is immediate.
\end{proof}

Fix a discrete L-cohomological $\sigma$ on $J$ with regular, standard-regular coefficient.
At each $y\mid\infty$ choose a CM embedding. Write $n_y$ for the exponent of the central character of $\sigma^{\Cnorm}$ on the norm-one circle and $h_i$ for the standard coordinates of $G$ at $y$ as in \S\ref{ss:normalization}.
Let $W_J$ be the scalar weight of the coefficient.
The positive-scalar exponent of $\sigma$ is $u\coloneqq 2a_J-W_J$.
Put $t\coloneqq2a_M-u$.

\begin{lemma}[An auxiliary symplectic packet]\label{lem:auxiliary-symplectic-packet}
There is an algebraic Hecke character $\kappa$ of $D$, unramified above any prescribed finite set of good places, such that the transfer of $\sigma\otimes\kappa$ under $\eta_M$ belongs to a discrete generic global packet on $M$.
In C-normalization on $M$ this packet has unitary central character and cohomological discrete-series parameters at infinity.

Suppose $\sigma^{\Cnorm}\otimes\kappa$ has a discrete base change to a finite totally real extension $K/F$ with the repeated coefficient, the central character pulled back by the norm and matching full parameters almost everywhere.
At each place of $K$ above $\ell$, assume the discriminants split and the standard, toric and central Weil parameters of the base change have trivial inertia.

Then the corresponding packet over $K$ has a cuspidal member $\Pi_K$ whose parameters agree almost everywhere with the transfer of the L-normalized base change.
The central character of $\Pi_K^{\Cnorm}$ is unitary and unramified above $\ell$.
A quadratic multiplier twist trivial at infinity makes it Iwahori-spherical above $\ell$.
\end{lemma}
\begin{proof}
\emph{Real weights.}
Apply Lemma~\ref{lem:cm-hecke-calibration} with $\omega=|\cdot|_F^{-t}$ to choose $\kappa$ with
\[
 \kappa_y(z)=|z|^t(z/|z|)^{b_y},\qquad
b_y\equiv t\pmod2,\qquad |b_y|>|n_y|+\max_i|h_i|.
\]
The congruence makes $\kappa$ algebraic.
The new positive toric weight $|n_y+b_y|$ exceeds every $|h_i|$.
The scalar exponent on $M$ is $u+t=2a_M$ in L-normalization and
$u+t-2a_M=0$ in C-normalization.

Write $p_y$ for the parity of the derived weight.
By~\eqref{eq:toric-pair-central-relations} we have $p_y\equiv W_J+n_y\pmod2$.
Thus the positive standard coordinates are distinct positive integers with sum
\[
 \sum_i|h_i|+|n_y+b_y|\equiv 2a_J+p_y+n_y+b_y\equiv2a_M\pmod2.
\]
Writing $d_1>\cdots>d_{n+1}$ for these coordinates, the coefficient has
\[
 \lambda_i=d_i-(n+2-i)\ (1\leq i\leq n+1),\qquad
 \lambda_0=a_M-\tfrac12\sum_i d_i.
\]
Thus it is dominant integral with $2\lambda_0+\sum_i\lambda_i=0$.
For the character $\beta\coloneqq(\cN_M\circ\eta_M)/\cN_J$ in~\eqref{eq:auxiliary-clifford-norm},
\[
 \beta_y(-1)=
 \begin{cases}(-1)^{n+1}&G\text{ symplectic},\\
 (-1)^n(-1)^{n+1}=-1&G\text{ orthogonal}.
 \end{cases}
\]
Since $W_J+t\equiv 2a_M-2a_J\pmod2$ and the difference is $n+1$ or $2n+1$, respectively, the transferred central character takes $-1$ to $(-1)^{W_J+t}\beta_y(-1)=1$.
This is the restriction to $\{\pm1\}$ of the inverse central character of the coefficient of scalar weight zero.

\emph{The classical parameter.}
By \cite[Corollary~\ref{BC-cor:regular-common-generic}]{BC} the classical parameter of $\sigma$ is discrete generic.
The automorphic induction of the twisted toric ratio is cuspidal on $\GL_2$ since its angular weight is nonzero.
Its real weights are disjoint from those of the classical block.
In the orthogonal case the line $\delta_G\delta_D$ in~\eqref{eq:auxiliary-clifford-representations} is the only block of weight zero by standard regularity.
Thus the new parameter is discrete generic, orthogonal of determinant one, and has no summand of GL-type \cite[Lemma~\ref{BC-lem:regular-no-gl-type}]{BC}.

\emph{Transfer of packets.}
Twist both sides by $|\simil|^{-a_M}$ to make them unitary. On $J$ this gives
\[
 (\sigma\otimes\kappa)|\simil|^{-a_M}
   =(\sigma^{\Cnorm}\otimes\kappa)|\simil|^{a_J-a_M}.
\]
Undo the common twist after applying \cite[Theorem~\ref{BC-thm:xu-global-packet-transfer}]{BC}.
For the rank-one factor $\Res_{D/F}\G_m$ of $J(G,D)$ we read \cite{XuGlobal} with the conventions stated before that theorem.
For symplectic $G$ the coefficient character is $\delta_D\circ\simil_M$ by~\eqref{eq:block-coefficient-character}.
The change from Arthur's classical embedding to the Clifford embedding is given by \cite[Lemma~\ref{BC-lem:classical-embedding-sign-shift}]{BC}.

For orthogonal $G$, let $D_1$ correspond to $\delta_G\delta_D$. The two steps of transfer follow the chain
\[
 J(G,D)\longrightarrow\GSO_{2n+2}^{D_1/F}\longrightarrow M
\]
of endoscopic groups.
Use \cite[Theorem~4.5]{XuGlobal} at each step and \cite[(1.2), Corollary~8.8]{XuGlobal} for compatibility of the lifts.
The first step uses the type $D$ embedding of \cite[Lemma~\ref{BC-lem:classical-embedding-sign-shift}]{BC}, with standard representation $(\std_G\otimes\delta_D)\oplus s_D$.
For the second, $\jmath$ in~\eqref{eq:even-odd-clifford-norm} lifts the classical embedding adjoining the determinant line.
After identifying the connected maps, two lifts of this classical embedding differ by a scalar cocycle, absorbed by a multiplier character as in the proof of \cite[Lemma~\ref{BC-lem:classical-embedding-sign-shift}\textup{(b)}]{BC}.

For each arrow write $H$ for its source and put $B_H\coloneqq\simil_H(H(\A_F))$.
Let $\mathcal P$ be the prescribed source lift and $\mathcal P_0$ the source lift supplied by packet transfer.
For the first arrow choose $\mathcal P$ containing the given discrete representation \cite[Theorem~4.1(2)]{XuGlobal}.
For the second arrow in the orthogonal case take the target lift obtained at the first.
By \cite[Theorem~4.1(1)]{XuGlobal},
\[
 \mathcal P=\mathcal P_0\otimes(\mu\circ\simil_H),\qquad
 \mu\in\bigl(B_H/\simil_H(H(F))\bigr)^\vee.
\]

The multiplier image of a quasi-split even orthogonal group is the norm group of its discriminant algebra.
Thus $B_H\cap F^\times=\simil_H(H(F))$ by the Hasse norm theorem applied separately to the quadratic extensions defining $H$.
The image of $B_H$ in $\A_F^\times/F^\times$ is open of finite index since it contains the norm classes from their compositum.
Since $H(\A_F)$ is locally compact and $\sigma$-compact, the open mapping theorem makes $\mu$ continuous on this image.
Extend $\mu$ to an idele class character $\lambda$ of $F$.

Twist both packets by $\lambda\circ\simil$.
The transfer identity persists since matching elements have equal multipliers and the dual embedding preserves the scalar cocharacter.
The source becomes $\mathcal P$, and the scalar character of the target is multiplied by
\[
 \lambda(z)^2=\mu(z^2)=\frac{\omega_{\mathcal P}(z)}{\omega_{\mathcal P_0}(z)}
 \qquad(z\in\A_F^\times).
\]
Thus the target has the scalar character transferred from $\mathcal P$.

Any other extension is $\lambda\nu$ with $\nu|_{B_H}=1$.
Hence $\nu\circ\simil_H=1$ and $\nu^2=1$ since $(\A_F^\times)^2\subset B_H$.
The target's scalar character is unchanged.

The twist by $\nu\circ\simil$ also preserves the real discrete-series packets of $M$ and, in the orthogonal case, of the intermediate group.
Indeed, a sign twist of a discrete parameter $\varphi$ fixes $\varphi|_{\C^\times}$ and multiplies $\varphi(j_\R)$ by $-1$ for $j_\R\in W_\R\smallsetminus\C^\times$.
Since $\varphi(j_\R)$ exchanges opposite weight lines, it acts by inversion on the maximal torus of the dual derived group centralizing $\varphi(\C^\times)$.
Take $s$ in this torus with $s^2=-1$. Then $s\varphi(j_\R)s^{-1}=s^2\varphi(j_\R)=-\varphi(j_\R)$, as required.

\emph{The places above $\ell$.}
Over $K$ the same argument applies by \cite[Corollary~\ref{BC-cor:regular-common-generic} and Lemma~\ref{BC-lem:regular-no-gl-type}]{BC}.
By~\eqref{eq:auxiliary-clifford-norm} the C-normalized scalar character over $F$ is
\[
 \beta\,\omega_{\sigma}|_{\A_F^\times}
       \,\kappa|_{\A_F^\times}|\cdot|_F^{-2a_M}
\]
by comparison at almost every place.
Over $K$ its norm pullback is therefore unitary and unramified above $\ell$.
The standard Weil parameters there have trivial inertia by~\eqref{eq:auxiliary-clifford-representations}.

Choose local members with derived Iwahori invariants above $\ell$ as in \cite[Lemma~\ref{BC-lem:classical-packet-iwahori} and the proof of Corollary~\ref{BC-cor:real-adjusted-packet-selection}]{BC}.
Away from one real place $y$, complete these choices arbitrarily, taking spherical members almost everywhere.
As in that proof, the global component group injects into the one at $y$ by multiplicity one of the real standard constituents.
Every character of its image occurs in the real packet, so we can cancel the product of the other local pairings at $y$.
The multiplicity formula \cite[Theorem~4.1(2)]{XuGlobal} gives discrete occurrence, and temperedness at infinity gives cuspidality as in \cite[proof of Proposition~\ref{BC-prop:generic-packet-replacement}]{BC}.

Finally apply \cite[Lemma~\ref{BC-lem:derived-iwahori-twist}]{BC} and globalize the quadratic twists trivially at infinity as in \cite[Corollary~\ref{BC-cor:real-adjusted-packet-selection}]{BC}.
The twist may ramify at other finite places, so we will undo it on the Galois side.
\end{proof}

Let $\sigma$ be discrete L-cohomological on $J(G,D)$ and let $\kappa$ be an algebraic Hecke character of $D$, acting via the torus projection.
Put $\sigma'\coloneqq\sigma\otimes\kappa$, so $(\sigma')^{\Cnorm}=\sigma^{\Cnorm}\otimes\kappa$.
Let $\chi$ be the $\ell$-adic character of $\Gamma_D$ obtained from the norm-one central character of $\sigma'$ via $x\mapsto x/\bar x$.
At a split place $v=ww^c$ order the two coordinates using $w$.
Write $z_\kappa$ for the cocycle in $Z(\widehat J)$ of the $\ell$-adic avatar of $\kappa$.

\begin{lemma}[Fixing the toric projection]\label{lem:group-toric-calibration}\leavevmode\par\nobreak
\GSpPart{i} If $\rho'$ realizes $\mathscr R(J,\sigma')$, we may conjugate it so that its toric standard projection is $\Ind_{\Gamma_D}^{\Gamma_F}\chi$, with ratio $\chi$ on $\Gamma_D$.

\GSpPart{ii} With this choice, $z_\kappa^{-1}\rho'$ has semisimple Frobenius class $\iota c_v(\sigma)$ at every $v\notin S_\sigma\cup S_{\sigma'}$ where $\kappa$ is unramified and either $v$ is nonsplit in $D$ or $\chi(\Frob_w)\ne\pm1$.

\GSpPart{iii} Suppose the angular exponent of $\sigma'$ on the norm-one circle is nonzero at some real place.
If $\mathscr R(J,\sigma'\otimes\phi)$ holds for every finite-order Hecke character $\phi$ of $D$, then $\mathscr R(J,\sigma)$ holds.
\end{lemma}
\begin{proof}
\textup{(i)} By class field theory the toric standard parameter restricts to $\diag(\chi,\chi^{-1})$ on $\Gamma_D$. Indeed, at a split place $x\mapsto x/\bar x$ sends $(a,1)$ to $(a,a^{-1})$.
A complex conjugation interchanges the two coordinates, so the toric parameter is $\Ind_{\Gamma_D}^{\Gamma_F}\chi$.
Its polynomials agree with those of $s_D\rho'$ almost everywhere, so the representations are isomorphic by Brauer--Nesbitt and Chebotarev.
On $\Gamma_D$ the ratio is thus $\chi$ or $\chi^{-1}$.
Conjugate by the toric involution if necessary to obtain $\chi$.
Conjugation by $\diag(t,t^{-1})$ multiplies the upper-right entry of the image of complex conjugation by $t^2$, so we can make that entry $1$.

\GSpPart{ii} Since $q_J\rho'=\delta_J$, the twist is a homomorphism.
It remains semisimple since the twist is central over $\Gamma_D$.
At a split place a swap inverts the ratio $\chi(\Frob_w)$, so if $\chi(\Frob_w)\ne\pm1$ every conjugator matching the chosen ratio preserves the two coordinates.
At a nonsplit place write $\vartheta_T$ for the swap. The identity
\[
 (x,y)(a,b)\vartheta_T(x,y)^{-1}=(ax/y,by/x)\vartheta_T
\]
shows that a connected torus conjugation can effect the same change as the swap without changing the classical factor.
In either case a conjugator can be chosen to commute with $z_\kappa(\Frob_v)$, proving the assertion.

\GSpPart{iii} The nonzero angular exponent makes $\chi$ of infinite order, even after a finite-order twist.
The exceptional split places have density zero by \cite[Lemma~\ref{BC-lem:finite-character-values}]{BC}.
For any $v\mid p$ good for $\sigma$, Lemma~\ref{lem:cm-hecke-calibration} lets us make $\kappa\phi$ unramified throughout the fiber of $p$ and avoid both exceptional values at the split places there.
Indeed, after removing ramification, vary the ratio at each split pair by a root of unity of sufficiently large odd prime order.

Untwist the corresponding realizations by~\textup{(ii)}.
For each $r\in\mathcal V_J$ the resulting linear representations agree on a set of density one, hence are isomorphic by Brauer--Nesbitt and Chebotarev.
Faithfulness detects inertia and~\eqref{eq:source-group-polynomials} gives the required classes everywhere outside $S_\sigma$.
\end{proof}

\begin{proposition}[Stable regular sources]\label{prop:group-stable-source}
Suppose $[F:\Q]$ is even and $J$ is an individual classical factor or a basic CM pair.
Then $\mathscr R(J,\sigma)$ holds for any discrete L-cohomological $\sigma$ satisfying ordinary \textup{(ST)} with regular, standard-regular coefficient and any compatible algebraic central character.
\end{proposition}
\begin{proof}
\emph{The linear representations for a basic pair.}
Take $J=J(G,D)$ and $\kappa$ as in Lemma~\ref{lem:auxiliary-symplectic-packet}.
Then $\sigma'\coloneqq\sigma\otimes\kappa$ still satisfies \textup{(ST)} since the original torus is retained in every source.
It is cuspidal by \cite[Corollary~\ref{BC-cor:regular-common-generic}]{BC}.

Use the closed immersion $j$ given by $r_J=\spin_M\circ\eta_M$, the labeled standard blocks of~\eqref{eq:auxiliary-clifford-representations}, $\cN_M\circ\eta_M$ and the coordinate characters of $q_J$.
The first factor is faithful.
Theorem~\ref{thm:canonical-common-construction}, \cite[Proposition~\ref{BC-prop:standard-good-places}]{BC} and class field theory give a semisimple tuple $R$ realizing these representations for $\sigma'$ over a finite extension of $\Q_\ell$.
Write $M_R/F$ for its component field.

\emph{Base change and the standard blocks.}
Apply \cite[Propositions~\ref{BC-prop:stable-generic-cyclic-base-change}\textup{(b)} and~\ref{BC-prop:quartic-local-towers}]{BC} to $(\sigma')^{\Cnorm}=\sigma^{\Cnorm}\otimes\kappa$.
Take a totally real solvable tower $K/F$ disjoint from $M_R N$, where $N$ is the field in the base change proposition.
Choose the completions above $\ell$ to split $J$ and kill inertia on the standard, toric and central Weil parameters.
Strong cyclic base change at each step gives these same restrictions on the automorphic side, including at ramified places.

Choose the cuspidal member $\Pi_K$ and the quadratic Hecke character
$\gamma$ of $K$ given by Lemma~\ref{lem:auxiliary-symplectic-packet}.
The twist $\Pi_K\otimes(\gamma\circ\simil_M)$ has Iwahori invariants
above $\ell$ and remains L-cohomological since $\gamma$ is trivial at infinity.
As $[K:\Q]$ is even and $n+1\ge2$, Theorem~\ref{thm:group-valued} applies.
Twist the resulting representation by $(\simil_M^\vee\circ\gamma_\ell)^{-1}$
as in the proof of Corollary~\ref{cor:strong-group-valued}.
This restores the spin parameter and leaves the standard parameter
and Clifford norm unchanged.

The resulting $\GSpin_{2n+3}$-representation has standard composite isomorphic to the sum of the labeled blocks of $R|_{\Gamma_K}$.
Indeed, the Frobenius polynomials agree at almost all places of $K$ of degree one over $F$, a set of density one in $K$.
Apply Brauer--Nesbitt and Chebotarev.

Each block carries an invariant nondegenerate symmetric form and has the prescribed determinant by \cite[Proposition~\ref{BC-prop:standard-good-places}]{BC}.
We can choose the isomorphism above to be an isometry for the orthogonal sum of these forms.
Indeed on a semisimple module over $k$ the automorphism group acts transitively on invariant nondegenerate symmetric forms, by considering self-dual isotypic summands and dual pairs.
If necessary compose with $-I$ in odd dimension to obtain determinant one.
Lifting this change of basis to $\GSpin_{2n+3}$ puts the image in $\eta_M(\mathcal H_J)$ by Lemma~\ref{lem:auxiliary-clifford-embedding}\textup{(i)}.
The block determinants give a representation $\rho_K$ with component $\delta_J|_{\Gamma_K}$.

\emph{Descent.}
The spin and norm factors also agree at almost all degree-one places, by the full transfer of $\sigma'$ and the removal of the quadratic twist.
Thus $j\rho_K\sim R|_{\Gamma_K}$ by Brauer--Nesbitt and Chebotarev.
Lemma~\ref{lem:group-closed-image-descent} gives $\rho'$ over $F$.
The faithful spin factor controls inertia and Lemma~\ref{lem:auxiliary-clifford-embedding}\textup{(ii)} identifies the semisimple classes at all good places for $\sigma'$.
The same argument applies to $\kappa\phi$ for every finite-order character $\phi$ of $D$, since the infinity type is unchanged and the base change tower may be chosen anew.
As $n_y+b_y\ne0$, Lemma~\ref{lem:group-toric-calibration}\textup{(iii)} gives $\mathscr R(J,\sigma)$.

\emph{Individual factors.} For an even orthogonal $G$ view $q_G$ as a quadratic character. Omit it in the symplectic case.
For $J=G$, take $j_G\coloneqq(\spin,\std,\cN,q_G)$ and let $R_G$ be the corresponding tuple from Part~\ref{part:linear}, \cite[Proposition~\ref{BC-prop:standard-good-places}]{BC} and class field theory.
Write $\phi=\boxplus_{i=1}^r\Pi_i$ for the discrete generic classical parameter of $\sigma$ and $\omega_i$ for the quadratic central character of $\Pi_i$ \cite[Corollary~\ref{BC-cor:regular-common-generic}]{BC}.

By Lemma~\ref{lem:cm-quadratic-supply}, choose $D/F$ CM quadratic disjoint from the compositum of the component field of $R_G$ and the fields cut out by the $\omega_i$.
Pull back $\sigma^{\Cnorm}$ to $J(G,D)$ with trivial auxiliary torus character.
For the square-integrability argument of Proposition~\ref{prop:cm-pair-extraction}, first twist by $|\simil|^{W/2}$, where $W$ is the scalar weight of the coefficient, and undo the twist after restriction.
This gives a discrete cohomological constituent with scalar weight $W$ and toric weight zero.
For every nonempty proper $I\subset\{1,\ldots,r\}$ of even total dimension,
\[
 \prod_{i\in I}\omega_i\notin\{1,\delta_D\}.
\]
Indeed \textup{(ST)} excludes $1$ and disjointness excludes $\delta_D$.
By \cite[Lemma~\ref{BC-lem:stable-generic-component}\textup{(b)}]{BC} this is precisely \textup{(ST)} for the pair.

Apply the result for pairs. The auxiliary toric character is trivial.
On $\Gamma_D$ the toric standard projection is $\mathbf1\oplus\mathbf1$ by Brauer--Nesbitt and Chebotarev at the places of degree one over $F$.
The kernel of $s_D$ in $\mathcal H_{J(G,D)}$ is precisely $\mathcal H_G$, since a diagonal toric scalar can be absorbed in the classical factor.
Write $\rho_D:\Gamma_D\to\mathcal H_G(k)$ for the resulting restriction.

Conjugacy of elements of $\mathcal H_G$ in the larger model is already conjugacy in $\mathcal H_G$.
Indeed, the model is generated by $\mathcal H_G$ and the commuting auxiliary $\GPin_2$.
Since $a_{J(G,D)}=a_G$, the L-normalized Satake classes of the pullback at almost every split place are the images of those of $\sigma$.
Thus $j_G\rho_D\sim R_G|_{\Gamma_D}$ by Brauer--Nesbitt and Chebotarev, since these places give density one over $D$.
Descend by Lemma~\ref{lem:group-closed-image-descent} and use \cite[Lemma~1.1]{KS-GSp} or Lemma~\ref{lem:even-clifford-classes} to obtain $\mathscr R(G,\sigma)$.
\end{proof}

\subsection{Products with common multiplier}
Let $J$ have real-elliptic classical factors $G_1,\ldots,G_r$ and CM norm tori $T_j\coloneqq\Res_{D'_j/F}\G_m$ for $1\leq j\leq s$.

\begin{proposition}\label{prop:group-common-assembly}
Suppose $\mathscr R(J(G_i,D))$ holds for each $i$ and every CM quadratic extension $D/F$.
Then $\mathscr R(J)$ holds.
If $s\geq1$, it suffices to assume the assertion for $D=D'_1$.
\end{proposition}
\begin{proof}
Pure tori follow from class field theory, so take $r\geq1$.
Fix a discrete L-cohomological $\sigma$ on $J$.

\emph{At least one CM torus.}
Extend $\sigma^{\Cnorm}$ to a discrete product $(\boxtimes_i\Sigma_i^{\Cnorm})\boxtimes(\boxtimes_j\psi_j)$
by \cite[Proposition~\ref{BC-prop:product-satake} and Lemma~\ref{BC-lem:discrete-central-extension}]{BC}.
As in Proposition~\ref{prop:toric-pair-reduction}, each $\Sigma_i^{\Cnorm}$ has cohomological derived real components.
By the construction in Proposition~\ref{prop:cm-pair-extraction}, choose characters $\theta_i$ of $D'_1$ with nonzero angular weights and discrete cohomological constituents $\sigma_i^{\Cnorm}$ of $(\Sigma_i^{\Cnorm}\boxtimes\theta_i)|_{J(G_i,D'_1)}$ of scalar weight zero.

Pull each $\mathcal H_{J(G_i,D'_1)}$ back to $\Delta\coloneqq\Delta_J$ along the projection on components.
The connected images commute and the diagram actions agree on $\widehat T_1$.
Thus multiplication defines the following homomorphism, with the fiber product taken over $\Delta$.
\begin{equation}\label{eq:group-common-multiplication}
 \prod_{i,\Delta}\mathcal H_{J(G_i,D'_1)}\longrightarrow\mathcal H_J,\qquad ((h_i,d))_i\longmapsto\Bigl(\prod_i h_i,d\Bigr).
\end{equation}
The character
\[
 \left.\left(\Bigl(\psi_1\prod_i\theta_i^{-1}\Bigr)\boxtimes\psi_2\boxtimes\cdots\boxtimes\psi_s\right)\right|_{J/J_{\der}}
\]
is algebraic by~\eqref{eq:toric-pair-central-relations}, as in Proposition~\ref{prop:toric-pair-reduction}.
The normalizing twists for the factors multiply to $|\simil|^{a_J}$ since $\sum_i a_{G_i}=a_J$.
Choose $\rho_i$ realizing $\mathscr R(J(G_i,D'_1),\sigma_i)$ and fix its toric projection by Lemma~\ref{lem:group-toric-calibration}\textup{(i)}.
Compose the $\rho_i$ by~\eqref{eq:group-common-multiplication} and multiply by the cocycle of the displayed character.
For semisimplicity, pass to a common splitting field, where the extra character is central.
The unipotent radical of the joint monodromy group projects trivially to each factor's reductive monodromy group, so it is trivial.

By the conjugator calculation in Lemma~\ref{lem:group-toric-calibration}\textup{(ii)}, at places nonsplit in $D'_1$ we can absorb each swap separately by connected torus conjugation.
At split places the conjugators respect the toric coordinates unless some $(\theta_i/\theta_i^c)_w(\varpi_w)=\pm1$.
This exception has density zero by \cite[Lemma~\ref{BC-lem:finite-character-values}]{BC}.

To treat any given good $v\mid p$, choose spherical extensions throughout the fiber of $p$ as in Proposition~\ref{prop:toric-pair-reduction}.
Choose the $\theta_i$ unramified there and avoiding the exceptional values at split places.
As in Proposition~\ref{prop:cm-pair-extraction}, weak approximation lets us take all the pair constituents spherical above $p$.
The new representation has the desired classes there and agrees with the first one on a set of density one on every linear factor.
Brauer--Nesbitt and Chebotarev now give $\mathscr R(J,\sigma)$.

\emph{No CM torus.}
For each CM quadratic $D/F$ put $J'\coloneqq J\times_{\G_m}\Res_{D/F}\G_m$.
As in the proof of Proposition~\ref{prop:group-stable-source} for individual factors, pull back $\sigma^{\Cnorm}$ to $J'$ with trivial auxiliary torus character.
The derived group is unchanged, so the same unitarization and restriction give a discrete cohomological constituent with the original scalar weight.
Here $a_{J'}=a_J$.

Apply the case $s=1$ and restrict the resulting representation to $\Gamma_D$.
As in Proposition~\ref{prop:group-stable-source}, the auxiliary toric standard projection is trivial there.
This gives $\rho_D$ in $\mathcal H_J$ with component $\delta_J|_{\Gamma_D}$.
Here again $\mathcal H_{J'}$ is generated by $\mathcal H_J$ and a commuting $\GPin_2$, so no two distinct $\mathcal H_J$-classes become conjugate in $\mathcal H_{J'}$.

For $r\in\mathcal V_J$ put $R_{D,r}\coloneqq r\rho_D$.
At a good $v$ split in $D$ whose rational fiber is unramified in $D$, the spherical restriction formula gives the required polynomial for $R_{D,r}$ whenever the pullback is spherical throughout that fiber.

Fix such a fiber over $p$. For each $v\mid p$, choose a conjugator in $J(F_v)$ taking the local constituent to a spherical one by \cite[Lemma~\ref{BC-lem:spherical-derived-restriction}\textup{(a)}]{BC}.
Approximate these conjugators in $\prod_i G_i$ by a rational element $g$, using \cite[Lemma~\ref{BC-lem:similitude-weak-approximation}]{BC} on each factor.
This product normalizes $J$ and $J'$ and acts by inner automorphisms over $\overline F$.
Local stabilizers are open since elements with square multipliers in each factor act by inner conjugation after removing scalars.
Thus the rational conjugate is still cohomological and has the prescribed spherical classes throughout the fiber.

Fix a discrete extension of $\sigma^{\Cnorm}$ to $\prod_i G_i$ by \cite[Proposition~\ref{BC-prop:product-satake}]{BC} and tensor it with the trivial character of the auxiliary torus.
At almost every $v$, the ambient representation and the original constituent are spherical, and $g$ normalizes $J'(\mathcal O_{F_v})$ by integrality.
The conjugate is then spherical in the same restriction, so the two Satake classes agree by \cite[Lemma~\ref{BC-lem:spherical-derived-restriction}\textup{(a)}]{BC}.
The resulting $R_{D,r}$ agree up to isomorphism by comparison at almost all split places, which give a set of density one over $D$.
Thus a single choice of $\rho_D$ works for every required fiber after composition with each $r\in\mathcal V_J$.
Apply Lemma~\ref{lem:cm-quadratic-supply} and Proposition~\ref{prop:group-quadratic-patching} with $E'=E=D$.
\end{proof}

\section{Quadratic descent and completion of the induction}\label{s:cyclic-rank-induction}

\subsection{Quadratic base change and quartic descent}\label{ss:quadratic-background}
Let $E/F$ be totally real quadratic, $\Gal(E/F)=\langle\theta\rangle$ and $R\coloneqq\Res_{E/F}J_E$.
Here $J$ is quasi-split with at most one CM norm torus.
For a quasi-automorphic datum $C$ in the sense of \cite[Chapter~X, \S4.1.2]{MoeglinWaldspurgerX}, twisted stabilization with central character gives \cite[Lemma~\ref{BC-lem:twisted-central-projection} and Proposition~\ref{BC-prop:invariant-stabilization}]{BC}
\begin{equation}\label{eq:twisted-invariant-proved}
 I^{R\theta}_{\disc,C}(\widetilde f)=\sum_{\widetilde{\mathfrak e}}\iota(R\theta,\widetilde{\mathfrak e})S^{H_{\widetilde{\mathfrak e}}}_{\disc,C}(\widetilde f^{\widetilde{\mathfrak e}}).
\end{equation}
For a discrete cohomological $\pi^{\Cnorm}$ on $J$ we use $C\coloneqq\BC(c_{\pi^{\Cnorm}})$, obtained by restricting the unramified parameters to $W_{E_w}$ and repeating the infinitesimal character above each real place.

Let $\chi_{E/F}$ denote the quadratic character of $E/F$.
Assume it admits a quartic lift $\nu$ trivial at infinity, i.e., $\nu^2=\chi_{E/F}$ and $\nu_\infty=1$ \cite[Proposition~\ref{BC-prop:quartic-quadratic-supply}]{BC}.
Write $\nu(w)=i^{a(w)}$ with $0\leq a(w)<4$ and put $\epsilon(w)\coloneqq a(w)\bmod 2\in\{0,1\}$.

\emph{Twisted sources.}
By \cite[Proposition~\ref{BC-prop:cyclic-clifford-extension}]{BC}, each elliptic twisted datum is represented by a block group $\widehat H\subset\widehat J$ with canonical embedding $\eta_0(h,w)=hr_0(w)\rtimes w$ and $u\in Z(\widehat H)^{W_F}$, $u^2=1$.
For $q\coloneqq(u,1)$ the isomorphism from ${}^LH$ to the endoscopic extension is
\begin{equation}\label{eq:cyclic-clifford-splitting}
j(h,w)\coloneqq \operatorname{diag}(hb(w))q^{\epsilon(w)}\operatorname{diag}(r_0(w))\rtimes w,\qquad b(w)\coloneqq u^{(a(w)-\epsilon(w))/2}.
\end{equation}
Write $\operatorname{pr}_k$ for either projection of ${}^LR|_{W_E}$ to ${}^LJ_E$.
Assume $J$ is real elliptic.
For a $z$-pair $(H_1,\zeta_1)$, let $\sigma_1^\flat$ be a discrete source contributing to the comparison with $\pi^{\Cnorm}$. After twisting it descends to a discrete representation $\sigma^\flat$ on a real-elliptic $H$.
As in \S\ref{ss:endo-hyper-endo-data}, use the target exponent $a_J$ on both groups, pulling the multiplier back to $H_1$. Put
\[
 \sigma_1\coloneqq\sigma_1^\flat|\simil|^{a_J},\qquad
 \sigma\coloneqq\sigma^\flat|\simil|^{a_J}.
\]
Then $\sigma^{\Cnorm}=\sigma^\flat|\simil|^{a_J-a_H}$ is cohomological.

Write $\phi_\tau$ for the family of local unramified parameters of $\tau$.
All restrictions to $W_E$ below are local, at places where the indicated data are unramified.
Up to $\widehat J$-conjugacy, \cite[Proposition~\ref{BC-prop:cyclic-clifford-extension} and Corollary~\ref{BC-cor:cyclic-auxiliary-descent}\textup{(a)}]{BC} give
\begin{equation}\label{eq:cyclic-restricted-source}
\operatorname{pr}_k\zeta_1^{-1}\phi_{\sigma_1}|_{W_E}
 =\eta_0t_{b|_{W_E}}\phi_{\sigma}|_{W_E},\qquad
 b(w)=u^{(1-\nu(w))/2}\quad(w\in W_E).
\end{equation}
In particular, composing with $r_J$ gives $r_Ht_{b|_{W_E}}\phi_{\sigma}|_{W_E}$ up to isomorphism.

\emph{Ordinary sources on the auxiliary group.}
A twisted datum is \emph{full-dimensional} if $\dim H_{\der}=\dim J_{\der}$.
Let $\delta_1,\ldots,\delta_b$ be the nontoric orthogonal discriminant characters of $J$.
Write $D$ for the CM field if present and put $D\coloneqq F$ otherwise.
Put
\[
 K_{\delta,D}\coloneqq\{e\in(\Z/2\Z)^b:(\textstyle\prod_i\delta_i^{e_i})|_{W_D}=1\}.
\]
This group parametrizes the invariant central involutions modulo scalars, with lifts $v_e\in Z(\widehat J)^{W_F}$.
The full-dimensional data are indexed by a subset $\mathcal A\subset K_{\delta,D}$ containing $0$
\cite[Lemma~\ref{BC-lem:center-hasse} and Proposition~\ref{BC-prop:common-quadratic-auxiliary}]{BC}.

On the common $z$-extension $J_1\to J$, take $c_e\in Z(\widehat J_1)^{W_F}$ with $c_e^2=v_e$ and put $z_e(w)\coloneqq c_e^{a(w)}$.
Thus $z_e(w)=v_e^{(1-\nu(w))/2}$ on $W_E$.
For the full-dimensional datum indexed by $e\in\mathcal A$, an ordinary source $\sigma_1^\flat$ on $H_1$ with embedding $\eta_1:{}^LH_1\to{}^LJ_1$ descends after twisting to $\bar\sigma^\flat$ on a real-elliptic group $H$. Twisting both by $|\simil|^{a_J}$ as above gives $\sigma_1$ and $\bar\sigma$ with $\bar\sigma^{\Cnorm}$ cohomological.
By \cite[Propositions~\ref{BC-prop:common-quartic-source-descent} and~\ref{BC-prop:auxiliary-section-correction}, Corollary~\ref{BC-cor:auxiliary-source-inventory}]{BC},
\begin{equation}\label{eq:auxiliary-restricted-parameter}
 \eta_1\circ\phi_{\sigma_1}|_{W_E}
 =\eta_0\circ t_{z_e|_{W_E}}\circ\phi_{\bar\sigma}|_{W_E}
\quad\text{in }{}^LJ\subset{}^LJ_1,
\end{equation}
up to conjugacy.

\subsection{Restricted cyclic sources}\label{ss:group-cyclic-sources}
In~\eqref{eq:cyclic-restricted-source} and~\eqref{eq:auxiliary-restricted-parameter} the correction over $E$ involves a Weil-invariant central element $u$ with $u^2=1$.
Conjugacy in $\mathcal H_H$ need not preserve $u$.
We use quadratic twists to separate the two contributions to the trace, always forming the twists before passing to diagram orbits.

Let $H/F$ be a source group, $\sigma$ a discrete L-cohomological datum, $r$ an algebraic representation of $\mathcal H_H$ and $u\in Z(\widehat H)^{W_F}$ with $u^2=1$.
For each quadratic character $\gamma$ of $\Gamma_F$ trivial at infinity, including the trivial character, put
\[
 d_\gamma(w)\coloneqq u^{(1-\gamma(w))/2},\qquad
 \sigma_\gamma\coloneqq\sigma\otimes\Omega_{d_\gamma}
 \quad\text{\cite[Lemma~\ref{BC-lem:dual-central-character}]{BC}}.
\]
Suppose $R_\gamma$ is a continuous semisimple representation of $\Gamma_{F,S_{\sigma_\gamma}}$ over a finite extension of $\Q_\ell$ with polynomials
$\det(1-Xr(\iota c_v(\sigma_\gamma)))$ outside $S_{\sigma_\gamma}$.
Write $R\coloneqq R_1$.

\begin{proposition}[Separating a central involution]\label{prop:quadratic-central-separation}\leavevmode\par\nobreak
\GSpPart{i} Up to isomorphism there is a unique pair of semisimple summands $V_\pm$, defined over a finite extension of $\Q_\ell$, such that
\begin{equation}\label{eq:quadratic-central-separation}
 R=V_+\oplus V_-,\qquad R_\gamma\simeq V_+\oplus(V_-\otimes\gamma)\quad(\gamma_\infty=1).
\end{equation}
\GSpPart{ii} For any quadratic extension $E/F$ and quadratic character $\chi$ of $\Gamma_E$, the representation
\[
 V_+|_{\Gamma_E}\oplus(V_-|_{\Gamma_E}\otimes\chi)
\]
is unramified wherever $R|_{\Gamma_E}$ and $\chi$ are.
At $w\mid v$ with $v\notin S_\sigma$ split in $E$ and $\chi$ unramified at $w$, its polynomial is
\[
 \det\bigl(1-Xr(u^{(1-\chi(\Frob_w))/2}\,\iota c_v(\sigma))\bigr).
\]
\end{proposition}
\begin{proof}
Choose a finite Galois extension $F'/F$ with $R(\Gamma_{F'})\subset G_R^\circ$.
If $\gamma|_{\Gamma_{F'}}\ne1$, then $\Gamma_F=\ker\gamma\cdot\Gamma_{F'}$.
Thus $R(\ker\gamma)$ meets every component of $G_R$ and is Zariski dense in $G_R$ by finite index.
On $\ker\gamma$ the representations $R_\gamma$ and $R$ are isomorphic by Brauer--Nesbitt and Chebotarev.
The distinct irreducible constituents $W_i$ of $R$ remain irreducible and distinct on this subgroup.
Their two extensions differ by $\gamma$, so Clifford theory gives
\[
 R\simeq V_{+,\gamma}\oplus V_{-,\gamma},\qquad
 R_\gamma\simeq V_{+,\gamma}\oplus(V_{-,\gamma}\otimes\gamma).
\]
The multiplicity of each extension determines the two summands up to isomorphism.

If $\gamma,\gamma'$ are independent on $\Gamma_{F'}$, put $K\coloneqq\ker(\gamma\gamma')$ and $K_0\coloneqq\ker\gamma\cap\ker\gamma'$.
Again $R(K_0)$ is Zariski dense in $G_R$.
Schur's lemma on $K_0$ and evaluation at an element of $K$ with $\gamma=-1$ give
\[
 W_i|_K\not\simeq W_j|_K\otimes\gamma|_K\qquad\text{for all }i,j.
\]
Since $R_\gamma|_K\simeq R_{\gamma'}|_K$ by comparison of Frobenius polynomials, we obtain $V_{\pm,\gamma}\simeq V_{\pm,\gamma'}$.
Fix two characters independent on $\Gamma_{F'}$ by Grunwald--Wang.
Any character nontrivial there is independent of at least one of the two.
This gives a single pair $V_\pm$, defined over a finite extension by adjoining bases for the two summands.

Fix $v\notin S_\sigma$ over $p$.
Since $u$ is Weil-invariant, $r(\iota c_v(\sigma))$ preserves the $\pm1$-eigenspaces of $r(u)$.
Write $A_{v,\pm}$ for the restrictions, taking a representative of the given $\widehat H$-class before allowing any diagram involution.
Choose $\gamma_v$ trivial at infinity, nontrivial on $\Gamma_{F'}$, unramified above $p$ and with $\gamma_v(\Frob_v)=-1$.
For the nontriviality prescribe an additional prime split in $F'$ and inert in the quadratic field of $\gamma_v$.
Then $v\notin S_{\sigma_{\gamma_v}}$ and $c_v(\sigma_{\gamma_v})=u\,c_v(\sigma)$.
Adding and subtracting the traces of $R$ and $R_{\gamma_v}$ gives
\[
 \Tr V_\pm(\Frob_v)=\Tr A_{v,\pm}.
\]
Thus the traces in~\eqref{eq:quadratic-central-separation} agree almost everywhere for every $\gamma$.
Brauer--Nesbitt and Chebotarev give~\textup{(i)}.

For~\textup{(ii)} unramifiedness follows from the direct sum.
At $w\mid v$ as in the statement, choose $\gamma$ trivial at infinity and unramified above $p$ with $\gamma(\Frob_v)=\chi(\Frob_w)$.
Since $E_w=F_v$, part~\textup{(i)} identifies the required polynomial with that of $R_\gamma(\Frob_v)$.
\end{proof}

Return to the quadratic comparison of \S\ref{ss:quadratic-background}.
Let $J$ be an individual real-elliptic classical factor or a basic CM pair, and $\pi^{\Cnorm}$ a discrete cohomological representation on $J$.
Take $E/F$ totally real quadratic admitting a quartic lift $\nu$ of $\chi_{E/F}$ trivial at infinity.
Write $E_\nu$ for its cyclic quartic field.
Fix $S\supset S_\infty\cup\Sigma_\ell$ containing the ramification of $F,J$, its discriminants, $E/F$ and $\pi^{\Cnorm}$.
Take whole rational fibers, independently of $\nu$ and of any approximation or source.
Write $S_E$ for the places above $S$.

In~\eqref{eq:twisted-invariant-proved} take hyperspecial units outside $S$ and expand the proper terms as in \cite[Proposition~\ref{BC-prop:quadratic-local-source-alternative}]{BC}.
Fix a contributing proper source independently of the choice of lift $\nu$.
It comes either from a proper twisted datum, possibly followed by ordinary endoscopy, or from proper ordinary endoscopy on a full-dimensional auxiliary group.
Denote its descended group by $H$ and its Clifford embedding by $\xi_0:\mathcal H_H\to\mathcal H_J$.
Take $u$ from~\eqref{eq:cyclic-clifford-splitting} in the first case and $u\coloneqq v_e$ in the second.
For an iterated source we view this element in $\widehat H$ by the successive block inclusions.
Indeed each connected block centralizer contains the center of the preceding group, and inner changes of the Weil action fix that center.

For each lift $\nu$, write $\sigma_\nu$ for the L-normalized descended source on $H$ and $A_\nu$ for the rational fibers outside $S$ meeting the ramification of $\nu$.
For $w\mid v$ with $v\notin S\cup A_\nu$ split in $E$ put
\[
 c_{\nu,w}\coloneqq
 \xi_0\bigl(u^{(1-\nu(\Frob_w))/2}\,\iota c_v(\sigma_\nu)\bigr).
\]
This is the image in $\mathcal H_J$ of the restricted parameter in~\eqref{eq:cyclic-restricted-source} or~\eqref{eq:auxiliary-restricted-parameter}.

\begin{lemma}[Proper sources of the quadratic comparison]\label{lem:group-cyclic-sources}
Assume $\mathscr R(H)$.

\GSpPart{i} For every algebraic representation $r$ of $\mathcal H_J$ there is a continuous semisimple $Q_r$ on $\Gamma_{E,S_E}$ over a finite extension of $\Q_\ell$ with
\[
 \det(1-XQ_r(\Frob_w))=\det(1-Xr(c_{\nu,w}))
\]
for every $\nu$ and every $w$ as above.

\GSpPart{ii} Let $\rho_\nu$ realize $\mathscr R(H,\sigma_\nu)$.
Then $\xi_0\rho_\nu|_{\Gamma_{E_\nu}}$ is continuous semisimple with component $\delta_J|_{\Gamma_{E_\nu}}$, and
\[
r\xi_0\rho_\nu|_{\Gamma_{E_\nu}}\simeq Q_r|_{\Gamma_{E_\nu}}\qquad(\text{all }r).
\]
\end{lemma}
\begin{proof}
Choose the $z$-extensions unramified outside $S$ by \cite[Proposition~\ref{BC-prop:invariant-stabilization} and Lemma~\ref{BC-lem:unramified-z-extension}]{BC}.
In the twisted case \cite[Proposition~\ref{BC-prop:cyclic-clifford-extension}, Lemma~\ref{BC-lem:central-transfer-character} and Corollary~\ref{BC-cor:cyclic-auxiliary-descent}]{BC} give the asserted descent and $S_{\sigma_\nu}\subset S\cup A_\nu$.
For the auxiliary case use \cite[Corollary~\ref{BC-cor:auxiliary-source-inventory} and Proposition~\ref{BC-prop:auxiliary-section-correction}]{BC}.
In both cases $H$ is real elliptic, $\sigma_\nu$ is L-cohomological and $u$ remains central and Weil-invariant on the descended group.

Put $r'\coloneqq r\circ\xi_0$.
Apply $\mathscr R(H)$ to all $\sigma_\nu\otimes\Omega_{d_\gamma}$ for $\gamma$ quadratic and trivial at infinity.
Proposition~\ref{prop:quadratic-central-separation} with $\chi=\nu|_{\Gamma_E}$ gives
\[
 Q_{r,\nu}\coloneqq V_{+,\nu}|_{\Gamma_E}\oplus\bigl(V_{-,\nu}|_{\Gamma_E}\otimes\nu|_{\Gamma_E}\bigr),\qquad V_{+,\nu}\oplus V_{-,\nu}\simeq r'\circ\rho_\nu,
\]
unramified outside $(S\cup A_\nu)_E$ and with the required split polynomials there.

Replacing $\nu$ by $\nu\gamma$ multiplies the correction by $d_\gamma$ and replaces $\sigma_\nu$ by $\sigma_\nu\otimes\Omega_{d_\gamma}^{-1}$.
Thus the corrected class is unchanged wherever both sides are unramified
\cite[Lemma~\ref{BC-lem:quartic-source-change}]{BC}.
The split primes give a set of density one in $E$.
By Brauer--Nesbitt and Chebotarev all $Q_{r,\nu}$ are therefore isomorphic.
The same lemma gives two lifts with disjoint $A_\nu$, so a common representative $Q_r$ is unramified outside $S_E$.
This proves~\textup{(i)}.

On $\Gamma_{E_\nu}$ the character $\nu$ is trivial.
Restrict the displayed decomposition and apply Lemma~\ref{lem:group-source-composition}\textup{(iv)} to obtain~\textup{(ii)}.
\end{proof}

\subsection{Completion of the rank induction}

\begin{theorem}[Realization of the source parameters]\label{thm:group-induction-criterion}
For every totally real $F$ and every group $J/F$ of \S\ref{ss:source-group-assertion} with real-elliptic classical factors, $\mathscr R(J)$ holds.
In particular, in the following cases there is a continuous semisimple representation $\rho_{\pi,\iota}$ of $\Gamma_{F,S_\pi}$ over a finite extension of $\Q_\ell$ with
\[
 \rho_{\pi,\iota}(\Frob_v)^{\ssimple}\sim\iota c_v(\pi)\qquad(v\notin S_\pi).
\]

\GSpPart{i} For an essentially discrete L-cohomological $\pi$ on $\GSp_{2n}(\A_F)$, $n\geq1$, the target is $\GSpin_{2n+1}$.

\GSpPart{ii} For an essentially discrete L-cohomological $\pi$ on a real-elliptic quasi-split $\GSO_{2n}^{D/F}(\A_F)$, $n\geq2$, the target is $\GPin_{2n}$ and $\det(\std\circ\rho_{\pi,\iota})=\delta_{D/F}$.
\end{theorem}
\begin{proof}
We induct simultaneously over all totally real fields and coefficient weights in the order
\begin{equation}\label{eq:second-induction-order}
 \{(m,0),(m,1):m<n\},\qquad (n,0),\qquad(n,1),
\end{equation}
with orthogonal groups first at each rank.
Class field theory treats pure tori.
For $\GSp_2$ use Proposition~\ref{prop:initial-cases} and $\GSpin_3=\GL_2$.
The argument below covers $J(\GSp_2,D)$ using the auxiliary group $\GSp_4$.

Fix a stage and assume the result at every earlier stage.
First take $J$ to be an individual factor or a basic pair.
Fix a discrete L-cohomological $\sigma$, put $S\coloneqq S_\sigma$, and choose $\mathcal V_J$ as in \S\ref{ss:source-group-assertion}, over a common finite extension $L/\Q_\ell$.

\emph{Proper sources.}
There are no unitary proper Levi terms by \cite[Proposition~\ref{BC-prop:cohomological-no-unitary-levi} and Corollaries~\ref{BC-cor:nonregular-ordinary-sources}\textup{(a)}, \ref{BC-cor:auxiliary-source-inventory}\textup{(b)} and~\ref{BC-cor:cyclic-auxiliary-descent}\textup{(c)}]{BC}.
Every factor of a proper ordinary or descended cyclic source $H$ is toric or belongs to an earlier stage by Lemma~\ref{lem:group-rank-order}.
Thus $\mathscr R(H)$ holds by Proposition~\ref{prop:group-common-assembly}.

For an ordinary source $\sigma_0$ as before Corollary~\ref{cor:regular-local-induction-alternative}, we have $S_{\sigma_0}\subset S$ and $\eta_0(c_v(\sigma_0))=c_v(\sigma)$ for $v\notin S$.
Thus Lemma~\ref{lem:group-source-composition}\textup{(iv)} gives $\mathscr R(J,\sigma)$.

For a proper cyclic source use Lemma~\ref{lem:group-cyclic-sources}.

\emph{Even degree.}
Suppose $[F:\Q]$ is even.
For regular, standard-regular data failing \textup{(ST)}, Corollary~\ref{cor:regular-local-induction-alternative}\textup{(i)} gives a source matching almost everywhere and on any prescribed rational fiber outside $S$.
This applies also to the approximations on the compact form below.
The resulting representations are isomorphic after composition with each $r\in\mathcal V_J$, by Brauer--Nesbitt and Chebotarev.
Thus a single choice works at every fiber, since $\mathcal V_J$ detects inertia and separates semisimple classes.

By \cite[Proposition~\ref{BC-prop:low-rank-compact-transfer}\textup{(a)--(b)}]{BC} there is a compact form $J^c$ and the Euler--Poincar\'e coefficient at $\sigma_f^{\Cnorm}$ is nonzero.
By \cite[Proposition~\ref{BC-prop:ordinary-local-source-alternative}]{BC}, either a proper source suffices, as above, or the spherical character of $\sigma^{\Cnorm}$ outside $S$ occurs on $J^c$.

On $J^c$ shift the coefficient by the root lattice to a regular, standard-regular weight using Lemma~\ref{lem:toric-constituent-weights}.
Choose a place $q\mid\ell$ and keep $\omega_{\sigma^{\Cnorm}}$ fixed.
Apply Proposition~\ref{prop:deep-level-weight-change} and Remark~\ref{rem:group-whole-algebra} to the Hecke algebra for $\mathcal V_J$.
The maps $B_m\to\mathcal O/\ell^m$ give simultaneous congruences for all the polynomials in~\eqref{eq:source-group-polynomials}.

For each field factor of $B_m[1/\ell]$ take the corresponding cohomological constituent on $J^c$.
If \textup{(ST)} fails, use the preceding proper-source argument.
Otherwise \cite[Proposition~\ref{BC-prop:low-rank-compact-transfer}\textup{(c)}]{BC} gives a transfer to $J$ with the same finite components, including in orthogonal rank two.
The transfer is cuspidal by \cite[Corollary~\ref{BC-cor:regular-common-generic}]{BC}.
Proposition~\ref{prop:group-stable-source} then applies to its L-normalization.
In both cases the component is $\delta_J$.
The characters of $\Delta_J$ take values in $\{\pm1\}$, so Proposition~\ref{prop:group-integral-interpolation} and~\eqref{eq:source-group-polynomials} give $\mathscr R(J,\sigma)$ at the original weight.

\emph{Odd degree.}
Vary $E/F$ as in \cite[Proposition~\ref{BC-prop:quartic-quadratic-supply}]{BC}.
Let $S(E)$ be $S$ together with the rational fibers meeting the ramification of $E/F$.
Write $T_E$ for the places of $E$ above $S(E)$.
Apply \cite[Proposition~\ref{BC-prop:quadratic-local-source-alternative}\textup{(c)}]{BC} at all split places outside $S(E)$.
By \cite[Proposition~\ref{BC-prop:common-quadratic-auxiliary}\textup{(c)}]{BC}, the common $z$-extension $J_1\to J$ is unramified wherever $J$ is.
Choose the remaining $z$-pairs unramified outside $S(E)$ by \cite[Lemmas~\ref{BC-lem:unramified-z-extension} and~\ref{BC-lem:center-hasse}, Corollary~\ref{BC-cor:cyclic-auxiliary-descent}]{BC}.
The possible extra ramification of $\nu$ is removed in Lemma~\ref{lem:group-cyclic-sources}.

For a proper source use $R_{E,r}\coloneqq Q_r$ on $\Gamma_{E,T_E}$ for $r\in\mathcal V_J$.
At each indicated split place $v$ choose $\nu$ unramified throughout its rational fiber by \cite[Lemma~\ref{BC-lem:quartic-source-change}]{BC}.
The matching of the corrected classes and Lemma~\ref{lem:group-cyclic-sources}\textup{(i)} give~\eqref{eq:source-group-polynomials} at both places above $v$.
Part~\textup{(ii)} of the lemma gives simultaneous realization over $E'\coloneqq E_\nu$ for any one lift.
Every intermediate field strictly larger than $F$ in this cyclic quartic extension contains $E$.

Otherwise we obtain a discrete cohomological $\sigma_E^{\Cnorm}$ on $J_E$ with $c_w(\sigma_E)=c_v(\sigma)$ for $w\mid v$ at the indicated split places.
All rational primes ramified in $E$ or in the group, discriminants or level lie below $S(E)$, so $S_{\sigma_E}\subset T_E$.
Since $[E:\Q]$ is even, the preceding case gives $\rho_E$.
Take $E'\coloneqq E$ and $R_{E,r}\coloneqq r\rho_E$.

For every coordinate character $\chi$ of $\Delta_J$ the prescribed polynomial is $1-X\chi(\delta_J(\Frob_v))$.
Proposition~\ref{prop:group-quadratic-patching} therefore gives a representation of $\Gamma_{F,S}$ with component $\delta_J$.
By~\eqref{eq:source-group-polynomials} it realizes $\mathscr R(J,\sigma)$.

\emph{Products and specialization.}
Proposition~\ref{prop:group-common-assembly} gives $\mathscr R$ for all products whose classical factors have stage at most the current one.
This completes the induction.
Parts~\textup{(i)} and~\textup{(ii)} now follow from~\eqref{eq:source-group-classes} and the identifications in Lemma~\ref{lem:group-source-composition}\textup{(i)}.
In~\textup{(ii)} the determinant of $\std$ is the component map.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main-thm} over fields of odd degree]
Proposition~\ref{prop:initial-cases} gives the low ranks $\GSO_2^{D/F}$, $\GSp_2$ and $\GSO_4^{D/F}$.
In the remaining cases take $r_{\pi,\iota}\coloneqq\spin\circ\rho_{\pi,\iota}$ with $\rho_{\pi,\iota}$ as in Theorem~\ref{thm:group-induction-criterion}.
Then~\eqref{eq:source-group-classes} gives~\eqref{eq:main-compatibility}.
Uniqueness follows by Brauer--Nesbitt and Chebotarev.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:group-valued-final} and Corollary~\ref{cor:gpin-real-elliptic}]
Apply Theorem~\ref{thm:group-induction-criterion}\textup{(i)} and \textup{(ii)}, respectively.
In either case $\spin\circ\rho_{\pi,\iota}$ satisfies~\eqref{eq:main-compatibility}, so it is isomorphic to $r_{\pi,\iota}$ by uniqueness in Theorem~\ref{thm:main-thm}.
\end{proof}

\begin{remark}\label{rem:odd-common-linear}
Composing with $r_J$ in Theorem~\ref{thm:group-induction-criterion} extends Theorem~\ref{thm:canonical-common-construction} to fields of odd degree.
\end{remark}

\appendix

\section{The stable elliptic expansion for restrictions of scalars}\label{app:KSZ}
Let $H/\Q$ be connected reductive and $(X,\chi)$ a central character datum satisfying \textup{(H1)}--\textup{(H2)} of \cite[9.1.4]{KSZ}.
Thus $H_\R$ contains an elliptic maximal torus and
\[
 X=X^\infty\times X_\infty,\qquad
 A(\R)^0\subset X_\infty\subset Z_H(\R),\qquad A\coloneqq A_{H_\R}.
\]
Choose a maximal compact subgroup $K_\infty\subset H(\R)$.
Take $f=f^\infty f_\infty\in\cH(H(\A),\chi^{-1})$ with stable cuspidal, $K_\infty$-finite real factor.

For quasi-split $H$, \cite[Lemmas~9.1.3 and~9.1.5, (9.2.1.2)]{KSZ} gives
\[
 S^H_{\disc,\chi}(f)=S^H_\chi(f)=ST^H_\chi(f)
\]
without any assumption of $\Q$-cuspidality or simple connectedness of $H_{\der}$.
To apply \cite[Theorem~8.3.11]{KSZ} to proper Shimura varieties, we also need
$ST^H_\chi(f)=ST^H_{\el,\chi}(f)$, the identity \cite[(9.2.2.1)]{KSZ}.
We first identify the term for $M=H$ and then exclude proper Levi terms for the groups in question.

We use the notation and Haar measures of \cite[7.1.2, 8.3.7, 9.1.2 and~9.1.4]{KSZ}.
For semisimple $\gamma$ write $I_\gamma\coloneqq\Cent_H(\gamma)^\circ$.
For elliptic $\gamma\in H(\R)$ let $I_\gamma^{\cmpt}$ be the inner form compact modulo $A$.
Write $e$ for the Kottwitz sign.
At infinity we understand temperedness and discrete series modulo the split center.
Equivalently, twist to make $\chi_\infty$ unitary and twist $f_\infty$ inversely.
Both sides of the real identity below acquire the same factor at $\gamma$.

\begin{lemma}[The term for $M=H$]\label{lem:stable-elliptic-term}
For every semisimple $\gamma\in H(\R)$ we have
\[
 SO_\gamma(f_\infty)=S\Phi^{H_\R}_{H_\R}(\gamma,f_\infty),
\]
and both sides vanish unless $\gamma$ is elliptic.
For quasi-split $H$ we have $ST^H_{H,\chi}(f)=ST^H_{\el,\chi}(f)$.
\end{lemma}
\begin{proof}
\emph{The real term.}
For an elliptic maximal torus $B\subset H_\R$, let $B_{\mathrm{sc}}$ be its preimage in the simply connected cover of $H_{\der,\R}$.
In \cite[9.1.4]{KSZ},
\[
 k(H_\R)\coloneqq\bigl|\operatorname{im}\bigl(H^1(\R,B_{\mathrm{sc}})\to H^1(\R,B)\bigr)\bigr|.
\]
For $M=H$ the sign and the ratio $k(M_\R)/k(H_\R)$ are both $1$.
Write $\overline v(I_{\gamma,\R})$ for the signed volume $e(I_\gamma^{\cmpt})\vol(I_\gamma^{\cmpt}(\R)/A(\R)^0)$ on the elliptic set.
On the elliptic set $\Phi^{H_\R}_{H_\R}(\cdot,\Theta_\Pi)=\Theta_\Pi$ and $A_{I_{\gamma,\R}}=A$, so
\[
 \overline v(I_{\gamma,\R})^{-1}\vol\bigl(X_\infty/A(\R)^0\bigr)
 =e(I_\gamma^{\cmpt})\vol\bigl(I_\gamma^{\cmpt}(\R)/X_\infty\bigr)^{-1}.
\]
Consequently, for elliptic $\gamma$,
\begin{equation}\label{eq:stable-elliptic-real-term}
 S\Phi^{H_\R}_{H_\R}(\gamma,f_\infty)
 =\frac{e(I_\gamma^{\cmpt})}{\vol\bigl(I_\gamma^{\cmpt}(\R)/X_\infty\bigr)}
 \sum_\Pi\Theta_\Pi(\gamma^{-1})\Theta_\Pi(f_\infty).
\end{equation}
Here $\Pi$ runs over the discrete-series $L$-packets of $H(\R)$ with $X_\infty$-character $\chi_\infty$.
Traces are taken on $H(\R)/X_\infty$ and the values at singular elliptic elements are obtained by continuous extension from the regular elliptic set \cite[Lemma~4.2]{Art89}.

\emph{Simply connected derived group.}
Suppose first that $H_{\der}$ is simply connected.
Set $\chi_A\coloneqq\chi_\infty^{-1}|_{A(\R)^0}$.
Since $Z_H(\R)/A(\R)^0$ is compact, $f_\infty$ belongs to $\cH_{\mathrm{ac}}(H(\R),\chi_A)$.
For any irreducible tempered representation with $A(\R)^0$-character $\chi_A^{-1}$, its trace on $H(\R)/A(\R)^0$ vanishes unless the $X_\infty$-character is $\chi_\infty$.
In that case the trace is $\vol(X_\infty/A(\R)^0)$ times the trace on $H(\R)/X_\infty$.
Thus $f_\infty$ is stable cuspidal in the sense of \cite[\S\S3--4]{Art89}.

For $B$ as above put
\[
 W\coloneqq W(H,B),\qquad W_\R\coloneqq W(H(\R),B(\R)),\qquad
 d_H\coloneqq|W_\R\backslash W|.
\]
The discrete-series packets $\Pi_\tau$ indexed by irreducible representations $\tau$ of $H^{\cmpt}(\R)$ with $A(\R)^0$-character $\chi_A$ have size $d_H$ \cite[\S2]{Art89}.
To see the indexing by $W_\R\backslash W$ for disconnected $H(\R)$, put $W_\R^0\coloneqq W(H(\R)^0,B(\R)^0)$.
Every component meets the normalizer of $B$ by conjugacy of elliptic Cartans under $H(\R)^0$.
Also $B(\R)=B(\R)^0 A(\R)$ since $(B/A)(\R)$ is a connected compact torus.
Hence
\[
 H(\R)/(H(\R)^0 Z_H(\R))\simeq W_\R/W_\R^0.
\]
This quotient acts freely by left translation on $W_\R^0\backslash W$.
By \cite[(4.3)--(4.4), end of \S4 and Theorem~5.1]{Art89}, the ordinary orbital integrals vanish off the elliptic set.
For $\gamma'\in B(\R)$, put $I'\coloneqq I_{\gamma'}$. Arthur's formula gives
\begin{align*}
 O_{\gamma'}(f_\infty)
   &= v(I')^{-1}\sum_\tau\Phi_H(\gamma',\tau)\Tr\widetilde\tau(f_\infty),\\
 v(I')
   &=\frac{(-1)^{q(I')}\vol\bigl(I'^{\cmpt}(\R)/A(\R)^0\bigr)}
            {|W(I'(\R),B(\R))\backslash W(I',B)|}.
\end{align*}
With traces still taken on $H(\R)/A(\R)^0$, the two factors in the sum satisfy
\[
 \Phi_H(\gamma',\tau)=(-1)^{q(H)}\Theta_{\Pi_\tau^\vee}(\gamma'^{-1}),\qquad
 d_H\Tr\widetilde\tau(f_\infty)=(-1)^{q(H)}\Theta_{\Pi_\tau^\vee}(f_\infty).
\]

Fix $\gamma\in B(\R)$ and put $I\coloneqq I_\gamma$, $W_I\coloneqq W(I,B)$.
Complex conjugation acts by $-1$ on the span of the coroots, since $B/A$ is anisotropic.
It therefore commutes with $W$, which fixes the central cocharacters.
Thus $W$ preserves $B(\R)$.
Since $H_{\der}$ is simply connected, the centralizer of $\gamma$ is connected.
Elliptic maximal tori in each $I_{\gamma'}$ are conjugate under $I_{\gamma'}(\R)$.
Thus the $H(\R)$-classes in the stable class of $\gamma$ are represented by
\[
 \gamma_w\coloneqq w\gamma w^{-1},\qquad w\in W_\R\backslash W/W_I.
\]
For these representatives,
\[
 W(I_{\gamma_w}(\R),B(\R))=W_\R\cap wW_Iw^{-1},\qquad
 e(I_{\gamma_w})(-1)^{q(I_{\gamma_w})}=e(I^{\cmpt}).
\]
In the sum of $e(I_{\gamma_w})O_{\gamma_w}(f_\infty)$ the packet size cancels by the double coset formula
\[
 \sum_{w\in W_\R\backslash W/W_I}
 \frac{|W_I|}{|W_\R\cap wW_Iw^{-1}|}
 =\frac{|W|}{|W_\R|}=d_H.
\]
Passing to traces on $H(\R)/X_\infty$ then cancels $\vol(X_\infty/A(\R)^0)$ against the same factor in $\vol(I^{\cmpt}(\R)/A(\R)^0)$.
This gives exactly~\eqref{eq:stable-elliptic-real-term}.

\emph{Passage to a $z$-extension.}
In general choose a $z$-extension $1\to Z'\to H'\xrightarrow{p}H\to1$ over $\Q$ as in \cite[7.2.4 and Lemma~7.2.5]{KSZ}.
Over $\R$ set
\[
 X'_\infty\coloneqq p^{-1}(X_\infty),\qquad
 \chi'_\infty\coloneqq\chi_\infty\circ p,\qquad f'_\infty\coloneqq f_\infty\circ p.
\]
We have $p^{-1}(Z_H)=Z_{H'}$, since commutation with a lift of a central element maps the connected group $H'$ into the finite group $Z'\cap H'_{\der}$.
Preimages of elliptic maximal tori are elliptic, and $p(A_{H'_\R}(\R)^0)\subset A(\R)^0$.
Thus \textup{(H1)}--\textup{(H2)} hold for the lifted data at infinity.

As $H^1(\R,Z')=0$, every semisimple $\gamma\in H(\R)$ has a semisimple lift $\gamma'\in H'(\R)$.
The same commutator argument on the connected group $p^{-1}(I_\gamma)$ gives $p^{-1}(I_\gamma)=I_{\gamma'}$.
For elliptic $\gamma$, passing to the compact forms modulo split center gives
\[
 1\longrightarrow Z'_\R\longrightarrow I_{\gamma'}^{\cmpt}
 \longrightarrow I_\gamma^{\cmpt}\longrightarrow1,\qquad
 e(I_{\gamma'}^{\cmpt})=e(I_\gamma^{\cmpt}).
\]
Lifting measures along $Z'(\R)$ gives measure-preserving isomorphisms
\begin{align*}
 H'(\R)/X'_\infty &\isom H(\R)/X_\infty,\\
 I_{\gamma'}(\R)\backslash H'(\R) &\isom I_\gamma(\R)\backslash H(\R),\\
 I_{\gamma'}^{\cmpt}(\R)/X'_\infty &\isom I_\gamma^{\cmpt}(\R)/X_\infty\qquad(\gamma\text{ elliptic}).
\end{align*}

Tempered representations of $H'(\R)$ with $X'_\infty$-character $\chi'_\infty$ are trivial on $Z'(\R)$.
Pullback therefore identifies the tempered representations with the prescribed characters and matches their discrete-series packets.
In particular $f'_\infty$ is stable cuspidal.
Using \cite[Lemma~7.3.2(ii), 7.4.3 and proof of Proposition~7.4.11]{KSZ}, the simply connected case and~\eqref{eq:stable-elliptic-real-term}, we obtain
\[
 SO_\gamma^{H(\R)}(f_\infty)=SO_{\gamma'}^{H'(\R)}(f'_\infty)
 =S\Phi^{H'_\R}_{H'_\R}(\gamma',f'_\infty)=S\Phi^{H_\R}_{H_\R}(\gamma,f_\infty).
\]

\emph{The global term.}
Now assume $H$ quasi-split, as in \cite[9.1.1]{KSZ}.
Every $\R$-elliptic $\gamma\in H(\Q)$ is $\Q$-elliptic.
Indeed, let $T$ be an elliptic maximal torus in $I_{\gamma,\R}$.
The map $(g,t)\mapsto\Ad(g)t$ from $I_\gamma(\R)\times\Lie T(\R)$ to $\Lie I_\gamma(\R)$ is submersive at $(1,t)$ for regular $t$.
Thus some regular element of $\Lie I_\gamma(\Q)$ has centralizer conjugate to $T$ over $\R$.
This $\Q$-torus contains $\gamma$ and is anisotropic modulo $Z_H$ over $\R$, hence over $\Q$.
By \textup{(H2)}, $X_H=XA_{H,\infty}=X$, and $f^\infty_H=f^\infty$.

Both expansions in \cite[9.1.4 and 8.3.7]{KSZ} sum over orbits of $X_\Q\coloneqq X\cap Z_H(\Q)$ on stable classes with the same factor
\[
 \tau_X(H)\,\overline\iota_H(\gamma)^{-1}|\Stab_{X_\Q}(\gamma)|^{-1}.
\]
Here $\tau_X(H)$ is the volume of $H(\Q)\backslash H(\A)/X$ and $\overline\iota_H(\gamma)\coloneqq|(\Cent_H(\gamma)/I_\gamma)(\Q)|$.
The real identity now gives $ST^H_{H,\chi}(f)=ST^H_{\el,\chi}(f)$.
\end{proof}

Let $F$ be totally real with $[F:\Q]>1$, let $H_0/F$ be connected reductive and put $H\coloneqq\Res_{F/\Q}H_0$.
For part~\textup{(i)} fix a central extension
\[
 1\longrightarrow Z_1\longrightarrow H_1\xrightarrow{p}H\longrightarrow1
\]
by a $\Q$-torus $Z_1$.

\begin{lemma}[Levi subgroups and endoscopy]\label{lem:restriction-scalars-endoscopy}\leavevmode\par\nobreak
\GSpPart{i} Every proper $\Q$-Levi subgroup $M_1\subsetneq H_1$ satisfies
\[
 \dim(A_{M_{1,\R}}/A_{H_{1,\R}})>\dim(A_{M_1}/A_{H_1}),
\]
so is not $H_1$-cuspidal in the sense of \cite[9.1.4]{KSZ}.

\GSpPart{ii} Every endoscopic group $H^{\mathfrak e}$ of $H$ has the form $\Res_{F/\Q}H_0^{\mathfrak e}$ for a quasi-split group $H_0^{\mathfrak e}/F$.
\end{lemma}
\begin{proof}
\textup{(i)}\enspace The image $M\coloneqq p(M_1)$ is a proper $\Q$-Levi of $H$, so $M=\Res_{F/\Q}M_0$ for a proper $F$-Levi $M_0$ of $H_0$.
Put $r\coloneqq\dim(A_{M_0}/A_{H_0})>0$.

Since $Z_1$ is connected and $Z_1\cap H_{1,\der}$ is finite, the preimages of $Z_H^\circ$ and $Z_M^\circ$ are $Z_{H_1}^\circ$ and $Z_{M_1}^\circ$, respectively.
Thus $Z_{M_1}^\circ/Z_{H_1}^\circ\isom Z_M^\circ/Z_H^\circ$.
Split rank is additive on exact sequences of tori over $\Q$ and $\R$ by exactness of Galois invariants on rational character spaces.
Over $\Q$, restriction of scalars preserves split rank, so
\[
 \dim(A_{M_1}/A_{H_1})=\dim(A_M/A_H)=r.
\]
At each real place $y$ of $F$, the map from $A_{M_0}/A_{H_0}$ to $A_{M_{0,y}}/A_{H_{0,y}}$ has finite kernel. Hence
\[
 \dim(A_{M_{1,\R}}/A_{H_{1,\R}})=\dim(A_{M_\R}/A_{H_\R})\ge[F:\Q]r>r.
\]

\GSpPart{ii} Let $(H^{\mathfrak e},\mathcal H,s,\eta)$ be an endoscopic datum for $H$. By \cite[\S5]{BorelCorvallis},
\[
 \widehat H=\prod_{\sigma\in\Gamma_F\backslash\Gamma_\Q}\widehat H_{0,\sigma},\qquad
 \eta(\widehat H^{\mathfrak e})=\prod_\sigma C_\sigma,\qquad
 C_\sigma\coloneqq\Cent(s_\sigma,\widehat H_{0,\sigma})^\circ.
\]
For $w\in W_\Q$ choose a lift $h_w\in\mathcal H$.
The pinned action of $w$ on $\widehat H^{\mathfrak e}$ differs from $\Int(\eta(h_w))$ by an inner automorphism, which preserves each $C_\sigma$.
Thus the Galois action permutes the factors transitively with stabilizer $\Gamma_F$ at $C_1$.
The based root datum is induced from that of $C_1$ with its $\Gamma_F$-action, as required.
\end{proof}

Take $H_0$ and $H_1$ as in part~\textup{(i)} and assume both are quasi-split.
This includes $H_1=H$.
By part~\textup{(ii)} we may also replace $H$ by an elliptic endoscopic group $H^{\mathfrak e}$ and take the central extension attached to $\mathfrak e$ in \cite[Theorem~8.3.11]{KSZ}.
Assume \textup{(H1)}--\textup{(H2)} for $H_1$ and $(X,\chi)$, and let $f=f^\infty f_\infty\in\cH(H_1(\A),\chi^{-1})$ with stable cuspidal, $K_\infty$-finite real factor as above.

\begin{proposition}[Stable elliptic expansion]\label{prop:restriction-scalars-elliptic}
We have
\[
 S^{H_1}_{\disc,\chi}(f)=S^{H_1}_\chi(f)=ST^{H_1}_\chi(f)=ST^{H_1}_{\el,\chi}(f).
\]
\end{proposition}
\begin{proof}
The first two equalities are \cite[Lemmas~9.1.3 and~9.1.5, (9.2.1.2)]{KSZ}.
By Lemma~\ref{lem:restriction-scalars-endoscopy}\textup{(i)}, no proper $\Q$-Levi of $H_1$ is $H_1$-cuspidal.
Thus only $ST^{H_1}_{H_1,\chi}(f)$ remains in \cite[9.1.4]{KSZ}.
Lemma~\ref{lem:stable-elliptic-term} identifies it with $ST^{H_1}_{\el,\chi}(f)$, proving \cite[(9.2.2.1)]{KSZ}.
\end{proof}

\renewcommand{\bibliofont}{\linespread{0.95}\footnotesize}

\end{document}